\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,booktabs,enumitem,needspace,array,capt-of}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newcommand{\Sf}{S_{\mathrm{fine}}}
\newcommand{\mrk}{\operatorname{Mark}}
\newcommand{\rkp}{b_{\mathrm{rk}}}
\newcommand{\Krank}{\mathcal K}
\newcommand{\unq}{\operatorname{Un}}
\newcommand{\hullstep}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}\noindent\emph{#1.}\enspace\ignorespaces}

\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink,pdfusetitle]{hyperref}

\newcommand{\AuthorName}{Márton Hraboczki}
\author{\AuthorName}
\date{December 30, 2026}
\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 9pt
  {\large\AuthorName\par}
  \vskip 4pt
  {\normalsize\@date\par}
  \endgroup\vskip 14pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newcommand{\introhead}[1]{%
  \par\addvspace{24pt plus 3pt minus 2pt}%
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright
   \noindent #1\par}\nobreak\vspace{7pt}\noindent\ignorespaces}
\newcommand{\minorhead}[1]{%
  \par\addvspace{17pt plus 2pt minus 1pt}%
  {\normalfont\large\itshape\raggedright
   \noindent #1\par}\nobreak\vspace{5pt}\noindent\ignorespaces}
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent The proofs and the manuscript were developed using
GPT-6.3. Claude was used for critical review and local corrections.\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ques}[thm]{Question}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\la}{\lambda}
\newcommand{\ka}{\kappa}
\newcommand{\sub}{\subseteq}
\newcommand{\crit}{\operatorname{crit}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\Con}{\mathrm{Con}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\B}{\mathcal B}
\hypersetup{
  bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
  pdflang={en},
  pdftitle={Perfect sets and the rank parameter at a singular limit},
  pdfauthor={XY},
  pdfsubject={Descriptive set theory at singular cardinals of countable cofinality},
  pdfkeywords={perfect set property, Sigma-1 definability, singular cardinals, strong compactness, supercompact cardinals, Prikry forcing}
}
\newenvironment{mathpanel}{%
  \par\addvspace{15pt plus 2pt minus 1pt}\noindent
  \begin{minipage}{\linewidth}\centering\normalfont\small
  \setlength{\abovecaptionskip}{7pt}%
  \setlength{\belowcaptionskip}{7pt}%
}{%
  \end{minipage}\par\addvspace{15pt plus 2pt minus 1pt}%
  \ignorespacesafterend}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\allowdisplaybreaks
\newcommand{\vt}{\vartheta}
\newcommand{\te}{\theta}
\newcommand{\PP}{\mathbb P}
\newcommand{\otp}{\operatorname{otp}}
\newcommand{\ww}{\mathcal W}
\newcommand{\rr}{\mathsf{R}}
\newcommand{\co}{^{\frown}}

\theoremstyle{result}
\newtheorem{mainresult}{Theorem}

\theoremstyle{concept}
\newtheorem{ex}[thm]{Example}
\newcommand{\WW}{\mathcal P(\lambda)}
\newcommand{\SC}{\mathcal S}
\newcommand{\pp}{\mathsf P}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\begin{document}
\title[Perfect sets and the rank parameter at a singular limit]{Perfect sets and the rank parameter\texorpdfstring{\\}{ }at a singular limit}
\newcommand{\Ms}{M_s}
\newcommand{\Ns}{N_s}
\newcommand{\Cs}{\mathcal C_s}
\newcommand{\Gam}{\Gamma_0}
\maketitle

\begin{summarytext}
Let $s$ be a strictly increasing $\omega$-sequence of ${<}\la$-supercompact
cardinals with limit $\la$. Dimonte, Iannella and Lücke asked whether every family of more than \(\lambda\) subsets of \(\lambda\) that is \(\Sigma_1\)-definable with parameters in \(V_\lambda\cup\{s\}\) contains a perfect subset, in the sense of a homeomorphic copy of \({}^\omega\lambda\), and whether one may also name \(V_\lambda\).
We prove the first assertion even for ${<}\la$-strongly compact cardinals.
Outside a least exceptional set of size $\la$ the copy can be chosen
closed and through the given point. The exceptions are the subsets of
$\la$ in the least transitive $\Sigma_1$-elementary substructure of
$H_{\la^+}$ containing the parameters, equivalently those in some
$L[s,d]$ with $d$ bounded in $\la$.
With $V_\la$ named we give a relative countermodel preserving $s$ and
its supercompactness degrees. Under an order-type covering condition
positivity is equivalent to $(\la^+)^{L(V_\la,s)}<\la^+$.
We give a forcing criterion for positivity and, from stronger hypotheses,
obtain opposite answers in one model at the same limit. The positive
sequence consists of the even terms of the negative one.
\end{summarytext}

\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent
\mbox{strong compactness}, \mbox{supercompact cardinals}, Prikry forcing.\par
\endgroup

\pdfbookmark[1]{Contents}{contents}
\begingroup
\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}
\enlargethispage{2\baselineskip}
\tableofcontents
% The text starts on a new page.
\endgroup
\clearpage
\Needspace{8\baselineskip}
\section{The two parameter lists}

A definition using finitely many elements of $V_\lambda$ draws all of
them from some $V_\beta$ with $\beta<\lambda$. A definition using
$V_\lambda$ itself can quantify over every one of these ranks by a
single bounded quantifier. How much does that distinction matter if
the definition already has access to a sequence cofinal in $\lambda$?

\Needspace{5.7\baselineskip}
\begin{defn}[Parameters and topology]\label{notation}
Let $s=\langle\ka_n:n<\omega\rangle$ be a strictly increasing sequence of
uncountable regular cardinals with supremum $\la$. Call its entries
\emph{cuts}. Write $\Sf(s,\la)$ if each cut is ${<}\la$-strongly compact
in the following sense. For every $n$ and every ordinal
$\ka_n\le\tau<\la$ there is a fine $\ka_n$-complete ultrafilter on
$[\tau]^{<\ka_n}$. Fineness means that the cone of sets containing
any specified element belongs to the ultrafilter.
Write $S(s,\la)$ if such ultrafilters can always be chosen normal,
that is, if every cut is ${<}\la$-supercompact.
Put $D=V_\la$, $\theta=\la^+$ and $\ww=\WW$. Our two parameter lists are
\[
 \Gamma_0=V_\la\cup\{s\},
 \qquad
 \Gamma_1=V_\la\cup\{s,V_\la\}.
\]
A \emph{word} is a subset of $\la$, identified with its characteristic function. We give $\ww$ the bounded topology. A basic
neighborhood prescribes the word below some $\beta<\la$. Write $\B={}^\omega\la$ with discrete
factors. A copy means a homeomorphic copy of $\B$. A family is large if its cardinality exceeds
$\la$.
\end{defn}

A $\Sigma_1(\Gamma)$ presentation is a formula $\exists w\,\psi(x,w,\vec p)$ evaluated in the
universe, where $\psi$ is bounded and $\vec p$ is a finite tuple from $\Gamma$. For families we
restrict the free variable to words. Write $P_i(s,\la)$ for the assertion that every large
$\Sigma_1(\Gamma_i)$ family contains a copy.

Thus a copy is the range of a perfect embedding in the sense of
\cite[p.~2]{DIL}. A small family has size at most $\la$. A bounded
parameter is an element of $D$. Here $\Sigma_1$ refers to the L\'evy hierarchy. We work in
$\ZFC$ except in explicitly indicated inner models.
Dimonte, Iannella and L\"ucke \cite[Question~5.1]{DIL} ask whether
$S(s,\la)$ implies $P_0(s,\la)$ and, if so, whether it implies
$P_1(s,\la)$. We prove the first implication under $\Sf(s,\la)$ and give a relative
countermodel to the second. In the special case of the critical
sequence of an $I2$ embedding the second conclusion holds by
\cite[Theorem~1.4]{DIL}.

\Needspace{5.7\baselineskip}
\begin{defn}[Pointed conclusion and ranks]\label{levels}
For a presentation $X$, its level $X_\alpha$ consists of the words
for which some transitive set of size $\le\la$ contains the word,
the parameters, $\la$ and a witness as elements, satisfies the bounded
matrix on these objects, and admits a labeling into $\alpha$ strictly
increasing along membership. A witness diagram presents this set on a
subset of $\la$, with membership, distinguished indices and, when
specified, labels. Continuity means agreement on each bounded block
of indices locally, using graphs for relations and the actual label
values. Distinguished indices are locally constant.

For a parameter list $\Gamma$, let $\pp(\Gamma)$ mean that each large
$\Sigma_1(\Gamma)$ family contains a copy. Let $\rr(\Gamma)$ mean that
every large $\Sigma_1(\Gamma)$ presentation has a large level $X_\alpha$
for some $\alpha<\theta$. Call these \emph{ordinary positivity} and
\emph{ranked positivity}, respectively. We omit the argument for the
list in force. Thus $P_i(s,\la)$ is $\pp(\Gamma_i)$ for $i=0,1$.
An exceptional set $Z$ for the
pointed assertion must work for \emph{every} presentation, of any
cardinality. For every $x\in X\setminus Z$ and every neighborhood $O$
of $x$, a copy closed in $\ww$ must contain $x$ and lie in $X\cap O$.
\end{defn}

\Needspace{5.7\baselineskip}
\pdfbookmark[2]{Theorem A  The exceptional points}{statementA}
\begin{mainresult}[The exceptional points]\label{positive}
Assume $\Sf(s,\la)$. There is a least transitive
$\Ms\prec_{\Sigma_1} H_\theta$ with $\Gamma_0\subseteq\Ms$.
The following three sets coincide and have size $\la$.
\begin{enumerate}
\item $\displaystyle\Cs=\bigcup_{\beta<\la}\ \bigcup_{d\subseteq\beta}
         \bigl(\ww\cap L[s,d]\bigr)$.
\item The words uniquely $\Sigma_1(\Gamma_0)$-definable in $V$.
\item $\ww\cap\Ms$.
\end{enumerate}
This is the least exceptional set under inclusion. Off it the copies
can carry continuous witness diagrams with a common rank bound below
$\theta$, and can avoid any prescribed set of fewer than $2^\la$
other words. In particular $P_0(s,\la)$ holds.
\end{mainresult}

A subset of $\lambda$ belongs to $\Cs$ precisely when it is uniquely
$\Sigma_1$-definable with parameters in $\Gamma_0$. Its singleton then
witnesses that the point must be exceptional. The difficulty is that a constructible definition
of $x$ from $s,d$ may also
use an ordinal index, and the index need not be an allowed parameter.

The proof varies the elementary substructure in which a witness is
collapsed. For a least counterexample, the ordinal indices in the
constructible definition can only decrease. Each distinct image other
than the original point must therefore be uniquely definable from
allowed parameters. There are only $\lambda$ such definitions.
But the trace construction gives $2^\lambda$ distinct images of any
point outside $M_s$. This rules out a least counterexample. Applied to
a witness for membership in $A$, the same construction lets us recover
diagrams of the collapsed witnesses continuously along the copy.

For a simple example, take $x=\{\kappa_{2n}:n<\omega\}$. This set
is unbounded in $\lambda$, yet it belongs to $\Cs$ already with
$d=\varnothing$. The boundedness requirement in Theorem~\ref{positive} concerns
the extra information used to describe a point. The point itself can
meet every tail of $\lambda$.

\Needspace{4.7\baselineskip}
\introhead{A family with one code per order type}
An obstruction to the second implication comes from well-orders of
$\lambda$. The order types in a continuous image of \({}^\omega\lambda\)
consisting of well-order codes are bounded below $\lambda^+$. Thus a
family selecting one code for each type in $[\lambda,\lambda^+)$ meets
every such image in at most $\lambda$ points. The difficulty is to make
the selection with the parameters and the quantifier complexity allowed
in the question.

\Needspace{5.7\baselineskip}
\pdfbookmark[2]{Theorem B  Naming the rank}{statementB}
\begin{mainresult}[Naming the rank]\label{negative}
Assume $S(s,\la)$. There is a set-forcing extension with an inner
model of $\ZFC$ satisfying $S(s,\la)$ at the original $s,\la$ in
which a $\Delta_1(V_\la,s)$ family has size $\la^+$ and every
continuous map from $\B$ into it has range of size at most $\la$.
At a possibly smaller limit $\la'\le\la$ one can obtain such a model
with $S(t,\la')$ in which the analogous family is $\Delta_1(V_{\la'})$,
without $t$ as a parameter.
\end{mainresult}

All cardinalities in the conclusion are internal to the indicated
model. A code read from its continuum function recovers every bounded
subset using individual ordinal indices. The model constructible from
the code and the sequence computes the successor correctly. To test
the converse, we need a comparison model which contains the rank
without specifying any particular enumeration of it.

\Needspace{5.7\baselineskip}
\begin{defn}[The comparison model and the covering condition]\label{compdef}

For this comparison let $s$ be any strictly increasing cofinal
$\omega$-sequence of inaccessible cardinals in $\lambda$. Fix
$p\subseteq\lambda$ and put
\[
 M=L(V_\lambda,s,p),\qquad \theta=\lambda^+,\qquad
 \Gamma(p)=\Gamma_1\cup\{p\}.
\]
We construct $M$ over the transitive closure of the named objects.
We do not assume choice in $M$ and use Hartogs successors there. Consider the following condition.
\[
 \tag{C}\label{C}
 \begin{gathered}
 \text{For every }\alpha<\theta\text{ there are }a_n\in M
 \ (n<\omega),\ a_n\subseteq\theta,\text{ with}\\
 M\models |a_n|<\lambda\quad(n<\omega), \qquad
 \operatorname{otp}\Bigl(\bigcup_{n<\omega}a_n\Bigr)\ge\alpha .
 \end{gathered}
\]
In \eqref{C}, smallness means that in $M$ each $a_n$ injects into an ordinal below
$\lambda$. The sequence of pieces may be external to $M$. Their union
need only have sufficiently large order type. It need not cover $\alpha$.

Put $H=\HOD^M_{s,p}$, allowing the two parameters as whole objects.
For a word $p$ abbreviate $\pp(\Gamma(p))$ and $\rr(\Gamma(p))$
by $\pp_p$ and $\rr_p$.
For any list $\Gamma$ put
\[
\begin{aligned}
 F(\Gamma)&=\bigcup\{X\sub\ww:|X|\le\la,\ X\text{ is }\Sigma_1(\Gamma)\},\\
 E(\Gamma)&=\bigcup\{X\sub\ww:|X|\le\la,\ X\text{ is }\Sigma_1(\Gamma\cup\theta)\}.
\end{aligned}
\]
Here $\Gamma\cup\theta$ allows individual ordinals below $\theta$,
finitely many in a formula. It does not name $\theta$.
Use $F_p=F(\Gamma(p))$ and $E_p=E(\Gamma(p))$.
\end{defn}

\Needspace{5.7\baselineskip}
\pdfbookmark[2]{Theorem C  The successor criterion}{statementC}
\begin{mainresult}[The successor criterion]\label{choiceless}
In Definition~\ref{compdef} assume \eqref{C}. For the list
$\Gamma(p)$ the following are equivalent.
\[
\begin{gathered}
 \pp_p,\qquad \rr_p,\qquad |E_p|=\la,\qquad |M\cap\ww|=\la,\\
 (\la^+)^M<\theta,\qquad(\la^+)^H<\theta .
\end{gathered}
\]
In the positive case $E_p=F_p=M\cap\ww$ is the least exceptional set.
The pointed copies have continuous witness diagrams in a single
level. Condition \eqref{C} is automatic if $\theta\le(\la^{++})^M$.
\end{mainresult}

There are two different quantifier patterns here. For a fixed $p$,
$\rr_p$ implies $\pp_p$ without \eqref{C}. We do not know the converse
in general (Question~\ref{qfixed}). If the assertions are required for \emph{all} word parameters
at once, they are equivalent without \eqref{C}
(Theorem~\ref{allparams}). Corollary~\ref{boundarycase} isolates the
cardinal arithmetic needed for a separation at a single parameter. Corollary~\ref{fixedgap} gives a simultaneous
restriction on the inner models that could witness such a separation.

In Theorem~\ref{choiceless}, $p=\varnothing$ gives the criterion
for $P_1(s,\lambda)$, since $\varnothing\in D$.
The relevant $\HOD$ is computed inside $M$, allowing
$s,p$ as parameters. For the difficult direction one starts with a
solution outside $M$ and builds a tree of partial descriptions of a
witness. Condition \eqref{C} lets the construction use pieces of ordinal
labels available in $M$. If a node on the solution branch were removed
by the pruning procedure, the surviving possibilities for initial
segments would suffice to recover the solution in $M$. The remaining
tree yields a closed copy through the given point.

\Needspace{4.7\baselineskip}
\introhead{Obtaining a positive answer}
There is also a forcing criterion which asks only what happens to the
individual cardinals in $s$. Write $\vt=(\la^+)^V$ for the ground successor.
For an ultrafilter $U$ on $\vt$ let $\PP(U)$ consist of trees of
finite sequences in $\vt$ with a
stem, ordered by refinement. All nodes are comparable with the stem.
At and above it the set of immediate successors must belong to $U$.

\Needspace{5.7\baselineskip}
\pdfbookmark[2]{Theorem D  Preserving the cuts}{statementD}
\begin{mainresult}[Preserving the cuts]\label{automain}
Let $s$ be a ground-model strictly increasing cofinal $\omega$-sequence of
inaccessibles in $\la$. Suppose $U$ is uniform on the ground-model
$\lambda^+$ and the entries
of $s$ remain inaccessible in a $\PP(U)$-generic extension.
In that extension every $\Sigma_1(\Gamma_1)$ family of size greater
than $\lambda$ has a large level and contains a closed copy with continuous witness diagrams.
One may also use any fixed finite tuple of ground-model words as
parameters. Here $V_\lambda$ is computed in the extension.
\end{mainresult}

Preservation of inaccessibility gives this descriptive conclusion.
For a model of $S(s,\la)\land P_1(s,\la)$ one must also preserve the supercompactness
degrees. For example, if in the ground model $S(s,\la)$ holds and
for each $n$ there is a uniform $\ka_n$-complete ultrafilter on
$\la^+$, a diagonal construction gives $S(s,\la)\land P_1(s,\la)\land\rr(\Gamma_1)$ at the original
$s,\la$ with the same $D$ (Corollary~\ref{diag}).

\Needspace{4.7\baselineskip}
\introhead{How much does the sequence remember?}
The two outcomes can coexist even when the limit cardinal, its entire
rank and the ambient universe are held fixed.

\Needspace{5.7\baselineskip}
\pdfbookmark[2]{Theorem E  Two sequences at one limit}{statementE}
\begin{mainresult}[Two sequences at one limit]\label{twosigns}
Let $\Lambda$ be a limit of inaccessible cardinals and
$\lambda<\Lambda$ have cofinality $\omega$. Suppose
$\langle\chi_i:i<\lambda\rangle$ is cofinal in $\lambda$, every
$\chi_i$ is ${<}\Lambda$-supercompact, and
$\sup_{j<i}\chi_j<\chi_i$ for all $i<\lambda$. In a forcing extension
there is an inner model of $\ZFC$ in which
\[
 S(s,\lambda),\quad S(t,\lambda),\quad
 t(2n)=s(n)\ (n<\omega),\quad P_1(s,\lambda),\quad\neg P_1(t,\lambda).
\]
\end{mainresult}

The order of construction is crucial. We first obtain the positive
answer for $s$ and pass to a model $L[q]$, for a subset $q$ of
$\lambda$, in which it still holds. The odd entries of $t$ can
then be chosen so that $V_\lambda$ and $t$ together recover $q$.
This makes the selection of well-orders from Theorem~\ref{negative} available for
$t$. Since $s$ is recovered from $t$ by taking even entries,
$P_1(t,\lambda)$ always implies $P_1(s,\lambda)$. Indeed the graph
of the even restriction is uniquely certified by quantifying over
the two graphs and $\omega$, so its definition can be substituted in
front of any bounded matrix. Theorem~\ref{twosigns} rules out the
reverse implication under its consistency hypothesis.
The least exceptions also distinguish the lists. In this model
the least exceptional set for the smaller list at $t$ is incomparable
under inclusion with the least one for the full list at $s$
(Corollary~\ref{join}).

\Needspace{8\baselineskip}
\subsection{Comparison with earlier work}
At limits of measurables L\"ucke and M\"uller \cite[Theorem~1.1]{LM}
obtain perfect embeddings for $H(\la)\cup\{\la\}$. Here
$H(\la)=V_\la$, and $s$ has hereditary size $\la$.
Theorem~1.2 of \cite{DIL} gives this list. The last parameter in that
theorem is $\la$. The abstract of \cite{DIL} lists $V_\la$. The rank-only
case of Theorem~\ref{negative} makes the distinction essential.
By \cite[Theorem~1.3]{DIL} a given cofinal sequence of measurables
can survive in an inner model where $P_0$ fails. Their Theorem~1.4
allows the entire rank with the critical sequence of a single $I2$
embedding. Theorem~\ref{positive} handles arbitrary sequences witnessing $\Sf$
and identifies the exceptional points individually.

Dimonte and Motto Ros \cite[Corollary~7.1.2]{DMR} prove the $\la$-perfect
set property for $\la$-analytic sets in $\la$-Polish spaces when
$2^{<\la}=\la$, as holds here for cofinally many inaccessible cuts.
For an uncountable strong limit of countable cofinality, Barrera,
Dimonte and M\"uller \cite[Corollaries~3.21 and~4.8]{BDM} derive an
inner model with a measurable cardinal from the property for all
lightface $\la$-$\Pi^1_1$ sets of binary sequences, and $0^\dagger$
from the property for all $\la$-coanalytic sets. Their use of correct
successors in canonical inner models is close to the obstruction
in Proposition~\ref{test}. The parameter restriction matters here.
A tree code and a rank witnessing well-foundedness of the relevant
section give an existential test for coanalytic membership, but a
particular tree code need not be available in $\Gamma_1$.

Schlutzenberg \cite[Theorem~3.3(1)]{Sch} allows arbitrary ordinal
parameters together with elements of $V_\lambda$ at limits of
measurables. Under $I2(\lambda)$ his Theorem~3.11(3) allows
$V_\lambda\cup\{V_\lambda\}\cup\Ord$ and obtains a simply perfect
subset. The tree in his Definition~3.10 has binary splitting. At
countable cofinality its branch space has size $2^\omega<\la$.
The $\la$-branching question for that list is raised separately in
\cite[\S11, Question~5]{Sch}. An arbitrary cofinal sequence is
an additional set parameter, and our results do not settle that
ordinal-parameter question.

Dimonte, Poveda and Thei \cite[Definition~2.20, Setup~5 and Corollary~4.36]{DPT}
start with a sequence of ${<}\Lambda$-supercompact cardinals cofinal
in $\la$, with an inaccessible $\Lambda>\la$. More precisely,
their Setup~5 specifies for each cut an embedding $j_n$ of critical
point $\ka_n$ with $j_n(\ka_n)>\Lambda$ and target closed under
sequences of length $<\Lambda$. We distinguish this formulation
from separate measures for individual targets. They obtain a model
in which every subset of $\B$ in $L(V_{\la+1})$ has the $\la$-perfect
set property. Their conclusion concerns a broader class. Indeed,
whenever the cuts remain inaccessible, $L(V_{\la+1})$ contains
every word and every member of $H_\theta$ by pointed relation
coding on $\la$. Existential tests on such inputs have witnesses
in $H_\theta$ by the collapse argument below. Thus the families
here, transported by the block homeomorphism below, belong to that
model. The homeomorphism can itself be coded by its action on basic
open sets. For the consistency problem we also require a specified
sequence to witness $S$ in the final universe. We verify this separately
wherever we assert it. Our positive construction uses only the old
successor as its alphabet.

We give proofs of the forcing and comparison lemmas used below.
The cited lottery, factorization and singularization results indicate
where the underlying methods enter. The references to numbered results and pages use the listed
preprint versions where available.

\Needspace{8\baselineskip}
\subsection{Proofs and notation}
Figure~\ref{fig:proofs} singles out three ingredients of the proofs.
An arrow points to a theorem using that ingredient, possibly through
an intermediate result. Theorem~\ref{twosigns} uses both the preparation
for Theorem~\ref{negative} and the trees used in
Theorems~\ref{choiceless} and~\ref{automain}.

\begin{mathpanel}
\begin{tikzpicture}[x=1mm,y=1mm,inner sep=0pt,outer sep=0pt,
  every node/.style={align=center},
  uses/.style={line width=.4pt,-{Stealth[length=3.5pt,width=3.3pt]}}]
  \node at (0,0) {\itshape Hulls and traces\\[2pt]
        \footnotesize Theorem~\ref{trace}};
  \node at (44,0) {\itshape Local preparation\\[2pt]
        \footnotesize Lemma~\ref{lottery}};
  \node at (94,0) {\itshape Witness trees\\[2pt]
        \footnotesize Lemmas~\ref{history} and~\ref{prune}};
  \draw[uses] (0,-5.7) -- (0,-14.5);
  \draw[uses] (41,-5.7) -- (31,-14.5);
  \draw[uses] (47,-5.7) -- (58,-14.5);
  \draw[uses] (85,-5.7) -- (64,-14.5);
  \draw[uses] (94,-5.7) -- (94,-14.5);
  \draw[uses] (103,-5.7) -- (123,-14.5);
  \node at (0,-18) {\textbf{\ref{positive}}};
  \node at (30,-18) {\textbf{\ref{negative}}};
  \node at (61,-18) {\textbf{\ref{twosigns}}};
  \node at (94,-18) {\textbf{\ref{choiceless}}};
  \node at (124,-18) {\textbf{\ref{automain}}};
  \node[font=\footnotesize] at (0,-23) {Exceptional set};
  \node[font=\footnotesize] at (30,-23) {Countermodel};
  \node[font=\footnotesize] at (61,-23) {Two sequences};
  \node[font=\footnotesize] at (94,-23) {Successor test};
  \node[font=\footnotesize] at (124,-23) {Preservation};
\end{tikzpicture}
\captionof{figure}{Shared ingredients in the proofs of the five main theorems}
\label{fig:proofs}
\end{mathpanel}
\noindent
For Theorem~\ref{negative} the preparation makes the well-order
codes of Proposition~\ref{test} definable. For Theorem~\ref{twosigns}
we combine the same preparation with the rank bound from
Lemma~\ref{transferlem} and the diagonal forcing of Corollary~\ref{diag}.
We then descend by Theorem~\ref{down} before inserting the odd terms
by Lemma~\ref{insert}. In Theorem~\ref{choiceless} the witness trees
are used with the small stages of Lemma~\ref{estages}. In
Theorem~\ref{automain} they enter through the compression of labels
in Lemma~\ref{compress}.

Several results can be read separately. Section~\ref{more} tests
additional parameters. Section~\ref{bases} separates the existence of
a least structure from the calculation of its height.
Subsections~\ref{blocksection} and~\ref{globalparams} treat selection and
arbitrary parameters. Section~\ref{twoWorlds} keeps the sequence fixed
while changing the universe. Its endpoint preparation is not needed
for Theorem~\ref{twosigns}. Table~\ref{tab:notation} lists the recurring symbols.

\begin{mathpanel}
\captionof{table}{Notation for the parameter lists and comparison models}\label{tab:notation}\par\nobreak\vspace{5pt}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lL{.765\linewidth}@{}}
\toprule
Symbol&Convention\\\midrule
$D,\theta,\ww,\B$&$V_\la,\la^+,\WW,{}^\omega\la$ in the current universe\\
$\vt$&the old successor of $\la$ in a comparison of universes\\
$\Sf,\ S$&fine $\ka_n$-complete ultrafilters at each cut, normal for $S$\\
$\Gamma_0,\Gamma_1,\Gamma(p)$&the smaller list, the full list and $\Gamma_1\cup\{p\}$\\
$P_i(s,\la)$&ordinary positivity for $\Gamma_i$, $i=0,1$\\
$\pp,\rr$&ordinary and ranked positivity for the list in force\\
$\pp_p,\rr_p$&the two assertions for $\Gamma(p)$, $p\in\ww$\\
$\Ms,\Ns,\Cs$&the two structures for $\Gamma_0$ and their common words under $\Sf$\\
$\unq_p$&unique outputs for $\Gamma_0\cup\{p\}$ in Section~\ref{bases}\\
$M,H,\delta$&$M=M(p)=L(D,s,p)$, $H=\HOD^M_{s,p}$ and $\delta=\delta(p)=(\la^+)^M=(\la^+)^H$\\
$F_p,E_p$&unions of small families for $\Gamma(p)$, without and with ordinal arguments\\
$F(s),E(s)$&$F_{\varnothing},E_{\varnothing}$ for the full list at $s$\\
$\rho(Y)$&supremum of $\otp(w)+1$ over well-order codes $w\in Y\subseteq\ww$\\
$\mrk(\chi),\rkp$&the marking property and the code of the continuum pattern\\
$\Krank$&the predicate model $L[p]$ in Sections~\ref{prepare} and~\ref{twoWorlds}\\
$\SC$&the set of ${<}\la$-supercompact cardinals below $\la$\\
\bottomrule
\end{tabular*}
\end{mathpanel}

\noindent
For infinite discrete alphabets $J_i$ of sizes below $\la$ tending to $\la$, $\prod_i J_i$ is
homeomorphic to $\B$. Partition the first alphabet of a tail into countably many nonempty parts.
For a first digit in part $h$ also prescribe the next $h$ digits in all possible ways. This
partitions the tail into exactly $\la$ cylinders, by the finite product bound and cofinality.
Repeat inside each cylinder. A path specifies one point, and the cylinders along it form a
neighborhood base. Using binary blocks cut by $s$ gives \({}^\la 2\cong\B\) and $|\B|=2^\la$.

In particular $|\B|>\la$, so when the exceptional set is small the
pointed conclusion implies the large-family assertion.

\Needspace{8\baselineskip}
\section{Existential definitions and homogeneous hulls}\label{narrow}
In this section and the next it suffices that $s$ is increasing and cofinal and all the cuts
$\ka_n$ are measurable. A unique output means a unique value of the free variable. Its
certificate may have many witnesses. Define
\[
 \Ms=\{a:\text{$a$ is uniquely $\Sigma_1(\Gam)$ definable}\},\qquad
 \Ns=\bigcup_{d\text{ bounded in }\la}
 H_{(\la^+)^{L[s,d]}}^{L[s,d]} .
\]
Use the graph of $s$ and $d$ as separately tagged predicates, interpreted over levels by
restriction. These predicates are available as sets at sufficiently high levels. The parameter
$\la$ is recovered as $\bigcup\ran(s)$, an operation with a bounded verification. The union is
directed under finite joins of bounded predicates. A set of hereditary size at most $\la$ in a
summand retains an enumeration of its transitive closure when a new predicate is joined. A
pointed membership code is a well-founded extensional relation on a set of ordinals with a
designated index, interpreted by transitive collapse. Finite tuples use finitely many designated
indices. Each member of $D$ has such a code bounded in $\la$, since it lies below an
inaccessible cut. Thus $D\sub\Ns$. We use an absolute coding of finite ordinal tuples by
ordering them first by maximum, then length, then lexicographically, with the empty tuple first.
Counting predecessors shows that this coding stays below each uncountable initial ordinal for
tuples below it. Write $a\oplus b$ for the word with the
entries of $a,b$ tagged by $0,1$, respectively, using this coding.
For $s$ use the pairs in its graph. Joining and projecting are uniquely
existential by supplying the order isomorphisms of the predecessor
sets. Thus $L[a,b]=L[a\oplus b]$ for these predicates.

\Needspace{5.7\baselineskip}
\begin{lem}[Homogeneity]\label{hom}
Fix normal measures on the cuts. Consider fewer than $\ka_p$ colorings on finite tuples of
ordinals of types $j\ge p$, a variable of type $j$ ranging below $\ka_j$. Suppose each coloring
has fewer than $\ka_p$ values. There are measure-one sets $I_j\sub\ka_j$ on which each coloring
depends only on the joint order and equality pattern within each type.
\end{lem}
\begin{proof}
We may first restrict each type to ordinals above all earlier cuts. Distinct types then have
disjoint ranges. Fix a pattern and identify repeated arguments. For one type and increasing
arguments induct on arity. For each prefix take the measure-one color for the last argument.
Homogenize these colors by induction, then diagonally intersect the corresponding sets, grouping
prefixes by maximum. For each maximum there are fewer than the critical cardinal many prefixes.
For several types do the largest type first for each assignment of lower arguments. There are
fewer than the largest cardinal many such assignments, so intersect the resulting large sets.
Induct on the remaining types. Finally intersect for all patterns and colorings by completeness.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{lem}[Coding a collapse]\label{hull}
Let a transitive set containing $s,\la$ as elements carry a structure including membership in a
language of size below $\la$. Name fewer than $\la$ additional elements. There is an elementary
substructure of size $\la$ whose collapse fixes $s,\la$ and whose collapsed membership structure
has a presentation of size $\la$ in some $L[s,d]$ for bounded $d$. Each designated collapsed
value is uniquely existentially definable from $s$ and bounded data.
\end{lem}
\begin{proof}
Skolemize using an external well-order. Choose $p>0$ with language size below $\ka_p$, and name
the ordinals below and including $\ka_{p-1}$ individually, as well as $s,\la$. Number the
symbols by ordinals below $\ka_p$. Apply Lemma~\ref{hom} to equality and membership between
pairs of term values, allowing all finite assignments of types. Take the hull of the resulting
$I_j$. For $j\ge p$ its trace on $\ka_j$ contains $I_j$ and thus has order type $\ka_j$. Earlier
cuts are fixed pointwise. The trace on $\la$ has order type $\la$, and the entries of $s$ are
named by evaluation at natural numbers. In more detail, if $X$ is this hull and $\pi$ its
collapse, then for every ordinal $\xi\in X$,
\[
 \pi(\xi)=\operatorname{otp}(X\cap\xi).
\]
Consequently $\pi(\ka_j)=\ka_j$ for all $j$ and $\pi(\la)=\la$. As the domain of $s$ is fixed
pointwise, $\pi(s)(j)=\pi(s(j))$ gives $\pi(s)=s$.

Record, for each pair of terms, type list and joint pattern, the two truth values. This table
uses only the type \emph{indices}, never the generators. Its size and the range of a
set-of-ordinals code for it are bounded below $\ka_p$. In $L[s,d]$ with this table coded by $d$,
form all formal term instances with variables of type $j$ filled by arbitrary ordinals below
$\ka_j$. Read equality and membership from the table. Replacing each ordinal by the
corresponding member of $I_j$ in increasing order identifies the quotient with the hull. Thus
the quotient is well founded and extensional, and the internal collapse agrees with the actual
one. The formal syntax uses symbol numbers alone. No interpretation of the original Skolem
functions is part of the code. The formal instances have internal cardinality $\la$.

For definability, existentially supply the sets of finite lists, the equivalence classes, the
quotient relation and an isomorphism onto a transitive set. One checks a set of finite lists by
requiring that all entries are legal, that the empty list occurs and that every legal one-step
extension occurs. Induction on length gives exhaustiveness. For example, to check that the table
contains the required instances of a fixed term, one quantifies over the supplied list domain
and tests the type bounds using $s$. To check the ordinal coding, one supplies with each code an
order isomorphism from its predecessor set onto the proposed ordinal. All possible predecessors
have entries at most the maximum of the tuple in question, so the predecessor set itself is
checked using the same list domain. Equivalence of instances and membership between the
resulting classes are read from the two recorded bits. Every class must have a representative,
and each instance must occur in its class. The table tests and both directions of the
isomorphism are thus bounded in the supplied sets. A designated term and its finite ordinal
arguments cost only bounded parameters. Uniqueness follows from uniqueness of transitive
collapse. The same verification works for a colored linear order, supplying its isomorphism onto
a specified ordinal instead.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{prop}\label{small}
$\Ms$ is transitive, has size $\la$, and is the least transitive $\Sigma_1$-elementary
substructure of $H_\theta$ containing $\Gam$ elementwise. Moreover $\Ms\sub\Ns$.
\end{prop}
\begin{proof}
Recall $H_\theta\prec_{\Sigma_1}V$. For a bounded test take a hull of size at most $\la$
containing a witness and all elements of the transitive closures of the inputs, and collapse.
The inputs are fixed and bounded truth is absolute.

For a true existential statement with bounded parameters and $s$, name a solution and its
witnesses in a large rank, together with the transitive closures of the bounded parameters
pointwise. Apply Lemma~\ref{hull}. The collapsed solution still works and belongs to both
structures. If the solution was unique it is unchanged. Every element of that solution has a
term representation with a finite tuple of ordinal indices by Lemma~\ref{hull}, so it too is a
designated value in the transitive collapse, so belongs to $\Ms$. This gives transitivity and
inclusion in $\Ns$. There are only $\la$ definitions and every ordinal below $\la$ occurs.

Now substitute unique existential definitions for parameters in $\Ms$, moving their witnesses to
the initial existential block. The preceding argument supplies a solution in $\Ms$. Conversely
any transitive substructure as stated must realize every unique definition with its true value.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{prop}\label{collection}
$\Ms$ satisfies $\Sigma_1$-Collection but fails $\Pi_1$-Collection on $\omega$. No element of
$\Ns$ has the power sets $\Pow(\ka_n)$ for unboundedly many $n$ in its transitive closure.
\end{prop}
\begin{proof}
Fix $d\sub\beta<\ka_n$ and a normal measure $U$ on $\ka_n$. Let $j\colon V\to M$ be its
ultrapower. For a higher cut $\gamma$ each $j(\xi)$ for $\xi<\gamma$ has size below $\gamma$ by
counting functions, and every function $\ka_n\to\gamma$ has bounded range. Hence
$j(\gamma)=\gamma$. Lower cuts and $d$ are fixed. Since one altered coordinate can be restored
using ordinals,
\[
 L[s,d]=L[j(s),d]\sub M .
\]
But $U\notin M$. Otherwise taking complements gives every subset of $\ka_n$ in $M$, hence every
function from $\ka_n$ to itself. The order of their classes modulo $U$ has true type $j(\ka_n)$,
whereas internally it has size below the inaccessible $j(\ka_n)$. This contradicts absoluteness
of the order type. Even $\Pow(\ka_{n+1})$ cannot be in $L[s,d]$, since a pointed relation on
$\ka_{n+1}$ codes $U$ by inaccessibility. More explicitly, $|\operatorname{tc}(\{U\})|\le
2^{\ka_n}<\ka_{n+1}$. Transport membership to an ordinal below $\ka_{n+1}$ and record the
distinguished index of $U$. The resulting relation is coded by a subset of $\ka_{n+1}$. If its
power set belonged to $L[s,d]$, transitivity would put that code there, and the absolute
collapse would recover $U$. For fixed $d$ the argument applies at every sufficiently large $n$.
An element of $\Ns$ belongs to one fixed summand, as does its entire transitive closure. This
proves the claimed omission.

Individually the power sets lie in $D$ and are correct in $\Ms$. The assertion $y=\Pow(s(n))$ is
$\Pi_1$, so collection fails. For a $\Sigma_1$ test collect solutions together with matrix
witnesses in $H_\theta$, possible by regularity of $\theta$. The assertion that such a
collection exists is existential with bounded matrix and reflects by Proposition~\ref{small}.
\end{proof}

From $D$ and $s$ the entire sequence of these power sets is boundedly readable. Conversely,
given that sequence, form the pointed extensional relations on subsets of each cut.
Ill-foundedness is witnessed by a countable descending sequence coded on the same cut. Supplying
collapses or descents for all codes recovers $D$ existentially by taking the set of all pointed
outputs. Every output has rank below the next inaccessible by the size of its relation.
Conversely every element of $D$ has such a code on a sufficiently large cut. In particular a
transitive $\Sigma_1$-elementary structure containing $\Gamma_0$ and a collecting set for these
power sets can recover the sequence from that set. Indeed, for each $n$ select the largest
member of the collecting set consisting entirely of subsets of $s(n)$, by the bounded inclusion
test. It is the true power set. The sequence is now uniquely existential from the data, and so
is $D$.

\Needspace{8\baselineskip}
\begin{lem}[Collecting certificates and iterating operations]\label{recursion}
In $V$ fix the allowed parameters. A partial existential operation has
a single-valued $\Sigma_1$ graph with those parameters.
\begin{enumerate}
\item Bounded universal quantification preserves existential definability.
\item Suppose that two existential tests are disjoint on a specified
domain. Given a set of inputs in that domain on each of which one
test succeeds, the subset passing the first test is uniquely
existentially specified from that set.
\item For a partial existential operation $G$ consider the recursion
$f(\eta)=G(f\res\eta)$. Giving the initial segment of length $\xi$,
or the value at $\xi$ when it exists, is a partial existential
operation of the ordinal $\xi$.
\end{enumerate}
\end{lem}
\Needspace{5\baselineskip}
\begin{proof}
For bounded $\psi$, collection in $V$ gives
\[
  \forall u\in a\ \exists w\,\psi(u,w)
  \quad\Longleftrightarrow\quad
  \exists c\ \forall u\in a\ \exists w\in c\ \psi(u,w).
\]
For (2) give $y\sub a$, the first test on $y$ and the second on
$a\setminus y$, applying (1) twice. Disjointness implies uniqueness.
For a globally single-valued operation we include the domain test
when it is existential, or use disjoint tests on all potential inputs.
For (3) give a function with domain $\xi$ and verify the graph of
$G$ at every earlier restriction by (1). Extend through $\xi+1$ to
give the value at $\xi$. Induction gives uniqueness wherever the
recursion exists. An additional cut-off on the length must itself
be available, for example by supplying an injection of $\xi$ into
$\la$ to express $\xi<\theta$.
\end{proof}
This lemma collects the checks for individual steps. Each application
must still specify how to check the step and which data determine
its output. Collection here takes place in the ambient universe.
\Needspace{11\baselineskip}
\section{Splitting a word on a finite interval of cuts}\label{splitting}
\Needspace{5.7\baselineskip}
\begin{defn}[Full sets and fixed words]\label{fixed}
For $p\le q$ put $\chi=\ka_p$, $\delta=\ka_q$. A set $A\sub\delta$ is \emph{full on $[p,q]$} if
$|A\cap\ka_j|=\ka_j$ for $p\le j\le q$. Its increasing enumeration $e_A\colon \delta\to A$
respects all these cuts. Call $z\sub\delta$ \emph{fixed on $[p,q]$} if there are fewer than
$\chi$ finitary operations on $\delta$ such that
\[
 e_A^{-1}[z]=z
\]
for every full $A$ closed under those operations. Nullary operations are allowed. Use the same
notation for full traces on $\la$, requiring fullness at every cut.
\end{defn}

For example, write each ordinal as $2\cdot\alpha+i$ with $i<2$. The set of positions with $i=0$
is fixed. Close under both maps $\alpha\mapsto 2\cdot\alpha+i$ and the map recovering $\alpha$.
The resulting ordered set is a concatenation of pairs, and its increasing enumeration preserves
the position inside each pair. The next lemma replaces these two positions by the values of
arbitrary finite terms.

\Needspace{8.8\baselineskip}
\begin{lem}\label{split}
Given fewer than $\chi$ operations on $\delta$, an initial segment of length below $\chi$ and
finitely many $z_k\sub\delta$, there is a full set $A$ closed under the operations containing
the segment for which every $e_A^{-1}[z_k]$ is fixed. If none of the $z_k$ is fixed, there are
$\chi$ choices of $A$ whose pullbacks are pairwise distinct for each $k$ separately. For any
word $x\notin\Ms$ and fixed $p$, $x\cap\ka_q$ is not fixed on $[p,q]$ for all sufficiently large
$q$.
\end{lem}
\begin{proof}
Name the segment pointwise, using nullary operations. Close homogeneous generators of types
$p,\ldots,q$ under the given operations, using Lemma~\ref{hom} for comparisons of terms and
their colors in the $z_k$. The resulting $A$ is full. On formal instances of terms the table
induces an ordered quotient of type $\delta$, and the colors in order are precisely the
pullbacks.

For each typed term add the operation that takes a legal filling to the position of its value in
the ordered quotient. To obtain operations in the other direction, choose one representative at
each position. For each $n<\omega$ add the unary operation that recovers entry $n$ of the chosen
filling, using zero if that entry is absent. Extend the operations by zero on illegal inputs.
There are fewer than $\chi$ operations.

Let $T$ be full on $[p,q]$ and closed under these operations. The positions represented by
fillings from $T$ are exactly the members of $T$. Indeed the first group of operations gives one
inclusion, and the recovery operations give the other. For each type $j$ the map $e_T$ takes
$\ka_j$ increasingly onto $T\cap\ka_j$. Applying it to the entries of a filling therefore
preserves and reflects every joint pattern. It induces an order isomorphism from the quotient
onto the positions in $T$, preserving all colors. By uniqueness of increasing enumeration this
isomorphism, in position coordinates, is $e_T$ itself. Thus, writing $w_k=e_A^{-1}[z_k]$, we
have $e_T^{-1}[w_k]=w_k$ for every $k$.

For the multiplicity assertion suppose all the $z_k$ are nonfixed. At step $t<\chi$, for each
earlier pullback $w_k$ include operations fixing it and name a position where it differs from
$z_k$. Regularity keeps the list short. The new enumeration pulls $w_k$ back to itself and pulls
$z_k$ back to a different word, as witnessed by the inverse image of the named position.

Finally if a prefix is fixed, include its fixing operations in the first construction. The
resulting table reads the prefix itself. Infinitely many such tables for one $p$ fit in one
bounded parameter by regularity of $\ka_p$, with their endpoints recorded by natural numbers.
Using the position isomorphisms of Lemma~\ref{hull}, their union uniquely specifies $x$
existentially from $s$ and that parameter.
\end{proof}

\Needspace{8\baselineskip}
\section{One tree of traces}\label{tracesec}
In this section and Section~\ref{exceptions} we assume $\Sf(s,\la)$.
We first obtain the normal measures required by the preceding sections.
For $\ka=\ka_n$, push the fine $\ka$-complete ultrafilter at $\tau=\ka$
forward by $z\mapsto\sup z$. Regularity puts the value below $\ka$.
Every final segment has large preimage by fineness, so the resulting
measure is uniform and $\ka$-complete. Its ultrapower $j$ is well founded
and has critical point $\ka$. Indeed completeness fixes smaller ordinals,
and the identity class is above them all and below $j(\ka)$.
Thus $\{A\sub\ka:\ka\in j(A)\}$ is a normal measure. Indeed if $f$ is
regressive on a large set for this measure, $j(f)(\ka)<\ka$,
so this value equals $j(\xi)$ for some $\xi<\ka$. Thus $f$ is
constant on a large set.
This normalization concerns measures on the cuts only.
The fine ultrafilters on sets of operations below will be used directly.

\Needspace{5.7\baselineskip}
\begin{thm}\label{trace}
Let $(x_k)_{k<m}$ be a nonempty finite or countable list of distinct words outside $\Ms$,
$m\le\omega$. Fix fewer than $\la$ finitary operations $\mathcal F$ on $\la$ and $\beta<\la$.
There are cuts $\delta_i$ increasing to $\la$, cardinals $\chi_i$ tending to $\la$ and full
$\mathcal F$-closed traces $Y_d\sub\la$ for $d\in\prod_{i<\omega}\chi_i$ such that
\begin{enumerate}
\item $\beta\sub Y_d$, $Y_0=\la$ for the all-zero address, and $Y_d\cap\delta_i$ depends only on $d\res(i+1)$.
\item For every $k<m$ the map $d\mapsto e_{Y_d}^{-1}[x_k]$ is a closed embedding. For $i\ge k$
its value below $\delta_i$ determines $d\res(i+1)$.
\item The ranges for distinct words are pairwise disjoint.
\end{enumerate}
\end{thm}
\begin{proof}
There are two tasks at a new level. We need many possible enumerations, and we must prevent
closure under operations at the new level from changing an old trace. The second requirement
concerns even terms using the enumerations produced by the first. We treat these enumerations as
function symbols before deciding which functions they denote.
\Needspace{12\baselineskip}
\begin{mathpanel}
\captionof{table}{Order of choices in the proof of Theorem~\ref{trace}}\label{tab:choices}\par\nobreak\vspace{5pt}
\begin{tabular}{@{}lL{.70\linewidth}@{}}
\toprule
Step & Information fixed at that step\\\midrule
1. Blocks & Choose all endpoints and the active words.\\
2. Candidates & For each possible $H$, prepare the enumerations $e_t$.\\
3. Terms & Treat the candidate-dependent operations as formal symbols.\\
4. Tables & In parallel on all blocks, reduce terms to earlier arguments.\\
5. Realization & Choose a single $H_i$ realizing all rounds on each block.\\
6. Generators & Thin the measure-one sets to realize all reductions.\\
7. Traces & Extend each parent, then separate the children across parents.\\
\bottomrule
\end{tabular}
\end{mathpanel}
\noindent
The order in Table~\ref{tab:choices} matters. No trace is chosen before
the tables for \emph{all} blocks have been fixed.

\Needspace{4.7\baselineskip}
\minorhead{Blocks and choices}
For each pair of distinct input words put one ordinal of their symmetric difference into the
language as a constant. These countably many ordinals need not be bounded in $\la$. We use them
in the final trace, and we will separate different addresses by a second device at finite
levels.

Include these constants in $\mathcal F$, put $\mu=\max(\aleph_0,|\mathcal F|)$ and take
$\delta_{-1}$ a cut strictly above both $\mu$ and $\beta$. At stage $i$ put $b_i=\delta_{i-1}$
and let $\chi_i=\ka_{p_i}$ be the next cut. Choose $\delta_i=\ka_{q_i}\ge\chi_i$ large enough
that $z_k=x_k\cap\delta_i$ is not fixed on $[p_i,q_i]$ for all active $k<m$, $k\le i$, using
Lemma~\ref{split}.

Let $\mathcal I_i$ be all finitary operations on $\delta_i$. Its cardinality is
$2^{\delta_i}<\la$. Fix a fine $\chi_i$-complete ultrafilter $W_i$ on $[\mathcal I_i]^{<\chi_i}$
by $\Sf(s,\la)$ at $\chi_i$ and $|\mathcal I_i|$, transporting along a bijection. For each $H$ in this domain preselect by
Lemma~\ref{split} sets $A_t$ for $t<\chi_i$, full on the block, containing $b_i$, closed under
$H$ and with distinct pullbacks for each active word. Write $e_t=e_{A_t}$, suppressing $H$.
Introduce formal symbols interpreted for this $H$ by
\[
 (t,v)\mapsto e_t(v),\qquad (t,w)\mapsto e_t^{-1}(w),\qquad
 (t,t')\mapsto\min\bigl(e_t^{-1}[z_k]\mathbin{\triangle} e_{t'}^{-1}[z_k]\bigr)
\]
for active $k$, using zero for undefined values.
\hullstep{Splitting survives intersection}
If a full $T$ is closed under these operations
and $t\in T\cap\chi_i$, then
\begin{equation}\label{inter}
 T\cap A_t=e_t[T],\qquad e_{T\cap A_t}=e_t\circ e_T .
\end{equation}
Indeed, if $w\in T\cap A_t$, applying the inverse operation to $(t,w)$ gives a preimage in $T$.
Conversely, the forward operation puts $e_t[T]$ in $T\cap A_t$. For each cut $\ka_j$ in the
block, $e_t$ takes the initial segment $\ka_j$ onto $A_t\cap\ka_j$. The image of $T\cap\ka_j$
thus has size $\ka_j$, which proves that the intersection is full. Uniqueness of increasing
enumeration gives the second identity in \eqref{inter}. The third auxiliary operation puts a
separating position in $T$, so intersecting preserves all distinctions for indices in
$T\cap\chi_i$.

\Needspace{4.7\baselineskip}
\minorhead{Reducing terms to earlier blocks}
Write $c_\xi(v)=v$ for $v<\xi$ and zero otherwise. Start $\mathcal G_i^0$ with zero and the
restrictions of $c_{\delta_i}\circ f$ to tuples below $\delta_i$, for $f\in\mathcal F$. Work
simultaneously for all $i$ in rounds $n<\omega$. For each term $\tau$ using $\mathcal G_i^n$ and
the formal symbols, allow old variables $\vec v$ from $b_i$ and new variables $\vec w$ typed in
$[p_i,q_i]$. Fix a within-type pattern $\pi$ for the latter. For each $H$ record the homogeneous
value of
\[
 c_{b_i}\bigl(\tau^H(\vec v,\vec w)\bigr)
\]
for every old assignment and pattern. Lemma~\ref{hom} gives this value, unique by intersection
of measure-one sets. There are at most $b_i$ entries in the entire table and at most
$2^{b_i}<\chi_i$ possible tables. Consequently one table occurs on a $W_i$-large set.

For $i>0$ each selected term and pattern now yields a function of its old arguments. Adjoin
these functions to $\mathcal G_{i-1}^{n+1}$ together with the preceding language there. The old
arguments remain variables, so each language has size at most $\mu$. For example, suppose a term
at block $i+1$ using an enumeration has value below $b_{i+1}$. Its reduction is available as an
operation at block $i$ in the next round. A term using this new operation might in turn have
value below $b_i$. The following round then puts its reduction at block $i-1$. Choosing the sets
$H_i$ in increasing order of $i$ would not allow these later requirements to be imposed on
blocks already chosen. Every term in the union language uses only finitely many symbols, so
finitely many rounds suffice for that term and one further round supplies its reduction. Put
$\mathcal G_i=\bigcup_n\mathcal G_i^n$. Fineness and completeness give one $H_i$ containing
$\mathcal G_i$ and realizing every selected table for this block. Interpret the formal symbols
accordingly. Shrink the measure-one sets $I_j$ of generators for $p_i\le j\le q_i$ to realize
all reductions simultaneously. There are at most $b_i<\chi_i$ requirements.

\Needspace{5.7\baselineskip}
\begin{ex}[A dependency across two blocks]\label{blocksEx}
Suppose $i>0$, $u<b_i$, and $w$ is a new generator. A value
$f(e_t(w),u)$ can be below $b_i$ even if both $t$ and $e_t(w)$
are large. If $t$ too is a generator of the same type as $w$, the
three patterns $t<w$, $t=w$ and $t>w$ give three unary operations
on $u$ after truncation. For $t$ itself a term in the generators,
substitute this term before reducing. If $u$ is a term from the preceding
block, one more round reduces the composite below $b_{i-1}$.
Thus the old trace is protected without knowing the future digit $t$.
\end{ex}

\Needspace{4.7\baselineskip}
\minorhead{Extending a trace}
Start with $Y_{-1}=\delta_{-1}$. Given the preceding trace $Y_{i-1}$ at a node, let $T$ be the closure of
\[
 Y_{i-1}\cup\bigcup_{p_i\le j\le q_i}I_j
\]
under $\mathcal G_i$ and the interpreted symbols.
\hullstep{Protection of the old trace}
We have $T\cap b_i=Y_{i-1}$. At the first step
this is immediate. Later any term value below $b_i$ is given by its reduction on old arguments,
hence belongs to the $\mathcal G_{i-1}$-closed old trace. For $t\in T\cap\chi_i$ take $Y_i=T\cap
A_t$. Both factors are $\mathcal G_i$-closed. Equation~\eqref{inter} gives fullness and
separation, and $b_i\sub A_t$ preserves the old trace.

\hullstep{Separation across parents}
At the all-zero parent reserve digit zero for $Y_i=\delta_i$. There are fewer than $\chi_i$
parents. Assign the remaining parent--digit pairs in order type $\chi_i$, requiring that no
active output at a new address equal \emph{any} active output at a different address, including
the reserved one. For a fixed earlier output and a fixed active coordinate at the current
parent, at most one candidate is forbidden by \eqref{inter}. There are only finitely many pairs
of active coordinates. Thus a choice always remains.

\Needspace{4.7\baselineskip}
\minorhead{Limits}
Let $Y_d$ be the union along $d$. Its trace at each cut $\delta_i$ is the chosen $Y_i$. Every
tuple and its $\mathcal F$-value eventually lie below the same endpoint, proving closure.
Agreement of traces gives continuity. From level $k$ onwards the $k$th output recovers all
decisions to date. A limit point of its range has a realized prefix at each such level. The
recovered addresses agree by uniqueness and their union realizes the point. This proves
closedness and continuity of the inverse.

To compare $x_k$ at $d$ and $x_l$ at $d'$ with $k\ne l$, first suppose $d\ne d'$. Go beyond
their first disagreement to a level where both words are active. The cross-coordinate exclusion
gives different prefixes. If $d=d'$, the separating ordinal named at the outset is in $Y_d$ by
closure. Its inverse position under the common enumeration distinguishes the two pullbacks.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{cor}\label{avoid}
The embeddings can simultaneously avoid a prescribed set of fewer than $2^\la$ words apart from
their central values, by restriction to a closed copy of $\B$ through zero.
\end{cor}
\begin{proof}
Remove from consideration all nonzero addresses mapping into the forbidden set in any
coordinate. Their number is below $2^\la$, by injectivity and multiplication by $\aleph_0$. In
each clopen shell specified by the first nonzero position, fixing alternate later digits
partitions the shell into $2^\la$ disjoint closed copies of $\B$. Retain one avoiding all
excluded addresses and add the center. This union is closed, and matching shells with those
around zero in $\B$ gives a homeomorphism since the tails of shells form neighborhood bases at
the centers.
\end{proof}

\Needspace{9.5\baselineskip}
\section{The exceptional set and the witnesses}\label{exceptions}
\Needspace{5.7\baselineskip}
\begin{lem}\label{cert}
For an ordinal predicate $p$ given as a set, specifying the $\xi$th object of the canonical
well-order of $L_\alpha[p]$ is a partial $\Sigma_1$ operation of $p,\alpha,\xi$. The orders may
be taken to end-extend one another.
\end{lem}
\begin{proof}
Apply Lemma~\ref{recursion}(3) to levels with their orders, starting
at the empty set and taking unions at limits. Supply
satisfaction tables on each level with all finite assignments as in Lemma~\ref{hull}. Check the
atomic, Boolean and quantifier recursions using the supplied domains. At a successor require
each formula and assignment to give its defined subset and each listed subset to arise this way.
Append new objects by their least definition, ordering first by formula number and then
lexicographically on the fixed-length tuples in the previous order. Supply an isomorphism of the
predecessors of the designated object onto $\xi$. All checks are bounded in the supplied
objects. Induction on the levels gives uniqueness.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{thm}\label{identify}
Under $\Sf(s,\la)$ the two transitive structures coincide. More precisely,
\[
 \Ms=\Ns,\qquad \Ms\cap\Pow(\la)=\Cs.
\]
Their common ordinal height satisfies
\[
 \Ord\cap\Ms=\sup_{d\text{ bounded in }\la}(\la^+)^{L[s,d]}<\la^+ .
\]
\end{thm}
\begin{proof}
Fix bounded $d$. If a word in $L[s,d]$ lies outside $\Ms$, choose a least pair $(\alpha,\xi)$
specifying such a word $x$ by Lemma~\ref{cert}, ordered by maximum and then lexicographically.
In a large rank name $x$, the entire certificate, $\alpha,\xi,s,\la$, and the transitive closure
of $\{d\}$ pointwise. Take for $\mathcal F$ all Skolem terms on ordinal arguments below $\la$,
truncating outputs outside $\la$ to zero.

For every trace $Y$ from Theorem~\ref{trace}, the hull generated by $Y$ meets $\la$ exactly in
$Y$. Collapse fixes $\la,s,d$ and sends $x$ to $e_Y^{-1}[x]$. The certificate remains valid by
bounded absoluteness. In particular coding the tagged graph commutes with the collapse here,
since the ordinal pairing has its own unique certificate and the collapsed inputs $s,d$ are
fixed. Both ordinal indices can only decrease, so the resulting word is either $x$ itself or
belongs to $\Ms$ by minimality. This is impossible for a family of $2^\la$ distinct outputs by
Proposition~\ref{small}.

Every object of $\Ns$ has a pointed membership code on a subset of $\la$ in one of the indicated
models. The code is a word in $\Ms$ by the preceding argument. Its transitive collapse and
distinguished value are uniquely existentially specified, so substitution gives membership in
$\Ms$. The reverse inclusion was proved in Proposition~\ref{small}. The height formula follows
by taking ordinals in the union, with strictness by transitivity and size.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{thm}[Continuous diagrams]\label{diagrams}
Let $M$ be transitive of size $\la$ containing $s,\la$ and the words of Theorem~\ref{trace} as
elements. Expand it by fewer than $\la$ relations, functions and constants, including membership
and names for these objects. The simultaneous copies can be realized by collapses of elementary
substructures of this expansion. From any one output word one can continuously recover the
indexed diagrams, the inverse collapse on indices and the original ranks of its values. At the
center the collapse is the identity.
\end{thm}
\begin{proof}
Use a bijection $h\colon \la\to M$, placing designated constants at bounded indices. Increase
the initial segment required of all traces to fix those indices pointwise. Transport Skolem
functions by $h$, and add to $\mathcal F$ the maps $\xi\mapsto h^{-1}(\xi)$ for $\xi<\la$ and
$i\mapsto h(i)$ when the latter is an ordinal below $\la$, with default zero. Then $h[Y]\prec M$
and $h[Y]\cap\la=Y$. To see this explicitly, let $\pi_Y$ collapse $h[Y]$. The ordinal $e_Y(\xi)$
has exactly $\xi$ predecessors in $Y$, and therefore $\pi_Y(e_Y(\xi))=\xi$. Since each $x_k$ was
named, it follows that
\[
 \xi\in\pi_Y(x_k)\quad\Longleftrightarrow\quad e_Y(\xi)\in x_k.
\]
Thus every coordinate is realized by the same collapse. The Skolem functions ensure that every
existential formula of the expansion true with arguments in $h[Y]$ has an actual witness there.

Index the collapse by $h\circ e_Y$ before collapsing. The inverse collapse on these indices is
precisely this list of original elements. A diagram is topologized by agreement on tuples of
indices below a common bound, using graphs for functions. Lists use agreement on bounded initial
segments. At $\delta_i$ the entire list up to that cut is determined by $Y\cap\delta_i$. This
also determines the diagrams there and the original ranks, uniformly bounded below $\theta$ by
transitivity and size. An output recovers the address continuously by Theorem~\ref{trace}.
Transitivity makes the original ranks strictly increasing along diagram membership, whether or
not they are the ranks after collapse. The all-zero address gives $M$ itself.
\end{proof}

\Needspace{4\baselineskip}
\pdfbookmark[2]{Proof of Theorem A}{proofofA}
\begin{proof}[Proof of Theorem~\ref{positive}]
Proposition~\ref{small} and Theorem~\ref{identify} give the three
descriptions and the least structure. Fix $x\in A\setminus\Cs$ for
a presentation $A$ over $\Gamma_0$.
Take a witness in $H_\theta$ to the presentation at $x$ and let $M$ contain its transitive
closure, the inputs and their transitive closures, and $\la,s$, closing under membership. This
has size $\la$. Name the witness and all elements of the bounded parameter closures
individually. Apply Theorem~\ref{diagrams}, requiring an initial segment long enough for the
given neighborhood. Write the original bounded matrix as $\psi(x,w,\vec p,s)$, with $\vec p$
from $D$. Naming the small transitive closures ensures $\pi_Y(\vec p)=\vec p$, and fullness at
the cuts gives $\pi_Y(s)=s$. The elementary substructure satisfies the matrix on the named
tuple. Its transitive collapse therefore satisfies
\[
 \psi\bigl(e_Y^{-1}[x],\pi_Y(w),\vec p,s\bigr).
\]
By bounded absoluteness the same assertion holds in $V$. Boundedness is essential for this last step.
The diagrams vary continuously, and we do not need a topology on arbitrary transitive sets to
interpret this statement. Apply Corollary~\ref{avoid}. By Theorem~\ref{identify} each member of
$\Cs$ has a uniquely existential definition, so its singleton is an allowed family containing no
copy. All such points must be exceptional. The size is exactly $\la$ by Proposition~\ref{small}
and the singleton words.
\end{proof}

\Needspace{8\baselineskip}
\section{Additional parameters and simultaneous witnesses}\label{more}

Assume $\Sf(s,\la)$ through Corollary~\ref{packages}.
Proposition~\ref{pushed} states its own hypotheses.

The pointed theorem permits us to avoid every exceptional word at once. It also tells us exactly
which word parameters we can add without enlarging the exceptional set. A second question
concerns keeping many witnesses on a single copy.

\Needspace{5.7\baselineskip}
\begin{prop}[Maximality of the parameter set]\label{maximal}
For $A\sub\Pow(\la)$ the following are equivalent.
\begin{enumerate}
\item Every $\Sigma_1(\Gamma_0\cup A)$ family has the conclusion of Theorem~\ref{positive} at
each of its points outside $\Cs$.
\item $A\sub\Cs$.
\end{enumerate}
Only finitely many parameters are used in each formula. If a sequence of words of length
$\eta\le\la$ is supplied as a single parameter, the corresponding criterion is that its tagged
join belong to $\Cs$.
\end{prop}
\begin{proof}
For $x\in A$ the singleton $\{x\}$ is definable with parameter $x$. It contains no copy, so (1)
puts $x$ in $\Cs$. Conversely, by Theorem~\ref{positive} each of the finitely many parameters
used from $A$ can be replaced by its unique existential definition. Quantify the resulting tuple
and its witnesses in front of the matrix. This leaves an equivalent $\Sigma_1(\Gamma_0)$
presentation.

For the last assertion, code the domain by one tagged column containing all indices $i<\eta$. In
another put the pairs $(i,\xi)$ for which $\xi$ is in the $i$th word. Domain markers distinguish
empty entries from missing entries. The coding and the inverse operation have unique existential
certificates by the ordinal tuple convention of Lemma~\ref{hull}. Apply the first assertion to
the one resulting word.
\end{proof}

For example, the entries $x\cap\ka_n$ of the sequence of restrictions of any word $x$ lie in
$V_\la$. Supplied together, they recover $x$ by union. Choosing $x\notin\Cs$ shows why a
sequence supplied as one parameter cannot in general be replaced by permission to use its
entries separately.

\Needspace{5.7\baselineskip}
\begin{cor}[A common copy for many presentations]\label{packages}
Fix $x\notin\Cs$ and $\gamma<\la$. Suppose fewer than $\la$ existential presentations with
parameters in $V_\gamma\cup\{s\}$ hold at $x$. Choose a witness in $H_\theta$ for each. In every
neighborhood of $x$ there is one closed copy through $x$ on which all the presentations hold.
The witnesses have continuous diagrams as in Theorem~\ref{diagrams}, with the prescribed values
at the center and a common rank bound below $\theta$.

The same conclusion holds for an indexed list of true $\Sigma_1(\Gamma_0)$ presentations at $x$
of length $\eta\le\la$ which itself belongs to $\Ms$, allowing the matrices and parameters to
vary with the index. In either version one may impose the avoidance of Corollary~\ref{avoid}.
\end{cor}
\begin{proof}
In the first case take the transitive closure of the data including the chosen witnesses,
$\la,s$ and $x$. This gives a transitive set of size $\la$ since every individual transitive
closure has size at most $\la$. Name each witness and all bounded parameters with their
transitive closures pointwise. The common bound $\gamma$ is used here, since $|V_\gamma|<\la$.
The proof of Theorem~\ref{positive} now verifies each matrix on the same collapse. There are
fewer than $\la$ formulas with finite parameter tuples from $V_\gamma\cup\{s\}$, so this applies
even to the collection of all such existential assertions true at $x$.

For the second assertion let $L$ be the list and let $w$ be the chosen assignment of witnesses.
We cannot simply name all its entries. Instead name $L,w$ and the data certifying a unique
existential definition of $L$. These last data can be taken in $H_\theta$ by
$\Sigma_1$-elementarity, and the bounded parameters of this one definition are fixed pointwise
on their transitive closures.

For each entry take a transitive set containing the tuple under test and the assigned witness,
and a satisfaction table for that set. The data that the indicated formula is bounded and is
true there can be checked by the finite syntax and satisfaction recursions of Lemma~\ref{cert}.
The test also requires that the table at every index refers to the same $x$ and to the value of
$w$ there. Collect the tables as one named assignment. Choose each transitive set to have size
at most $\la$, for instance by taking the transitive closure of the finite set of objects
required at that index. Its satisfaction table has hereditary size at most $\la$, since it uses
only finite formulas and finite assignments. There are at most $\la$ indices. Hence the
assignment of these particular tables has hereditary size at most $\la$ and may be included as a
single named object in the structure of Theorem~\ref{diagrams}.

In the collapsed structure the syntax, assignments and tables still pass the bounded
verification. Without the hypothesis $L\in\Ms$, the collapsed list could have different entries.
The unique definition ensures that the collapse of $L$ is $L$. The collapsed assignment is
therefore verified on its full domain $\eta$, including indices not in the original elementary
substructure. Transitivity and bounded absoluteness establish the required truth in $V$. To read
the assignment continuously include the evaluation relation $(i,z)\mapsto [w(i)=z]$ in the
expansion, false off its natural domain. At a collapsed ordinal index $i$ the original ordinal
is $e_Y(i)$. Its position and that of the corresponding output in the diagram are locally
determined once a large enough cut contains both indices. The entire graph on bounded rectangles
is read from the diagram. The common rank bound and the central values follow from
Theorem~\ref{diagrams}. Restricting the address space for avoidance preserves these conclusions.
\end{proof}

\Needspace{8\baselineskip}
\subsection{How much can a sequence of measures encode?}\label{boundary}
The distinction in Proposition~\ref{collection} concerns a specified object. A different
question arises if a theorem is required for \emph{every} choice of a sequence of measures. Even
within a narrow family of pushforwards, varying the sequence can encode any parameter of
hereditary size at most $\la$.

\Needspace{5.7\baselineskip}
\begin{prop}\label{pushed}
Assume the cuts are measurable and fix a normal measure $U_n$ on each $\ka_n$. The following
three assertions are equivalent.
\begin{enumerate}
\item Every large $\Sigma_1(H_\theta)$ family of words contains a copy.
\item The assertion $P_0$ holds with any one additional sequence of length $\omega$ of elements
of $D$ as a parameter.
\item The assertion $P_0$ holds with any one additional sequence of fine ultrafilters on
$[\ka_n]^{<\ka_n}$ obtained as injective pushforwards of the respective $U_n$.
\end{enumerate}
\end{prop}
\begin{proof}
All the sequences in (2) and (3) have hereditary size at most $\la$. Conversely, code any finite
tuple of parameters from $H_\theta$ by a pointed membership relation on a subset of $\la$, hence
by a word $b$. The sequence $(b\cap\ka_n)_{n<\omega}$ suffices for (2).

For (3) work at a cut $\ka=\ka_n$. Push $U_n$ forward by
\[
 \alpha\longmapsto z_\alpha=
 \alpha\cup\{\alpha+1+\xi:\xi<\alpha,\ \xi\in b\}.
\]
The least missing ordinal of $z_\alpha$ is $\alpha$, proving injectivity. The pushforward $U'$
is $\ka$-complete and fine since each fixed ordinal occurs in every sufficiently late
$z_\alpha$. Its domain is $\bigcup U'$. For $\xi<\ka$ consider the set of domain elements $z$
whose first gap $\gamma$ exceeds $\xi$ and for which $\gamma+1+\xi\in z$. Its preimage is a tail
if $\xi\in b$ and empty otherwise. Membership of this test set in $U'$ therefore reads exactly
the bit $b(\xi)$.

All these tests are bounded once the domains and the ordinal addition tables are supplied, the
latter checked by recursion below the cuts. One can supply a set for each bit test, verifying
both inclusions by quantifying over the corresponding domain. In particular the recovery does
not use a sequence of the original measures. The supplied pushforwards uniquely specify $b$
existentially. Decoding the pointed relation and substituting the resulting parameters preserves
the existential form.
\end{proof}

No normality of the pushforwards is claimed. In particular this argument does not identify the
strength of allowing only sequences of normal measures on the ordinal cuts themselves.
By Theorem~\ref{allparams}, assertion (1) is also equivalent to
ranked positivity with arbitrary finite parameters from $H_\theta$.

\Needspace{8\baselineskip}
\section{Correct successors and bounded order types}\label{obstruction}

We turn to Theorem~\ref{negative}. For the rest of the paper $s$ is an increasing cofinal
$\omega$-sequence of inaccessible cuts unless more is specified. Fix a
coding of binary relations on $\la$ by words using the absolute pairing above. Require the
unused bits to be zero. We first separate the descriptive argument from the forcing needed to
make its parameter available. The next bound is the direct relation-code version of the
boundedness phenomenon in \cite[Lemma~2.2]{DIL}. Their codes use a cofinal sequence of
inaccessibles and an enumeration of $H_\la$. We give the short argument for our coding.

\Needspace{5.7\baselineskip}
\begin{lem}\label{bounded}
If $f\colon \B\to\Pow(\la)$ is continuous and all its values code well-orders of $\la$, their
order types are bounded below $\la^+$.
\end{lem}
\begin{proof}
Form a tree of pairs $(u,v)$ where $u$ is a finite input string and $v$ a finite sequence of
ordinals below $\la$ descending in every order $f(y)$ for $y$ extending $u$. Order by
simultaneous proper extension of both strings. An infinite chain would give an input and an
infinite descent in its order. The tree has size $\la$, so its well-founded rank is below
$\la^+$. For a fixed $y$, embed the tree of finite descents in $f(y)$ into this tree by choosing
successively longer prefixes of $y$ deciding the finitely many comparisons. Continuity gives
such prefixes. The node ending at an element has descent rank equal to its position by
induction, so the root has rank equal to the order type. This gives the bound.
\end{proof}

\Needspace{9\baselineskip}
\begin{prop}\label{test}
If $p\sub\la$ and $(\la^+)^{L[p]}=\la^+$, there is a $\Sigma_1(p,\la)$ family of size $\la^+$
meeting every continuous image consisting of well-order codes in at most $\la$ points. In
$V=L[p]$ the family is $\Delta_1(p,\la)$ relative to the space of words.
\end{prop}
\begin{proof}
In $L[p]$ take the first code of each type in $[\la,\la^+)$. For the existential test supply a
level and order as in Lemma~\ref{cert}, the candidate's ordinal isomorphism and for each earlier
word a coding error, a failure of linearity, a countable descent or an isomorphism to a
different ordinal. Collect these witnesses into one set. End extension ensures that later levels
cannot invalidate the choice. When $V=L[p]$ each nonmember either fails to code a well-order or
has a certified earlier isomorphic code, again an existential test. Lemma~\ref{bounded} bounds
the types in an image, and there is only one chosen code per type.
\end{proof}

Under $\Sf(s,\la)$, Theorem~\ref{identify} implies that no $L[s,d]$
for bounded $d$ computes the successor correctly. Indeed a correct
successor would give more than $\la$ words in $\Cs$, one per order
type below that successor starting at $\la$.
In general Proposition~\ref{test} is a sufficient obstruction.
Failure of its hypothesis for one predicate
alone gives no perfect set theorem by this argument. Our aim now is to make an adequate
predicate uniquely recoverable from the allowed rank parameter. Choosing an arbitrary well-order
of the rank would introduce an extra parameter.

\Needspace{11\baselineskip}
\section{Writing bounded subsets into the continuum pattern}\label{prepare}
\Needspace{5.7\baselineskip}
\begin{defn}[Continuum marks]\label{marks}
Call $\mrk(\chi)$ the following property. For every $a\sub\delta<\chi$ there exists
$\delta<\beta<\chi$ such that the first $\delta$ inaccessibles above $\beta$ are below $\chi$
and, in their increasing enumeration $(\gamma_\xi)_{\xi<\delta}$,
\[
 \xi\in a\quad\Longleftrightarrow\quad 2^{\gamma_\xi}>\gamma_\xi^+ .
\]
The starting position may depend on $a$. Only its existence will be needed to recover $a$ in an
inner model.

\end{defn}

The preparation has two tasks. Below $\chi$, a gap in its support
protects a block of continuum values. In an ultrapower, a gap beyond
$\chi$ permits a lift through a specified additional forcing.
We separate two facts about forcing from the construction of the
gaps.

\Needspace{8\baselineskip}
\begin{lem}[Closure after common forcing]\label{common}
Let $M$ be an inner model of $\ZFC$, let $\nu$ be an infinite ordinal
and assume $({}^\nu M)^V\sub M$. Let $G$ be generic over $V$ for
$\PP\in M$. Then
\[
               ({}^\nu M[G])^{V[G]}\sub M[G]
\]
if either $|\PP|^V\le|\nu|^V$ or $\PP$ adds no $\nu$-sequences of ordinals.
\end{lem}
\begin{proof}
Fix $u:\nu\to M[G]$ in $V[G]$. Its values have names in a bounded
set $A$ of $\PP$-names in $M$. Indeed one may bound the least
possible name ranks and use all names of that bounded rank in $M$.
Equivalently, name ranks for objects of a given rank are bounded
uniformly by induction, using names for their potential members
paired with conditions forcing membership. This latter bound is
computed from the rank and the order inside $M$.

In the size case choose a name $\dot u$ and $p\in G$ forcing that
$\dot u$ has domain $\check\nu$ and values among the evaluations
of names in $\check A$. This is an assertion about a set of names.
For each index take a maximal antichain below $p$ deciding a name
from $A$ for the value there. The indexed antichains with their names
form an array of at most $|\nu|^V$ elements of $M$, hence the array
belongs to $M$ by closure. Mixing in $M$, with arbitrary defaults
away from $p$, gives a name evaluating to $u$.

In the second case well-order $A$ in $M$. In $V[G]$ record for
each value its first name index. The resulting ordinal sequence
belongs to $V$ by hypothesis, hence to $M$ by closure.
Evaluation in $M[G]$ recovers $u$. Neither argument requires
$\nu$ to remain a cardinal.
\end{proof}

\Needspace{7\baselineskip}
\begin{lem}[Small forcing and a fixed degree]\label{smalldegree}
Suppose $\chi\le\tau$ and $\chi$ is $\tau$-supercompact. An order
of size below $\chi$ preserves this degree at the ordinal $\tau$.
\end{lem}
\begin{proof}
Replace the order by an isomorphic $\PP\in V_\chi$. Take a normal
fine ultrapower $j:V\to M$ at $\tau$. The generic $G$ over $V$ is
also generic over $M$, and $j$ fixes the order pointwise. The rule
$j^*(\dot x^G)=j(\dot x)^G$ gives an elementary lift by the forcing
theorem. The seed $j[\tau]$ has internal size below $j(\chi)$.
For $A\sub([\tau]^{<\chi})^{V[G]}$ test $j[\tau]\in j^*(A)$.
This defines a set in $V[G]$ by restricting the ground ultrapower
to a set of names for the subsets under consideration. The seed
belongs to each image cone and the lift fixes indices below $\chi$,
giving fineness and completeness. The image of a choice function
evaluated at the seed is $j(\xi)$ for some $\xi<\tau$, giving
normality. The same argument with a normal measure on $\chi$
and seed $\chi$ preserves measurability.
\end{proof}

\Needspace{9\baselineskip}
\subsection{The local preparation}\label{localprep}
Fix $\chi<\Lambda$ with $\chi$ ${<}\Lambda$-supercompact and
$\Lambda$ a limit of inaccessibles. Fix a delay $\sigma<\chi$.
We modify the lottery preparation of Hamkins
\cite[\S3, pp.~23--24]{Ham} by using directed closed components
and minimizing a local ultrapower image. For inaccessible
$\alpha<\chi$ let $f(\alpha)$ be the first cardinal in
$[\alpha,\chi)$ at which $\alpha$ fails to be supercompact. Use
zero if there is no such failure or if $\alpha$ is not inaccessible.

\Needspace{7\baselineskip}
\begin{lem}[The gap]\label{gaplemma}
For every cardinal $\chi<\nu<\Lambda$ and every inaccessible
$\eta$ between $\nu$ and $\Lambda$ there is a normal fine
ultrapower $j:V\to M$ at $\eta$ such that
\begin{equation}\label{gapA}
 {}^\eta M\sub M,\qquad \crit(j)=\chi,\qquad
 \nu<j(f)(\chi)\le\eta<j(\chi).
\end{equation}
\end{lem}
\begin{proof}
Among the measures at $\eta$ choose one minimizing $j(\chi)$.
Normality and fineness identify the identity seed with $j[\eta]$, of order type $\eta$ and
internal size below $j(\chi)$. Completeness fixes the smaller ordinals. For an $\eta$-sequence
of classes apply the image of the list of representing functions at the successive indices of
the seed, evaluating the resulting functions at the seed. This yields closure, and $V_\eta\sub
M$ by inaccessibility. All smaller degree tests are correct.

A measure at degree $\eta$ in $M$ would be a true such measure. Indeed the common domain has
size $\eta$ and closure supplies all subsets, functions and completeness tests. The order of
functions to $\chi$ modulo that measure would compute the same image of $\chi$ in both
universes. Internally its size is below the inaccessible $j(\chi)$, contradicting minimality.
Thus the failure at $\eta$ gives \eqref{gapA}.
\end{proof}

\Needspace{6\baselineskip}
\minorhead{Definition of the iteration $\PP$}
Use supports bounded at every ground inaccessible up to and including $\chi$. A stage $\alpha$
is active only if it is a ground inaccessible above $\sigma$, is still inaccessible and
satisfies $f[\alpha]\sub\alpha$. At such a stage take the lottery sum of all ${<}\alpha$-directed
closed orders on ordinal domains at most $f(\alpha)^+$, the successor cardinal computed in the
ground of this preparation, including a trivial choice. We allow this extra room for
Lemma~\ref{endpoint}. Stage activity and the choice of closed orders are evaluated in the
intermediate extension, subject to the ground restrictions just specified. Directed closure at
an ordinal bound refers to families enumerated by ordinals below that bound. The lottery has a
new top, with distinct components incompatible.

In taking unions of supports, stages forced to be trivial may always be omitted. A component is
included only when its closure test holds in the stage extension. One may use a conditional name
with the trivial lottery on the inactive case. Each proper initial segment has a presentation in
$V_\chi$ of size below $\chi$. At successors take nice names for order relations on the bounded
domains and mixtures of choices over maximal antichains of the preceding order. Inaccessibility
bounds the number of these codes, and at limits below $\chi$ the full product bound suffices.
Use these presentations uniformly.

\Needspace{7\baselineskip}
\begin{lem}[Size, closure and chain condition]\label{iterorder}
The order $\PP$ has size at most $\chi$, is $\chi$-cc and is directed
closed for families of size at most $|\sigma|$. It preserves the
inaccessibility of $\chi$.
\end{lem}
\begin{proof}
At $\chi$ the direct limit has size at most $\chi$. In a
directed family of size at most $|\sigma|$ the union support is allowed at every relevant
inaccessible. Recursively the common initial strengthening forces directedness of the entries at
the current coordinate, so lower bounds can be named there.

The order is $\chi$-cc. Inaccessibles below $\chi$ are stationary by measurability. In a normal
ultrapower the ordinal $\chi$ is inaccessible and belongs to the image of each ground club by
closure of the club at $\chi$. For a list of $\chi$ conditions press down bounds on the supports
below their inaccessible indices. On a set of size $\chi$ fix the restriction to the resulting
bound by the size estimate. Choose a later index above the entire support of an earlier
condition. The two conditions then agree on their overlap and are compatible.

For $\xi<\chi$ take an inaccessible closure point of $f$ above $\xi$. Up to it the same size
calculation bounds the order by that cut. From it on, coordinatewise lower bounds give closure
for lengths at most $\xi$, since higher inaccessible support bounds remain regular after the
initial forcing. Counting nice names for subsets of $\xi$ proves that $\chi$ stays strong limit.
The chain condition gives regularity.
\end{proof}

\Needspace{8\baselineskip}
\begin{lem}[Lifting through a further order]\label{liftorder}
In the extension by $\PP$, every ${<}\chi$-directed closed order $Q$ of
size below $\Lambda$ forces that $\chi$ is supercompact to each
ordinal target $\tau$ with $\chi\le\tau<\Lambda$.
\end{lem}
\begin{proof}
Let $G*g$ be generic for $\PP*\dot Q$. The last two generics
in Table~\ref{tab:lift} will serve only to construct the lift.
\begin{mathpanel}
\captionof{table}{The four generic filters in the lift of $j$}\label{tab:lift}\par\nobreak\vspace{5pt}
\begin{tabular}{@{}llL{.44\linewidth}@{}}
\toprule
Part of the lift & Filter & Role\\\midrule
Below $\chi$ & $G$ & Original preparation\\
Lottery at $\chi$ & $g$ & Original generic for the chosen $Q$\\
Tail above $\chi$ & $H$ & Auxiliary, lifts $j$ through $G$\\
Image of $Q$ & $h$ & Auxiliary, extends the master condition\\
\bottomrule
\end{tabular}
\end{mathpanel}
For a target $\chi\le\tau<\Lambda$
choose inaccessible $\nu$ above $\chi,\tau$ with presentations of the two-step order and the
order name in $V_\nu$ of size below $\nu$. To obtain such a name decide an ordinal domain below
$\Lambda$ on a member of $G$, take a nice relation name and use a trivial choice off this case.
Choose $j$ as in \eqref{gapA}. For a noncardinal ordinal target use any larger cardinal still
below $\nu$. The first $\chi$ stages of $j(\PP)$ agree with $\PP$, with the same
direct limit. The stage $\chi$ is active since every value of $f$ is below $\chi$ and the
initial forcing preserves inaccessibility, as computed also in the target by closure. The
lottery at $\chi$ can choose $Q$. The target $M[G]$ contains this order and sees directed
closure, since a lower bound for an internal family in the outer universe belongs to the common
order. The chosen domain bound includes the domain of $Q$. At every active stage above $\chi$
the closure-point requirement includes the argument $\chi$. The next active stage exceeds
$j(f)(\chi)>\nu$ by the closure-point requirement. The remaining tail $R$ is therefore closed
for directed systems of size at most $\nu$ in $M[G][g]$.

The common forcing, below the chosen lottery option, has size below
$\nu$. By Lemma~\ref{common}, $M[G][g]$ is closed under external
$\nu$-sequences of its elements. Thus every descending sequence in
$R$ of length at most $\nu$ belongs to that model and has a lower
bound. Take $H$ generic for $R$ in an auxiliary extension.
Lift $j$ through $G$ using $G*g*H$, since every original condition has
bounded support and is fixed. The pointwise image of $g$ under the lift belongs to $M[G][g][H]$
by the ground restriction of $j$ to the ordinal domain. It is directed of size below $j(\chi)$
and has a master condition in the image order. That order below the master condition is
externally closed through $\nu$ by Lemma~\ref{common}, now applied
to $H$ since $R$ adds no $\nu$-sequences of ordinals. Taking $h$
generic below the master condition gives the lift $j^*$ on $V[G][g]$.

Derive the measure on $[\tau]^{<\chi}$ by testing $j[\tau]\in j^*(A)$. The seed has internal
size below $j(\chi)$, giving fineness and normality, and the critical point gives completeness.
This is a set by using the ground ultrapower on a set of names for the subsets being tested. The
common forcing has size below the inaccessible $\nu$, so there are fewer than $\nu$ tests. The
auxiliary forcings add no such sequences of bits. For clarity, let $\langle
A_\xi:\xi<\rho\rangle$ enumerate $\Pow([\tau]^{<\chi})$ in $V[G][g]$, with $\rho<\nu$. The set
\[
 \{\xi<\rho:j[\tau]\in j^*(A_\xi)\}
\]
in the auxiliary extension is already in $V[G][g]$ by closure. Reading this set against the
enumeration recovers the measure. The seed belongs to every image of a fine cone. If a function
selects a member of its argument on a measure-one set, its image at the seed is $j(\alpha)$ for
some $\alpha<\tau$, so the function is constantly $\alpha$ on a measure-one set. This verifies
normality for the recovered measure. Intersections of length below $\chi$ are handled by the
fact that their index ordinals are fixed.
\end{proof}

\Needspace{7\baselineskip}
\begin{lem}[Coding by density]\label{codemarks}
If a measurable cardinal lies strictly between $\chi$ and $\Lambda$,
then $\PP$ forces $\mrk(\chi)$.
\end{lem}
\begin{proof}
Fix $0<\delta<\chi$. Unboundedly many candidate stages $\alpha>\delta$ above the delay are
inaccessible closure points at which the initial order forces that $\alpha$ remains inaccessible
and the first $\delta$ inaccessibles above it are bounded below some inaccessible
$\zeta<f(\alpha)$. To see this, choose a measurable between $\chi$ and $\Lambda$ and $\nu$ above
it. In $M$ use $\chi$ as candidate for the image statement. Its initial order is $\PP$,
preserving its inaccessibility by the calculation above. There are sufficiently many ground
inaccessibles between $\chi$ and the measurable by stationarity and agreement through $V_\nu$.
Small forcing preserves them. Inequality~\eqref{gapA} gives the required room. Reflect back
above any prescribed bound below $\chi$.

By the chain condition each name for a subset of $\delta$ has a nice name supported below a
fixed stage. Above that stage and the support of a given condition choose a candidate. In its
intermediate model let $a$ be the interpreted subset. Choose the lottery option which iterates
with full support along the indicated $\delta$ inaccessibles. At position $\gamma=\gamma_\xi$
use
\[
 \begin{cases}
  \operatorname{Add}(\gamma,\gamma^{++}) &\xi\in a,\\
  \operatorname{Coll}(\gamma^+,2^\gamma)&\xi\notin a .
 \end{cases}
\]
Arithmetic is evaluated at the current stage. The first order uses partial binary functions on
$\gamma^{++}\times\gamma$ of size below $\gamma$. It is $\gamma^+$-cc. Indeed take an elementary
substructure of size $\gamma$ containing the family and all smaller ordinals, closed under
shorter sequences using $\gamma^{<\gamma}=\gamma$. For a condition outside it the restriction to
internal domain entries belongs to the structure. Some internal member of the family extends the
restriction, and its entire domain is internal by a short enumeration. The two are compatible.
Hence both successors survive, and distinct generic columns give the required strict inequality.
The second order uses partial functions from $\gamma^+$ to the old $2^\gamma$ of size below
$\gamma^+$. Closure preserves $\gamma^+$ and adds no subsets of $\gamma$, while density gives a
surjection onto the old power.

Before each indicated inaccessible the earlier iteration has size below it by the same nice-name
and product bounds, since its length is smaller too. Thus the indicated inaccessibles survive.
The later stages are sufficiently closed to preserve each bit and its successors. No new
inaccessible can appear, since a ground failure of cardinality, regularity or the strong limit
property persists at a surviving inaccessible candidate. At a later coding position the closure
reaches beyond the two successors at every earlier position. The entire coding iteration has a
presentation of size below $\zeta$ and is ${<}\alpha$-directed closed by coordinatewise recursion.
It is therefore an available lottery option. The rest of $\PP$ has no active stage up to
$f(\alpha)$ and preserves the block by closure. Indeed below the chosen component the prefix has
size $<\zeta$. Thus all ground inaccessible support bounds from $\zeta$ on are still regular,
and the remaining iteration admits lower bounds for descending sequences of length $\le\zeta$ by
the same union-of-supports recursion. The candidate $\alpha$ itself serves as the starting
position $\beta$, since no intervening inaccessible can be created. This proves density for the
given name, and the empty word needs no coding.
\end{proof}

\Needspace{9\baselineskip}
\begin{lem}[Local preparation]\label{lottery}
Suppose $\chi<\Lambda$ is ${<}\Lambda$-supercompact, $\Lambda$ is a limit of inaccessibles and
there is a measurable strictly between $\chi$ and $\Lambda$. Given $\sigma<\chi$ there is an
order $\PP$ of size at most $\chi$, directed closed for families of size at most
$|\sigma|$, preserving inaccessibility of $\chi$ and forcing $\mrk(\chi)$. In the prepared universe
every further ${<}\chi$-directed closed order of size below $\Lambda$ leaves $\chi$ supercompact
to each target below $\Lambda$.
\end{lem}
\begin{proof}
Use the iteration defined after Lemma~\ref{gaplemma}. Its order
properties are Lemma~\ref{iterorder}, preservation after further
forcing is Lemma~\ref{liftorder}, and the marks are supplied by
Lemma~\ref{codemarks}.
\end{proof}
\Needspace{8\baselineskip}
\subsection{The countermodel}\label{negativeconstruction}
The forcing writes the marks. Passage to an inner model turns them
into a definable choice of representatives. Table~\ref{tab:negative}
distinguishes the three universes.
\begin{mathpanel}
\captionof{table}{The universes in the proof of Theorem~\ref{negative}}\label{tab:negative}\par\nobreak\vspace{5pt}
\begin{tabular}{@{}lL{.72\linewidth}@{}}
\toprule
Universe&Data used for the counterexample\\\midrule
$V$&A sequence $s$ witnessing $S(s,\Lambda)$.\\[2.2pt]
$W$&The same $s,\Lambda$ with marks at all cuts, after countably many preparations.\\[2.2pt]
$\Krank=L[p]^W$&The bounded sets of $W$ at the chosen limit and the well-order of the predicate model. Its successor is computed in $\Krank$.\\[2.2pt]
\bottomrule
\end{tabular}
\end{mathpanel}
\Needspace{4\baselineskip}
\pdfbookmark[2]{Proof of Theorem B}{proofofB}
\begin{proof}[Proof of Theorem~\ref{negative}]
Write $\Lambda$ for the original limit in Theorem~\ref{negative}. It is a limit of inaccessibles
and there is a higher measurable below it above each cut. Iterate Lemma~\ref{lottery} at
$\chi_n=s(n)$ with full support for $\omega$ steps, using delays $\omega$ and then $\chi_{n-1}$.
Each finite segment before stage $n$ has a presentation of size below $\chi_n$ by
inaccessibility. Lemma~\ref{smalldegree} preserves all the required
higher degrees and measurables. Higher inaccessible targets survive
by the size bound. Thus the preparations remain available.
After stage $n$ each finite stretch of the remaining iteration has
size below $\Lambda$ and is ${<}\chi_n$-directed closed, so
Lemma~\ref{liftorder}
applies.

At the infinite endpoint the tail after stage $m$ is ${<}\chi_m$-directed closed by choosing lower
bounds recursively with names and using full support. It preserves $V_{\chi_m}$ as computed just
after stage $m$, by induction on ranks of size below $\chi_m$. In particular $\mrk(\chi_m)$
persists. For a degree of $\chi_n$ take $m>n$ with the target below $\chi_m$. At that finite
stage a measure exists, and all subsets, functions and sequences testing it lie in the preserved
rank. Here the choice of $m$ may depend on the target. For example, a test of normality at
$\tau$ uses functions on $[\tau]^{<\chi_n}$ with values in $\tau$. Their graphs and the whole
power set of the domain occur below $\chi_m$ as soon as $\max\{\tau,\chi_n\}<\chi_m$. The same
rank bound holds for sequences of length below $\chi_n$ testing completeness. We therefore do
not need the infinite tail after stage $n$ to have size below $\Lambda$. This proves
$S(s,\Lambda)$ in the extension $W$.

For the assertion at the original limit take $\la=\Lambda$ and $t=s$ in $W$. For the rank-only
version take the least $\la\le\Lambda$ for which the cardinals below $\la$ satisfying the marking property and
${<}\la$-supercompactness contain an increasing cofinal $\omega$-sequence. In this case their
entire set has order type $\omega$. Otherwise the supremum of its first $\omega$ members is
smaller and still works, by restricting the degrees and keeping the same marks. Write $t$ for this
enumeration.

For later reference call the following word the \emph{rank pattern}.
In two tagged columns $\rkp$ records the inaccessibles below $\la$
and those among them on which $2^\gamma>\gamma^+$. In the first
case take $p=\rkp\oplus s$, with disjoint tags for the pattern
and the graph of $s$. In the second take $p=\rkp$. In $\Krank=L[p]^W$
every $a\sub\delta<\la$ can be read from $\rkp$ with individual
ordinal parameters $\delta,\beta$, by $\mrk(\chi)$ at a cut $\chi>\delta$. Use the recorded positions, without recomputing inaccessibility in $\Krank$. Every
object of $V_\la^W$ has a bounded pointed relation code since there are cofinally many
inaccessible cuts. Collapse is absolute. Consequently
\[
 V_\la^\Krank=V_\la^W .
\]
Here equality as sets also holds internally, since the transitive model can form its own rank.
The degree and mark tests below $\la$ are now absolute, so the second enumeration $t$ belongs to
$\Krank$ as well. In either case $\Krank\models S(t,\la)$.

Inside $\Krank$ the predicate $\rkp$ is uniquely existentially specified from $D=V_\la$. Read
$\la=\Ord\cap D$ and check both columns by bounded quantification over $D$, which contains all
relevant power sets and maps below higher inaccessible cuts. Ordinal pairing can be certified by
the order isomorphisms of bounded predecessor sets. Thus $p$ has exactly the stated parameter
cost. Since $\Krank$ satisfies $V=L[p]$, Proposition~\ref{test} inside $\Krank$ gives the required family.
Its successor and its continuous maps are computed in $\Krank$ throughout.
\end{proof}

\Needspace{8\baselineskip}
\section{What the elementary structure detects}\label{bases}
The equality in Theorem~\ref{identify} uses two different facts.
First, a witness can be placed in a small constructible model.
Second, the height of the resulting elementary structure reaches the
successors of all the relevant models. Separating these facts helps
explain why the proof changes for the rank parameter.

\Needspace{5.7\baselineskip}
\begin{defn}[Unique outputs]\label{updef}
In this section use the list $\Gamma_0\cup\{p\}$ for one
additional object $p\in H_\theta$. In particular $D$ is not
automatically named. Let $\unq_p$ be the set of all objects uniquely
specified by existential formulas with finite tuples from this list.
Thus $\unq_{\varnothing}=\Ms$.
\end{defn}

\Needspace{5.7\baselineskip}
\begin{prop}[A basis test for arbitrary objects]\label{basis}
The following three conditions on the list are equivalent.
\begin{enumerate}
\item Every true existential assertion over the list has a witness tuple whose entries belong to $\unq_p$.
\item $\unq_p$ is transitive and $\Sigma_1$-elementary in $H_\te$.
\item Every true existential assertion over the list admits a witness tuple with a pointed
membership code on a subset of $\la$ that is itself a unique existentially definable word over
the list.
\end{enumerate}
When these hold, $\unq_p$ is the least such transitive substructure and satisfies $\Sigma_1$-Collection.
\end{prop}
\begin{proof}
Unique definitions can be substituted into existential formulas without increasing complexity.
Under (1), for any $a\in \unq_p$ apply the test also to the existence of an enumeration with domain
$\la$ of a transitive set of size $\le\la$ containing $a$. Such a set and enumeration exist in
$H_\te$. Evaluation at ordinals $<\la$ gives all elements of $a$ in $\unq_p$. The same substitution
and (1) now give elementarity by bounded absoluteness. Under (2) ask inside the substructure for
the witnesses and a code of their joint transitive closure, with a verifying collapse. This is
existential, so the code belongs to $\unq_p$. Conversely the collapsed values of a specified
well-founded extensional code with given pointers are uniquely existential from it. This proves
(3) implies (1). Every competing elementary substructure must contain the true unique outputs.
For collection over an element, collect solutions and all bounded-matrix witnesses in $H_\te$ by
regularity, and reflect the existential assertion that such a collection exists.
\end{proof}

For a word $p$ write
\[
 K_d=L[s,p,d],\qquad N_p=\bigcup_{d\text{ bounded}} H_{(\la^+)^{K_d}}^{K_d},\qquad
 \eta_p=\sup_{d\text{ bounded}}(\la^+)^{K_d}.
\]
The following condition on the inner models has no uniqueness requirement.
\[
 \tag{B0}\label{B}
 \text{every true existential sentence over the list is true in some }K_d
 \text{ containing its inputs.}
\]
Bounded parameters can be added to $d$ by membership codes. The sentences here are about the
universe with the listed parameters, or equivalently about $H_\te$.

\Needspace{10.7\baselineskip}
\begin{thm}[Exact height criterion]\label{height}
Condition \eqref{B} is equivalent to $\unq_p\sub N_p$ and $\unq_p$ being transitive
$\Sigma_1$-elementary in $H_\te$. Under this condition put $\sigma_p=\Ord\cap \unq_p$. Then
\[
\begin{gathered}
 \unq_p=\bigcup_{d\text{ bounded}} L_{\sigma_p}[s,p,d],\qquad
 \sigma_p\le\eta_p,\\
 \unq_p=N_p\ \Longleftrightarrow\
 \unq_p\cap\ww=N_p\cap\ww\ \Longleftrightarrow\ \sigma_p=\eta_p .
\end{gathered}
\]
Thus the full identification with the least transitive elementary substructure and the
constructible words holds precisely under the basis and height conditions, if the identification
requires the unique outputs to form that substructure.
\end{thm}
\begin{proof}
Suppose \eqref{B}. In a witnessing $K_d$ choose the first tuple satisfying the bounded matrix in
the canonical well-order. The search is existentially verifiable by a hierarchy certificate as
in Lemma~\ref{cert}, checking the matrix and all predecessors in an end-extending order. The
constants for the original inputs are supplied, and their occurrence in the certified level can
be required. This gives a unique tuple for this $d$, so Proposition~\ref{basis} applies. A
unique output lies in one $K_d$ and has hereditary size $\le\la$ there by taking a hull inside
$K_d$ fixing the inputs. The collapsed solution is still an actual solution, hence unchanged.
For the converse use elementarity of $\unq_p$ and put the finitely many witnesses and inputs
together in one summand, by joining the predicates. Bounded truth is absolute.

The ordinal $\sigma_p$ is a limit, since unique outputs are closed under ordinal successor. For
every $\alpha<\sigma_p$ the level $L_\alpha[s,p,d]$ is itself a unique existential object from
parameters in $\unq_p$, by the same certificates. Transitivity gives inclusion of all its members.
The inverse pairing and evaluation operations needed here are uniquely existential by
Lemma~\ref{hull}. Conversely, for $x\in \unq_p$ choose $d$ with $x\in K_d$. Existence of a
certified level containing $x$ reflects to $\unq_p$, so the witnessing index is below $\sigma_p$.

Each element of $H_{(\la^+)^{K_d}}^{K_d}$ occurs before $(\la^+)^{K_d}$ in the indicated
hierarchy. Indeed in $K_d$ collapse an elementary hull of size $\la$ containing a certificate of
its appearance and fixing the input predicates, the object and their transitive closures
pointwise. The collapsed level certificate gives the same object with index below the internal
successor. This proves equality at equal heights. Equality of the word parts gives equality
throughout by pointed codes in each summand and unique collapse in $\unq_p$. Finally equality
throughout implies equality of heights.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{cor}[A maximum forces strictness]\label{strict}
Suppose \eqref{B} and $D\in K_{d_*}$ for some bounded $d_*$. Then $\sigma_p<\eta_p$. In
particular the existence of the least substructure supplied by the basis test alone does not
identify its words with the relative constructible words. Whenever the full identification in
Theorem~\ref{height} holds, $\unq_p$ fails even the instance of $\Pi_1$-Collection on $\omega$
asking for $y=\Pow(s(n))$.
\end{cor}
\begin{proof}
Write $K=K_{d_*}$. It contains every bounded $d$, so all $K_d\sub K$ and $N_p=H_{(\la^+)^K}^K$.
The actual base existential truths agree with those of $K$ by \eqref{B}. In $K$, using
satisfaction in $H_{(\la^+)^K}^K$, collect the outputs of \emph{internally} single-valued base
assertions. The set has internal size $\le\la$, since $D$ is the true rank and has size $\la$ in
$K$. Indeed, each externally unique output has a solution tuple in $K$ by \eqref{B}, and hence
one in its internal $H_{(\la^+)^K}$ by the small hull argument there. Bounded absoluteness
excludes a second value. Thus every externally unique output is on this list. Its ordinals are
thus bounded below the regular internal successor. This proves strictness.

If the indicated collection held under the full identification, one summand would contain a
collecting set, hence each actual power set by transitivity and correctness on bounded subsets.
It would contain every member of $D$ by bounded pointed relation codes and absolute collapse.
The common rank is then a set there, contradicting strictness. Each individual power set does
belong to $D$, so the antecedent of this instance is true.
\end{proof}
\Needspace{5.7\baselineskip}
\begin{rem}\label{basenote}
For the unexpanded list and measurable cuts the basis follows from
Proposition~\ref{small}. Under $\Sf(s,\la)$ the height equality follows
from Theorem~\ref{identify} and the word criterion in Theorem~\ref{height}.
The strictness proof works for every word with the
basis property. It also gives a second proof of the collection failure in
Proposition~\ref{collection} once Theorem~\ref{identify} is known.
\end{rem}

\Needspace{8\baselineskip}
\section{Witness trees and bounded ranks}\label{transfer}
A correct successor supplies enough order types to obstruct copies.
For the converse we need a way to turn a single solution outside a
comparison model into many solutions of bounded rank. We first specify
the trees carefully. At a singular cardinal, even a sequence of
individually finite waiting times can be unbounded on a bounded block.

Recall Definition~\ref{levels}. For every existential presentation
with parameters in $H_\theta$,
\[
                 X=\bigcup_{\alpha<\theta}X_\alpha .
\]
Indeed $H_\theta\prec_{\Sigma_1}V$ as in Proposition~\ref{small}.
The transitive closure of the finite tuple of inputs, output, witness
and $\la$ has size $\le\la$, so the usual rank function is bounded
below $\theta$ there. When comparing universes we work throughout
in the larger one unless a model is indicated.

\Needspace{5.7\baselineskip}
\begin{lem}[Histories]\label{history}
There are trees of height at most $\omega$ with a word prefix on each
node, ordered by end extension, as follows.
\begin{enumerate}
\item For $\alpha<\theta$ and parameters in $H_\theta$ a tree of size
$\le\la$ projects exactly to $X_\alpha$.
\item Let $B$ be an inner model of $\mathsf{ZF}$ containing $D,s$
and satisfying \eqref{C} with $B$ in place of $M$, in the external sense
of Definition~\ref{compdef}. For parameters in $\Gamma_1$ and finitely
many words in $B$, there is a tree in $B$ whose external branches
project exactly to $X$. If $B$ satisfies choice, we can instead use
any finite tuple in $H_{(\la^+)^B}^B$.
\end{enumerate}
In both cases an infinite branch gives an actual witness diagram.
After round $n$ its domain, membership and all labels on indices below
$\ka_n$, as well as the output below $\ka_n$, are fixed. The same
construction works with no output variable, or with a fixed
output $x$ (in (2) we require $x\in B$ for the restricted tree
to be constructed in $B$).
\end{lem}

\begin{proof}
A branch must pin down the actual parameters, eliminate spurious
members in their copies, and make the diagram well founded. The first
two tasks permit finite delays. Labels have to be visible as soon
as their positions appear. We specify the data and then prove
soundness, completeness and the assertion about the tree itself.

\Needspace{5\baselineskip}
\minorhead{Dictionaries}
A dictionary is a bijection $v:I\to Z$ onto a transitive set, with
increasing sets $I_m$ of visible entries exhausting $I$.
Write $d'\in^*d$ if $v(d')\in v(d)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In (1), and in (2) when using choice in $B$, let $Z$ be the
transitive closure of the set consisting of $\la$ and the parameters.
Use $I\sub\la$ with $I_m=I\cap\ka_m$. Give $\xi<\la$ the index
$2\cdot\xi$ and use indices of the form $2\cdot\xi+1$ for the
remaining entries. Fix this dictionary once, inside $B$ in (2).
\item In the choice-free version of (2) take $Z=D$ and
$I_m=\{(k,\xi):k\le m,\ \xi<\ka_k\}$. At round $m$ supply a bijection
\[
 v_m:\{m\}\times\ka_m\ \longrightarrow\
 V_{\ka_m}\setminus\bigcup_{k<m}V_{\ka_k}.
\]
The target has cardinality $\ka_m$ by inaccessibility, and each
bijection belongs to $D$. Only the finite lists already supplied
are used inside $B$. The union along an external branch gives $v$.
\end{enumerate}
For $d\in I_m$, whether $v(d)\in x$ is determined by $x\cap\ka_m$
in either convention. In (i) this follows from the indexing of
ordinals. In (ii) an ordinal at a visible slot is below $\ka_m$.
The membership tests on old slots never change.

\Needspace{6\baselineskip}
\minorhead{Diagrams}
Write $\psi(x,w,\vec b)$ for the bounded matrix. Use positions
$A\sub\la$, a relation $\varepsilon$ on $A$, a label map
$r:A\to\theta$, an injection $\iota:I\to A$ and distinguished
positions $c_x,c_w,c_\la,\vec c_b$. Constants may coincide. Impose
the following requirements.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3.1em]
\item The relation is extensional, and $u\mathrel{\varepsilon}u'$
implies $r(u)<r(u')$.
\item The predecessors of $\iota(d)$ are exactly the $\iota(d')$
for $d'\in^*d$.
\item The predecessors of $c_x$ are exactly the $\iota(d)$ with
$v(d)\in x$. For an input $b$ among $\la,\vec b$ use
$c_b=\iota(v^{-1}(b))$ under (i). Under (ii) require the predecessors
of $c_b$ to be precisely the $\iota(d)$ with $v(d)\in b$.
Indeed all these inputs are subsets of $D$, including $D$ itself.
\item $(A,\varepsilon)\models\psi[c_x,c_w,\vec c_b]$.
\end{enumerate}
Apart from comparing labels, these are finitely many first-order
requirements on the two sorts, using the graph of $\iota$ and
the indicated dictionary predicates. In particular (D2) includes
the assertion that every predecessor of a dictionary image has a
preimage. Put the tests in prenex form, relativizing variables to
their sorts. Replace existential variables by auxiliary functions
of the preceding universal variables, with constants treated as
nullary functions. This leaves universal tests with quantifier-free
matrices. In the complete structure the sorts are nonempty. The
auxiliary functions may use defaults off the required arguments.

\Needspace{6\baselineskip}
\minorhead{Histories}
In (1) fix an injection $b_\alpha:\alpha\to\la$ and take
$L_m=b_\alpha^{-1}[\ka_m]$. In (2) use all increasing finite lists
of pieces $L_m\sub\theta$ in $B$, each of size $<\la$ in $B$.
The ordinal $\theta$ is available there as an ordinal of $B$, whether or not it is the internal successor. A history through round
$n$ gives at each $m\le n$ the following data.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.1em]
\item Give $A\cap\ka_m$, the entire relation on that block, the
graph of $\iota$ on $I_m\times(A\cap\ka_m)$ and the labels on
$A\cap\ka_m$, all in $L_m$.
\item Give $x\cap\ka_m$ and, in (ii), the new bijection $v_m$.
\item When a tuple of arguments of an auxiliary function first
becomes visible, give it a \emph{deadline}, a natural number at
least the current round. Give its value at that deadline, in the
sort visible by then. Nullary arguments are present from round zero.
\end{enumerate}
Retain earlier data exactly under restriction, comparing labels
as ordinals. Check the label inequalities immediately and each
universal instance as soon as all its terms are evaluated. This rule
also applies to logical tests expressing totality and functionality of
the dictionary map. Take all such histories ordered by end extension,
with the empty history as root.

\hullstep{Claim 1. Every branch gives an actual witness}
Every fixed tuple becomes visible and each required value is
eventually given. Induction on the terms proves that every instance
is checked. Thus (D1)--(D4) hold. The labels give well-foundedness.
In the transitive collapse $\pi$, induction using (D2) gives
$\pi(\iota(d))=v(d)$. By (D3) the output and inputs collapse to the
intended objects. Bounded absoluteness gives
$\psi(x,\pi(c_w),\vec b)$ by (D4). The collapsed set has size
at most $\la$, and in (1) its labels $r\circ\pi^{-1}$ lie in $\alpha$.

\hullstep{Claim 2. Every required solution admits a branch}
Take a witnessing transitive set for $X_\alpha$ in (1).
In (2) take one of size $\le\la$ with labels below $\theta$,
including $D$ when using (ii). This is possible in $V$ since
$|D|=\la$. In (2) use \eqref{C} for the order type of its labels,
which is below $\theta$. Take successive finite unions of the
resulting pieces and embed the label order increasingly into their
union. Use these new labels. For a preliminary enumeration of the
set without repetitions in type at most $\la$, give each element
the first round $m$ at which both its index is below $\ka_m$ and
its label belongs to $L_m$. The elements assigned to $m$ number at
most $\ka_m$, so put them at distinct positions in
$[\ka_{m-1},\ka_m)$, starting the first interval at zero. Thus
(H1) is met without delaying any label. Choose the dictionary
bijections and Skolem functions in $V$. For each tuple use the
first permitted round at which its value is visible as deadline.
The resulting restrictions form a branch.

\hullstep{Claim 3. The trees have the required size and location}
In (1) record labels by their $b_\alpha$-indices. A record through
round $n$ uses finitely many relations and functions on sets of
size at most $\ka_n$, with values in such sets. There are at most
$2^{\ka_n}<\la$ possibilities. Summing over $n$ gives the size
bound. In (2) form the tree in $B$ by power set and separation.
Each of the finitely many pieces from an external history in Claim~2
belongs to $B$ and has increasing enumeration there of order type
below $\la$. Code labels by their positions in these enumerations.
All remaining variable data have bounded codes in $D$, including
the finitely many bijections in (ii). The tests on a given record
are absolute. Thus these external histories really are in the tree
formed in $B$. For a fixed $x$, retain the histories whose output
prefixes agree with $x$. This restriction is available inside $B$
when $x\in B$. For a sentence without output omit the corresponding
constant and bit tests.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{ex}[Two bits and two deadlines]\label{historyEx}
Consider $\exists w\,(w\subseteq x\land w\cap p\ne\varnothing)$
for a fixed word $p$. For example, let
$x=\{1,4\}$, $p=\{4\}$ and $w=\{4\}$, so the bits of $x$ at $0,4$
are $0,1$. Use ordinary ranks as labels. At round zero let the
positions for $w=p$ and $x$ have labels $5,5$ and require a common
member of $w,p$ by round $3$. Suppose its diagram position $v$
appears in round $2$ with label $4$, both edges present, and that
the slot for the ordinal $4$ has a deadline of round $2$ for
its image. Mapping it to $v$ meets both deadlines. Choosing instead
the slot for $0$ would violate the bit test even before ranks were
considered. The
predecessor tests for $p$ and $x$ require a slot representing the same
ordinal below $\la$, and both corresponding bits must be one.
The universal inclusion test compares the two edges from every
index as it becomes visible. Even if the matching slot appears later,
the label of $v$ was decided when $v$ first appeared. A history without
a matching slot by the declared deadline for that match cannot continue.
\end{ex}

\Needspace{5.7\baselineskip}
\begin{lem}[Pruning]\label{prune}
In Lemma~\ref{history}(1) a large projection contains a closed copy
with continuous branches. In (2) every solution outside $B$ lies on
such a copy in any prescribed neighborhood. In the latter conclusion
one may relabel the diagrams on the copy into one ordinal below
$\theta$. The resulting copies lie in a single ranked level.
\end{lem}
\begin{proof}
We prune in the model containing the tree, then split in $V$.
In case (2) perform the following deletion inside $B$.
Starting with the tree, at a successor step delete a node if for
some $i<\omega$ every strictly later round offers fewer than $\ka_i$
distinct output prefixes among the remaining extensions of that node.
Intersect at limits. A deleted node takes all its extensions with it,
so the remainders are trees. The recursion stabilizes by Hartogs
applied to the power set of the tree. At each fixed round a set of
prefixes and the tests of its size belong to $D$ and are absolute.

If a branch meets a deleted node, take one of least deletion time
along the branch. Just before deletion, at each later round its prefix
is in the corresponding set of possibilities of size $<\ka_i$ for
one fixed $i$. In case (1) a given deleted node therefore accounts
for at most $\ka_i^\omega<\la$ such outputs. There are at most $\la$
nodes. In case (2), at each later round form in $B$ the increasing
list of first differences of all pairs of distinct possible prefixes.
This is canonical and has length $<\ka_i$, since the set of prefixes
injects into a smaller ordinal. The branch bits at those positions
identify its prefix uniquely. The countable sequence of bit strings
has rank below $\la$ since all lengths are bounded by $\ka_i$. It is
in $D$. With this one parameter, the node and the stage of deletion,
$B$ reconstructs all those prefixes and hence the output. This step
uses no countable choice in $B$.

In (1) a large projection consequently has a surviving branch. In
(2) the given branch survives and we may start beyond the prescribed
initial segment. In the outer universe split at step $i$ above
each chosen node into $\ka_i$ surviving extensions with distinct
prefixes at a common strictly later round for that parent. Include the
specified branch when present by using its own representative for
its prefix. Every path gives an infinite history. The output recovers
the path continuously. For closedness, at each parent the union of
the selected sibling cylinders is clopen, as their lengths agree.
A point in the closure hence chooses a child successively and is
the output on the resulting path. Histories determine diagrams
continuously by Lemma~\ref{history}. The address space
$\prod_i\ka_i$ is homeomorphic to $\B$. Only $\la$ nodes are used
and the union of their actual labels has size at most $\la$.
Taking positions in its increasing enumeration gives the uniform
bound, preserving continuity.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The cost of continuity}\label{exactrank}

The freedom to choose witnesses continuously has a precise cost in ordinal height. In this
section the ambient universe is fixed. For a solution $x$ put
\[
 \ell(x)=\min\{\alpha<\theta:x\in X_\alpha\}.
\]
An unranked diagram here retains the actual membership relation on a subset of $\la$, the
constants, the input dictionary and the bounded test of Section~\ref{transfer}. Its
well-foundedness is a requirement, even though ordinal labels are omitted. Continuity means
continuity on every bounded block of diagram coordinates. In particular every finite membership
test is locally constant.

\Needspace{5.7\baselineskip}
\begin{thm}[Constant least rank]\label{firstlevel}
For a large existential presentation with parameters in $H_\theta$ the following are equivalent.
\begin{enumerate}
\item Some $X_\alpha$ is large.
\item On a closed copy in the solution set there are continuous unranked witness diagrams.
\item On a closed copy there are continuous branches of a single ranked tree, and $\ell$ is
constantly the first large level.
\end{enumerate}
One can restrict the solutions throughout to the range of any prescribed embedding of $\B$ into
the word space, computing the first large level in that range.
\end{thm}
\begin{proof}
Use Lemma~\ref{history}(1). For a restriction to a range, add
a finite prefix of the input of length $n$ at round $n$ and require
the corresponding pair of prefixes to occur in the graph of the
embedding. This adds at most $\la$ choices per round. Along any
infinite branch the pair belongs to that graph by continuity.
The size bound $\la$ and the deletion proof in Lemma~\ref{prune}
are unchanged. For the unranked converse below one uses the given
parametrization of the closed copy itself.

At the first large level the pruning argument of Lemma~\ref{prune} leaves a nonempty stable
tree. Indeed, at a node with least deletion time on a branch the remaining possible outputs are bounded
in number by $\ka_i^\omega<\la$ for some $i$. There are at most $\la$ nodes. Splitting in the
stable tree, with all siblings separated at a common length, produces a closed copy with
continuous branches. Earlier levels together contribute at most $\la$ words. Partition the
parameter space into $2^\la$ disjoint closed copies by fixing the even coordinates, and take one
whose image misses those words. This proves the third assertion. Forgetting the labels gives the
second.

For the converse, pair finite input strings of the parametrization with finite descending
membership chains in the supplied diagrams, requiring every extension of the input string to
realize the chain. Simultaneous proper extension is well founded, since an infinite path
contradicts well-foundedness at its limit input. Continuity embeds the descent tree of each
individual diagram into this one tree by extending prefixes until the next edge is decided. As
in Lemma~\ref{bounded}, the common tree has size at most $\la$. Its rank plus two suffices as a
uniform label bound after collapse.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{lem}\label{thinclosed}
Every copy contains a copy closed in the ambient word space.
\end{lem}
\begin{proof}
Given an embedding of $\B$, at each finite input cylinder split into $\la$ immediate
subcylinders and choose one image point from each. For any required $\ka_i$ there is some common
bounded prefix length with at least $\ka_i$ different prefixes among those points. Otherwise the
points inject into a countable product of sets of size $\le\ka_i$, of size $<\la$ by strong
limit. Retain $\ka_i$ representatives, increasing the bound beyond the previous one and the
$i$th cut, and shrink the input cylinders about their preimages to enforce the chosen prefixes
by continuity. Iteration gives a closed range by the clopen sibling argument of
Lemma~\ref{prune}.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{cor}[Least exceptions without diagrams]\label{leastF}
For any list $\Gamma\supseteq\Gamma_0$ with at most $\la$ available
parameters, the union $F(\Gamma)$ of small existential word families is
small. Under ordinary positivity it is the least pointed
exceptional set.
\end{cor}
\begin{proof}
Write $F=F(\Gamma)$.
A point of a small family cannot satisfy the pointed conclusion for
that family. There are at most $\la$ presentations, so $F$ is small.
Suppose ordinary positivity holds and $x\notin F$ belongs to
a presentation. Intersect it with any cylinder about $x$. This is
again a presentation since its prefix is in $D$, so it is large.
Find a copy there, restrict to a nonempty subcylinder of its domain
whose image lies in a word cylinder missing $x$, and apply
Lemma~\ref{thinclosed}. Repeat in successively smaller cylinders
about $x$ disjoint from the preceding chosen cylinders, with lengths
cofinal in $\la$. The resulting closed copies together with $x$ form
a closed copy, by the shell argument of Corollary~\ref{avoid}.
Conversely, a common small exception implies ordinary positivity.
Even if the pointed assertion is tested only on large families, for
a point of a small family adjoin a full cylinder missing the point.
In a sufficiently small neighborhood only the original small family
remains. This proves the same minimality for local copies.
\end{proof}

\Needspace{8\baselineskip}
\section{Small families with ordinal arguments}\label{ordinal}
Fix $\Gamma=\Gamma_1\cup\{a_1,\ldots,a_k\}$, where $k$ may be zero
and $a_i\in H_\theta$. Abbreviate $E(\Gamma),F(\Gamma)$ by $E,F$,
respectively, as in Definition~\ref{compdef}. In particular $E$ allows
additional ordinal arguments below $\theta$ and $F$ does not. We
distinguish a family from an enumeration of it throughout.

\Needspace{5.7\baselineskip}
\begin{lem}[Small stages]\label{estages}
There is an increasing sequence $(A_\xi)_{\xi<\te}$ of small sets with union $E$, whose initial
segments through any $\xi<\te$ are uniformly uniquely existential from $\xi$ and the named
parameters. The set $E$ has an existential presentation without the extra ordinals, all of whose
ranked levels are small. Consequently $|E|=\la$ iff $\rr$. Moreover $E$ is closed under partial
single-valued existential operations on finitely many words with the same allowed parameters,
including the extra ordinals.
\end{lem}
\begin{proof}
We give the uniform verification, since a positive test for the
\emph{exact} list of solutions of a small level will be needed later.
An entry consists of a formula number, a finite tuple from $D$,
the fixed inputs, a finite tuple of ordinal arguments below $\theta$
and a level bound $\alpha<\theta$. Write $X_\alpha$ for its level.

\hullstep{Claim 1. Both smallness and largeness of an individual level have uniform existential tests}
Give injections into $\la$ of the ordinal indices, including a
$b_\alpha$ as in Lemma~\ref{history}(1). Supply a dictionary of
kind (i), verifying its transitive closure by closure and finite
reachability from the distinguished inputs. Check the indexing of
ordinals and the bijection in both directions. These choices do
not affect the projection.

The entire tree $T$ of that lemma is certifiable. A history recorded
with label indices is coded in $D$ since its variable data are
bounded in rank below $\la$. Check all candidate records by bounded
quantification over $D$ and require both inclusions for $T$.
For a variable formula number supply its finite syntax tree, the
prenex conversion and the list of Skolem arities. Finite lists over
each bounded sort can be checked by the empty list and successive
extensions. Supply the table of term evaluations on each visible
block. Check the defining equations from subterms upwards, with a
pending symbol allowed exactly for a value awaiting its deadline
or a term depending on one. Testing every visible tuple, all
completed universal instances, the dictionary and the indexed label
comparisons is then bounded. Formula numbers, tuples and the tables
for all candidate records are handled together by
Lemma~\ref{recursion}(1). In particular no subset of the set of
all histories is universally quantified over.

For a large level give a map from
$\mathcal A=\bigcup_{n<\omega}\prod_{i<n}\ka_i$ to $T$ taking
each child to a proper extension. For each parent at depth $n$
require the $\ka_n$ child outputs to be pairwise distinct prefixes
of one common length. Check the address domain by the root and all
its prescribed finite extensions, excluding other addresses. The
map gives $2^\la$ outputs. Conversely Lemma~\ref{prune} supplies
such a map when the projection is large.

For a small level give a list $(x_i:i\in J)$ with $J\sub\la$,
including a branch of $T$ for each listed word. The empty list is
allowed. To test exhaustion form the tree $T^\circ$ of histories
with extra disagreement requirements. At round $n$ give each
newly visible $i\in J\cap\ka_n$ a deadline $t(i)\ge n$. By its
deadline give a position $e(i)<\ka_{t(i)}$ at which the output
disagrees with $x_i$, checking the bits in that round. Preserve
these records under extension. The same bounded checks using $D$
verify the whole enlarged tree, with the list as fixed data.
A branch is possible exactly when some output is omitted. For the
reverse implication, take an omitted output and assign each index
a round late enough to see its first disagreement. Thus a rank
decreasing under proper extension on $T^\circ$ certifies exhaustion.
Such a rank exists when the list is exhaustive, by well-founded
recursion in $V$. The individual branches exclude extraneous
entries. The range of the certified list is therefore unique.

\hullstep{Claim 2. The exact stages are uniformly existential}
For each $\eta<\theta$, take all entries with ordinal arguments and
level bound at most $\eta$. The index set is certifiable from
$\eta,D$ and the fixed inputs by forming all finite lists and
checking the syntax. There are at most $\la$ entries. Define
\[
 A_\eta=\bigcup\{X_\alpha:\text{the entry is considered at }\eta
                         \text{ and its level is small}\}.
\]
By Claim~1 and Lemma~\ref{recursion}(1),(2) we can classify every
entry and supply all the exact small lists at once. Their union is
independent of the certificates. Apply collection again for all
$\eta\le\xi$ to obtain the unique initial segment through $\xi$.
The stages are increasing and small. Each contributing level is
itself existential with ordinal arguments. Conversely every small
presentation is the union of its levels, all small, so the union
of the stages is exactly $E$.

To define $E$ guess $\xi$, its injection and the certificates through that stage. Include $\xi$
as an actual ordinal in the witness. At a fixed ranked level only boundedly many $\xi$ can
occur, since the rank labeling must increase along the true ordinal. This gives small levels.
For $\alpha<\theta$, the level $X_\alpha$ is itself existential with $\alpha$ allowed, since its
labeled transitive set, enumeration and test can be supplied. Conversely if $E$ is small a large
family has a point outside $E$, whose level has to be large. For closure, replace each word
argument by membership in a small witnessing family, taking all possible values of the operation
on the product. This is still a small existential family. Partial single-valuedness must hold on
the entire indicated domain.
\end{proof}

For $Y\sub\ww$ define
\[
 \rho(Y)=\sup\{\otp(w)+1:w\in Y,\ w\text{ codes a well-order of }\la\}.
\]
It is at most $\te$. Also consider the enumeration property below, using the list code from
Proposition~\ref{maximal}.
\[
 \tag{L}\label{L}
 \begin{gathered}
 \text{each proper stage }A_\xi\ne E\text{ is contained in the range of a list of words}\\
 \text{of length }\le\la\text{ whose single joint word code lies in } E .
 \end{gathered}
\]
The lists need not be uniform in $\xi$. Nor is a well-order of the whole of $E$ required. When
$E$ is large, this is equivalent to covering every externally small subset of $E$, by
regularity. Excluding the exhausted stage is essential. A single list coded in $E$ cannot cover
all of $E$, since the diagonal word, with defaults at unused indices, would belong to $E$ by
closure.

\Needspace{5.7\baselineskip}
\begin{thm}[Local enumeration]\label{enum}
Ordinary positivity implies $\rho(E)<\te$. If \eqref{L} holds then
\[
  \pp\quad\Longleftrightarrow\quad \rho(E)<\te
  \quad\Longleftrightarrow\quad |E|=\la
  \quad\Longleftrightarrow\quad\rr.
\]
Even without \eqref{L}, if $E$ is large and $\rho(E)<\te$, every list coded in $E$ meets a set
of first-appearance stages of order type $<\rho(E)$, whereas the nonempty stages themselves have
order type $\te$.
\end{thm}
\begin{proof}
If $\rho(E)=\te$, select for each type represented in $E$ all its representatives in the first
$A_\xi$ containing one. This union is existential by Lemma~\ref{estages}. To check the first
stage, verify the isomorphism of the chosen word and certify every earlier failure by a coding
or linearity defect, a countable descent, or a different ordinal type. It contains at most $\la$
words per type and has unboundedly many types. Lemma~\ref{bounded} excludes copies.

Suppose $E$ is large. Then the nonempty first-appearance stages have order type $\te$. Given a
list with code in $E$ and $\xi<\te$, take those stages through $\xi$ met by the list. This
well-order of stages can be represented on a subset of $\la$ by the least list index hitting
each stage. The relation is a single-valued existential function of the code and $\xi$ by
Lemma~\ref{estages}. Append a block of type $\la$ and transfer to $\la$ by a canonical
bijection. For clarity, one can take the subset of $\la$ coding the disjoint sum via fixed
tagged pairs and enumerate it increasingly. It has order type $\la$. Thus the resulting word
belongs to $E$ and its type dominates the order type of the stages met. All the stages met by
one list are bounded in $\te$ by regularity. This proves the quantified obstruction and, under
\eqref{L}, $\rho(E)=\te$. In detail, for any $\gamma<\theta$ one proper stage already contains
words from the first $\gamma$ nonempty differences. Under \eqref{L} a list with code in $E$
meets all those differences. The resulting order types are unbounded. Finally $|E|=\la$ implies
$\rr$ by Lemma~\ref{estages} and $\rr$ implies $\pp$ by Lemma~\ref{prune}.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}\label{enumrem}
If a transitive inner ZF model has exactly the words $E$, $\rho(E)$ is its Hartogs successor of
$\la$. Indeed well-founded order isomorphisms are absolute, and each ordinal from $\la$ up to
that successor has a code on $\la$ by Cantor--Bernstein. The test \eqref{L} asks only for
internal covers of small sets of words. In particular \eqref{L} fails if $\pp$ holds but $\rr$ fails. If each member of $\Gamma$ is included as fixed
data when interpreting the operations, the same arguments apply to any finite tuple of
parameters, without assuming that those objects themselves are words.
\end{rem}

\Needspace{8\baselineskip}
\subsection{Blocks and uniformization}\label{blocksection}
Fix a word $b$. We use $\pp_b$ and $\rr_b$ for ordinary and ranked
positivity over $\Gamma(b)=\Gamma_1\cup\{b\}$, as in
Definition~\ref{compdef}. Call a subset of a finite power of $\ww$
analytic if it is the projection of a closed set with an additional $\B$ coordinate. For a
relation $R(x,y)$ we mean by a selection on $C$ a function $g$ on $C$ with $(x,g(x))\in R$ for
every $x\in C$. Ranked levels for pairs use diagrams containing both words, with the same input
convention. The next test locates the distinction between finding a copy and choosing witnesses
on it.

\Needspace{5.7\baselineskip}
\begin{defn}[Blocks]\label{defblocks}
A block sequence is a total function on $\theta$ with nonempty, pairwise disjoint small sets of
words as values. Its graph on indices $\xi<\theta$ must be given by one existential formula over
$\Gamma(b)$ with unique output. One can require an injection of the input ordinal into $\lambda$
as part of the certificate. No choice from the blocks is required.
\end{defn}

\Needspace{5.7\baselineskip}
\begin{thm}[Disjoint-block alternative]\label{blocks}
Every large existential presentation over $\Gamma(b)$ with only small ranked levels splits into
a block sequence by first appearances. Consequently $\rr_b$ is equivalent to nonexistence
of a block sequence. Ordinary $\pp_b$ is equivalent to the assertion that the union of
every block sequence contains a closed copy. Each such union is contained in $E_b$.
\end{thm}
\begin{proof}
The nonempty differences
$X_\alpha\setminus\bigcup_{\beta<\alpha}X_\beta$
occur unboundedly in $\theta$, since any bounded initial union is small. They have order type
$\theta$. To compute difference number $\xi$, guess its original index $\alpha$, list all exact
ranked levels through $\alpha$ with their certificates from Lemma~\ref{estages}, and give the
increasing enumeration of the nonempty difference indices through $\alpha$ of length $\xi+1$.
The comparisons, differences and enumeration tests are bounded. Collection supplies simultaneous
witnesses. This gives exactly one value.

Conversely the union of any such sequence is existential by guessing the index, its injection
and the output block. Keep the ordinal itself in the witness. At stage $\alpha$ its value must
be below $\alpha$, by induction on its predecessors. This level is small although the union has
size $\theta$. Each block is itself definable with the index as an extra parameter. This proves
the ranked equivalence. If ordinary positivity holds, each such union contains a copy and
Lemma~\ref{thinclosed} gives a closed one. Conversely a large presentation either has a large
level, in which case Lemma~\ref{prune} applies, or is precisely the union of the
first-appearance blocks constructed above.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{thm}[Continuous choice characterizes ranked positivity]\label{selection}
The following are equivalent.
\begin{enumerate}
\item $\rr_b$.
\item Every existential $R\subseteq\ww^2$ over $\Gamma(b)$ with large projection on the first
coordinate has a continuous selection on a closed copy in that projection.
\item For every such $R$ there is an analytic subrelation with large projection. In this test it
suffices to consider relations whose nonempty sections consist of \emph{all} well-orders on
$\lambda$ of one type depending on the input.
\item $|E_b|=\lambda$.
\item There is one small set $Z\sub\ww$ such that for every
$\Sigma_1(\Gamma(b)\cup\theta)$ relation $R\sub\ww^2$ and every
$(x,y)\in R$ with $x\notin Z$ there is a continuous selection taking $x$ to
$y$ on a closed copy through $x$ in any prescribed neighborhood. Its graph can be required to
lie in a single ranked level of the relation.
\end{enumerate}
In (5) take $Z=E_b$. The same condition without the requirement about the level already implies (1).
\end{thm}
\begin{proof}
For (1) to (2), put the output word in the witness of the projection. Choose the projection
formula with a witness tuple containing $y$ and the original witness, and test that
$y\subseteq\la$. By (1) some level of this projection is large. In Lemma~\ref{history}(1) attach
a second string of bits at each cut and check its predecessor rule against the position of $y$.
This preserves the size bound, since $2^{\ka_n}<\la$. The tagged tuple is checked by a bounded
formula and its entries are present by transitivity. Prune with splitting only on the first
coordinate as in Lemma~\ref{prune}. The constructed input copy has continuously varying
histories, hence continuously varying output. Its graph is closed, giving (3).

For the converse, a failure of (1) gives blocks $B_\xi$ by Theorem~\ref{blocks}. Define $R(x,y)$
by existentially giving $\xi$ with $x\in B_\xi$ and an isomorphism of the relation coded by $y$
onto the ordinal $\lambda+\xi$ (ordinal addition). This is an existential test since one can
give the order isomorphism from the concatenation onto the ordinal as well. Every nonempty
section consists of all codes of one type. Each such section even contains a closed copy, by
independently swapping adjacent pairs in a fixed enumeration of the carrier and transporting the
given well-order. More precisely, use the pairs $(2\cdot\alpha,2\cdot\alpha+1)$ for
$\alpha<\lambda$. Their internal comparisons recover the swaps. Boundedly many output bits
depend on boundedly many swaps, and the same holds for the inverse. A point in the closure gives
a swap pattern whose comparisons agree on every pair, proving closedness.

Every analytic collection of well-order codes has bounded types below $\theta$. To see this take
a tree for the projection and append a finite descending list in the coded relation, checking
all its comparisons in the visible prefix. Order these records by simultaneous proper extension
of history and list, with an empty root. An infinite chain would give a descent in an actual
output. There are at most $\lambda$ records. For each realized output and fixed witness embed
its finite descent tree order-preservingly into these records by extending far enough to see the
next comparison. Its rank is the order type of that output. Thus the well-founded record rank
gives a common bound below $\theta$. Applying this to the second projection of any analytic
subrelation bounds $\xi$, so the first projection lies in a bounded union of small blocks. This
contradicts (3). Here one may work directly with the tree of prefixes of the closed relation in
$\ww^2\times\B$, retaining the first coordinate in each record. Its levels use finite input
strings and two word prefixes cut at $\ka_n$, hence still give at most $\la$ nodes in all.
The equivalence of (1) and (4) is Lemma~\ref{estages}.

Suppose (4), and fix the point in (5). In each successively shrinking pair of basic
neighborhoods about $x,y$ the restricted projection contains $x$ and hence is large. It has a
large ranked level by the following argument. Some projected point is outside $E_b$. Any level
containing it must be large since that level itself is an existential family with ordinal
arguments and would otherwise be included in $E_b$. Choose a large part of that level outside a
narrower input cylinder about $x$, since countably many such differences cover the level except
for $x$. The complement of the narrower cylinder can be imposed on the input prefixes once its
length is visible. Apply the splitting construction there to obtain a closed input copy and a
continuous selection. Continue inside the narrower cylinder, increasing the cut at every step.
The disjoint copies together with $x$ are closed. They form a copy of $\B$ since $\B$ minus its
zero sequence is the disjoint sum, by first nonzero coordinate, of copies of $\B$ with the tails
forming the neighborhood base at zero. The selected values converge uniformly to $y$ along these
tails. Bound the countably many level bounds and one actual witness height at $(x,y)$ below
$\theta$. Witnesses for the restricted projections include the original matrix and its inputs,
so the bound applies to the original graph. This proves (5). Choosing a point outside $Z$ in a
large projection proves (2) even without the extra stage clause.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Comparing two parameter lists}
When varying the sequence, display it as an argument. Thus
\[
 E(s)=E(\Gamma_1)=E_{\varnothing},\qquad
 E(s;p)=E(\Gamma(p))=E_p,\qquad F(s)=F(\Gamma_1).
\]
Here the lists on the right use $s$. For $t$ the same conventions
use the lists formed from $t$. One can substitute a unique definition of $p$
into a formula. If $p$ merely belongs to a small definable family,
the same substitution could produce a large family. The certificates
for small levels resolve this problem.

\Needspace{6\baselineskip}
\begin{lem}[Absorption and change of sequence]\label{absorb}
For a word $p$ and a second strictly increasing cofinal
$\omega$-sequence $t$ of inaccessibles in $\la$,
\[
 \begin{aligned}
 p\in E(s)&\quad\Longleftrightarrow\quad E(s;p)=E(s),\\
 \ran(t)\in E(s)&\quad\Longleftrightarrow\quad E(t)\subseteq E(s).
 \end{aligned}
\]
In the second line ranked positivity for $s$ implies ranked positivity
for $t$ whenever the inclusion holds.
\end{lem}
\begin{proof}
Suppose $p$ belongs to a small family $C$ in the definition of $E(s)$.
Given $y\in E(s;p)$ choose $\xi<\theta$ with $y\in A_\xi(p)$, using
the stages of Lemma~\ref{estages} with the extra parameter displayed.
The family
\[
                   \bigcup_{z\in C} A_\xi(z)
\]
is small. It has an existential presentation using the parameters for
$C$ and the ordinal $\xi$, since the verification of the stages is
uniform in the additional word. Thus $y\in E(s)$. The reverse
inclusion follows by allowing more parameters. Conversely
$\{p\}$ is definable with $p$ named.

The increasing enumeration of $\ran(t)$ is uniquely certified by its
graph, domain, range and order. Hence each small family for $t$ is
also a small family for $s$ with $\ran(t)$ added. Apply the first
line. Conversely $\ran(t)\in E(t)$ by a singleton definition.
Finally $|E(s)|=\la$ implies $|E(t)|=\la$ under the inclusion, so
Lemma~\ref{estages} applies to both sequences.
\end{proof}

\Needspace{10\baselineskip}
\subsection{All hereditary parameters at once}\label{globalparams}
There is one operation that may be missing from the list for a
particular $b$. A copy inside $E_b$ need not come with a code in
$E_b$ for its inverse. We show exactly how adding such a code can
destroy ordinary positivity. No covering hypothesis is used here.

\Needspace{8\baselineskip}
\begin{lem}[Coloring by entire stages]\label{color}
If $E_b=\ww$, there is a function $c:\ww\to\theta$ with
$\Sigma_1(\Gamma(b))$ graph taking every value on every copy.
Its zero fiber is a large $\Delta_1(\Gamma(b))$ Bernstein set,
that is, both it and its complement meet every copy.
\end{lem}
\begin{proof}
\hullstep{Coding copies}
Use addresses $u\in\mathcal A=\bigcup_{n<\omega}\prod_{i<n}\ka_i$.
A system assigns a bounded binary prefix to each address. For a
parent at depth $n$, its $\ka_n$ children must extend its prefix
to one common strictly greater length at least $\ka_n$ and be
pairwise distinct. Each system defines a closed copy by following
branches. Every copy contains such a system's range by the proof of
Lemma~\ref{thinclosed}. A word codes a system by two tagged relations,
one for lengths and one for the positions of ones, using the ordinal
tuple coding of Section~\ref{narrow}. With the coding table given,
validity is a bounded test over $D,s,\la$ and the word. Check all
addresses, single-valued lengths, bit domains and the child tests,
requiring unused bits to vanish. The table itself is fixed by the
order isomorphisms of its predecessor sets. A word belongs to the
range just when at every depth it extends a prefix of that depth.
The choices cohere by incompatibility. Thus membership is bounded
as well, without quantifying over infinite branches.

\hullstep{Assigning colors}
Use the stages $A_\xi$ of Lemma~\ref{estages} for $\Gamma(b)$.
Process $(\alpha,\beta)\in\theta^2$ by increasing maximum, breaking
ties lexicographically. Let $\gamma$ be the supremum of all earlier
endpoints, initially zero. As new endpoint choose the least
$\xi>\max\{\gamma,\alpha,\beta\}$ such that
\[
  A_\xi\setminus A_\gamma\ \text{meets the range of every system
                      coded in }A_\alpha .
\]
There are at most $\la$ earlier pairs and at most $\la$ systems
to meet. Each system has more than $\la$ outputs. Choose an output
outside $A_\gamma$ for each and bound their stages using regularity
of $\theta$. This proves existence. Give this difference color
$\beta$. The differences are disjoint and the endpoints are cofinal.

For an arbitrary word $x$, stop at the \emph{first} pair whose
endpoint satisfies $x\in A_\xi$. Use zero if $x\in A_\gamma$ at
this pair, and $\beta$ otherwise. This handles both $A_0$ and new
entries at a supremum of preceding endpoints. In particular no
test for omission from an entire transfinite recursion is needed.

\hullstep{Definability}
Give the stopping pair, the endpoint table through it and the
certified stages through its final endpoint, with an injection of
that endpoint into $\la$. All earlier pairs belong to $(\max\{\alpha,\beta\}+1)^2$ for the stopping pair $(\alpha,\beta)$. Their order, the
suprema, success and failure at proposed endpoints, minimality
and the stopping rule are bounded checks on the tables. By
Lemmas~\ref{recursion} and~\ref{estages} these data give an existential
graph. Induction on the pairs gives uniqueness. A nonzero value is
therefore an existential certificate for the complement of the zero
fiber. Every system code occurs in some $A_\alpha$, so every color
occurs on every copy. Fixing alternate coordinates in $\B$ partitions
a copy into $2^\la$ disjoint copies. Thus every fiber is large.
\end{proof}

\Needspace{9\baselineskip}
\begin{thm}[Arbitrary hereditary parameters]\label{allparams}
Let $s$ be a strictly increasing cofinal $\omega$-sequence of
inaccessibles in $\la$. The following are equivalent for existential
presentations allowing arbitrary finite parameter tuples from
$H_\theta$.
\begin{enumerate}
\item Every large presentation contains a copy.
\item $|E_b|=\la$ for every $b\in\ww$.
\item Every large presentation has a large ranked level.
\item Every large presentation contains a closed copy with continuous
witness diagrams.
\end{enumerate}
In particular, the equivalence of (1) and (3) can be written as
\[
   (\forall b\in\ww\ \pp_b)\quad\Longleftrightarrow\quad
   (\forall b\in\ww\ \rr_b).
\]
If a presentation over $\Gamma(b)$ contains a copy but has only
small levels, adding one more word suffices to define a
$\Delta_1$ Bernstein set over the enlarged list.
\end{thm}
\begin{proof}
A finite tuple from $H_\theta$ can be coded by one word using its
pointed membership relation and finitely many tags. Its collapse
determines the tuple uniquely. Thus membership in the original
presentation, or in one of its specified levels with the level
index allowed, can be tested existentially from the code. The latter
test asks for a diagram for the \emph{original} presentation. No
equality of ranks before and after parameter substitution is assumed.

\hullstep{The inverse on a copy}
Suppose $X$ has only small levels. Let $b$ code its parameters,
or use the given $b$ if the presentation is already over $\Gamma(b)$.
Every $X_\alpha$ belongs to the defining collection of small
families for $E_b$. Thus $X\sub E_b$.
For a copy $C\sub X$ take a homeomorphism $g:C\to\ww$.
Code by a word $d$ the set of all pairs $(u,v)$ of bounded prefixes
for which $g[C\cap[u]]\sub[v]$, where brackets denote cylinders.
Such a table has hereditary size at most $\la$ by $2^{<\la}=\la$,
so use a pointed membership code. To evaluate at $x$, recover the
table by collapse and require that all output prefixes prescribed
by pairs with $x\in[u]$ be compatible and have lengths unbounded
in $\la$. Return their union as a word.
These are bounded checks after collapse. Reject tables of the
wrong form. This defines a partial single-valued existential operation
even on inputs which do not code a continuous map. On $C$ it agrees
with $g$ by continuity.

The tagged join $b\oplus d$ recovers both words. The set
$E_{b\oplus d}$ contains $E_b$ and $d$. Closure under this evaluation
by Lemma~\ref{estages} puts $g[C]=\ww$ in it elementwise.
Lemma~\ref{color} gives the last assertion and contradicts (1) if
a large presentation lacks a large level. Thus (1) implies (3).
This is the step that uses positivity at a \emph{new} parameter.

\hullstep{The remaining implications}
Apply (3) to the presentation of $E_b$ in Lemma~\ref{estages}.
All its levels are small, and $E_b$ contains all singleton words,
so $|E_b|=\la$. Conversely, under (2) a large presentation has a
solution outside $E_b$ for a code $b$ of its parameters. A level
containing that solution cannot be small. Finally (3) and (4) are
equivalent by Theorem~\ref{firstlevel}, and (4) gives (1).
The same argument restricted to the lists $\Gamma(b)$ works because
the join is itself a word. Together with the coding argument this
also identifies the two universal formulations.
\end{proof}

\Needspace{8\baselineskip}
\begin{cor}[A restriction at a fixed parameter]\label{boundarycase}
If $\pp_b$ holds and $\rr_b$ fails, then
\[
          \la<|E_b|=2^\la=\theta,\qquad E_b\subsetneq\ww .
\]
No homeomorphism of a copy in $E_b$ onto $\ww$ has a prefix-table
code in $E_b$. In particular, if $2^\la>\la^+$ then
$\pp_b\Longleftrightarrow\rr_b$ for every fixed $b$.
\end{cor}
\begin{proof}
Lemma~\ref{estages} gives a large existential family $E_b$ of size
at most $\theta$. By $\pp_b$ it contains a copy, hence has size
$2^\la$. Lemma~\ref{color} rules out $E_b=\ww$. An inverse code
in $E_b$ would give that equality by the closure argument above.
The final assertion follows since $\rr_b$ always implies $\pp_b$.
\end{proof}
\Needspace{8\baselineskip}
\section{The successor comparison without choice}\label{hod}
It is tempting to choose one code for each type by first ordering the rank. Such an order could
introduce a new word parameter. Instead we keep all possible fillings of a definition and use
their ordinal positions to remove the ambiguity. Here $p$ is any word, possibly empty. Take
\[
  M=L(D,s,p),\qquad H=\HOD^{M}_{s,p},\qquad
  \delta=(\la^+)^M .
\]
Parentheses denote construction over the transitive closure of the named objects, not a
predicate well-ordering them. In $H$ we allow the two fixed parameters as whole objects and
arbitrary ordinals in definitions, hereditarily. The actual $D$ is definable in $M$ as its rank
of height $\la$. We use no axiom of choice in $M$. Successors there are Hartogs successors of
well-ordered cardinals.

\Needspace{8\baselineskip}
\subsection{Uniform ordinal coding}
Write $J_0$ for the transitive base containing the three objects and their elements,
$J_{\alpha+1}=\operatorname{Def}(J_\alpha)$ and take unions at limits. We use this notation for
the elementary definability hierarchy, without fine-structural conventions.

The class union is a transitive model of $\mathsf{ZF}$. For a finite list of formulas closed under subformulas, reflect to
arbitrarily high stages by taking bounds for the first stages of existential witnesses and
closing under these bounds in $\omega$ steps in the ambient universe. This gives separation, and
replacement by additionally bounding all values of a functional relation on a set. Bound the
first occurrences of internal subsets of a given set to obtain the relative power set. Pairing
and union follow by a single definability step over a sufficiently high level, infinity by the
base, and foundation and extensionality by transitivity. Ordinals occur unboundedly since each
stage adds its ordinal height. This argument also applies with an additional set of ordinals of
arbitrary size.

The usual HOD proof gives a ZFC inner model $H$. Ordinal definitions over set
ranks with the two predicates have well-ordered codes, and the hereditarily definable sets are
closed under the ZF operations by relativization, with the definable order providing choice.
More explicitly, separation and replacement relativize formulas to this definable class in $M$
and their results are definable from the codes of their parameters. Its internal power set is
the definable collection of hereditarily definable subsets. The two fixed parameters themselves
have ordinal-coded transitive closures and are hereditarily definable with these parameters.

We use finite descriptions and condensation. An object of $M$ is specified by a finite tree of
definitions over levels, indexed by ordinals and formula numbers, whose leaves take entries from
the base. This follows by induction on stages. A description keeps the slots, with their
fillings supplied separately. Descriptions are well-ordered by absolute ordinal tuple codes.

There is a uniform definable surjection of $D$ onto the finite lists of base elements, with
defaults. Indeed finite lists of elements of $D$ belong to $D$, and all extra elements of the
base are given by the fixed objects and their ordinal-indexed components. The same applies with
finite instruction numbers. Evaluation and invalidity of a proposed filling are checked by
supplying the levels and satisfaction tables as in Lemmas~\ref{recursion}
and~\ref{cert}. Use $J_0$ in place of the empty base. Its finite
closure test and the successor satisfaction tables are absolute,
and no ordering of the base is needed.

\Needspace{5.7\baselineskip}
\begin{lem}[Removing the fillings]\label{remove}
In $M$ let $\tau\ge\la$ be an infinite well-ordered cardinal. An ordinal image of $\tau\times D$
injects into $\tau$. If there exists a surjection from $\tau$ onto a nonzero ordinal $\alpha$ in
$M$, one can choose such an injection $\alpha\to\tau$ ordinal-definably from $s,p,\alpha,\tau$
in $M$, uniformly. In the ambient universe the latter partial operation is single-valued
$\Sigma_1$ from $D,s,p,\alpha,\tau$ on the stated domain.
\end{lem}
\begin{proof}
For $f:\tau\times D\to\alpha$ onto, use the sets
\[
 B_{\xi,n}=\{f(\xi,d):d\in V_{\ka_n}\}\qquad(\xi<\tau,\ n<\omega).
\]
Each has order type $<\ka_{n+1}$ because $V_{\ka_n}$ has a bijection with $\ka_n$ belonging to
$D$ and the next cut is a cardinal. No simultaneous choice of bijections is made. For each
$\beta<\alpha$ take the least $\xi$ and then least $n$ covering it and its position in the
increasing enumeration of $B_{\xi,n}$. Code this triple below $\tau$ by the ordinal pairing. It
is an injection.

For the uniform assertion take the first description having some filling which gives a
surjection $\tau\to\alpha$. Evaluate \emph{all} fillings, with the constant value zero for
unsuccessful ones. This defines the required $f$ on $\tau\times D$ without a selected filling.
Apply the first construction. To certify this operation provide evaluation tables for the chosen
description and all earlier ones, testing all fillings by bounded quantification over $D$ and
checking the surjection test by bounded quantifiers. Provide the ordinal-code predecessor
verification and the increasing enumerations of the sets $B_{\xi,n}$. The ranks $V_{\ka_n}$ can
be tested using the supplied $D$ by a rank recursion on its elements. The first covering pair
and index are bounded checks. End extension of the hierarchy and the fixed ordinal coding prove
uniqueness. These certificates need only be sets in the universe, not members of a prespecified
rank.
\end{proof}

\Needspace{8\baselineskip}
\begin{lem}[Condensation over the transitive base]\label{basecond}
If $\tau\ge\la$ is a cardinal of $M$ and $y\in M$ is a subset
of $\tau$, then $y\in J_\xi$ for some $\xi<(\tau^+)^M$.
\end{lem}
\begin{proof}
Work in $M$. Choose a sufficiently large limit $\beta$ with
$J_\beta\cap\Ord=\beta$, containing $y,\tau$ and the base, and expand it by the level map on its
ordinals and a constant for the base. We also include, as an external relation on this set in
$M$, satisfaction for every earlier level on finite assignments. To avoid any coding issue the
structure may be taken with a limit of limit ordinals as height, so finite tuples of its
elements belong to it. One may use a sufficiently large initial ordinal, since the base has
ordinal height $\la+1$ up to a finite change and ordinal height then grows by one at successor
stages. Form an elementary hull containing the base pointwise, all ordinals through $\tau$ and
$y$. For each existential instance in the expansion use the least description giving a witness,
admitting \emph{every} successful filling. Close also under the level map. Iteration over
$\omega$ gives elementarity. In $M$ the hull is an image of $\tau\times D$. To see this, code a
finite construction using finitely many ordinal arguments $\le\tau$ and finitely many base
slots, recomputing the least successful description at each step from the already evaluated
arguments. Satisfaction for the resulting set structure is available in $M$.

The use of all successful fillings is essential. For a finite
construction we record the formula number at each step and the
particular slots used there. The ordinal indices of the least
successful description are recomputed, so no additional free
ordinal parameter above $\tau$ is introduced into the domain of
the surjection. A failed instruction receives a fixed default.
This argument uses no choice of a filling as a function of the
arguments.

The order type of the hull ordinals is below $(\tau^+)^M$ by Lemma~\ref{remove}. The hull is
extensional by elementarity. Collapse sends $J_\xi$ at each hull index to the level at the
collapsed index, as we now verify by induction. At a successor, relativization gives
elementarity of the hull intersection in the previous level. For a subset in the successor level
belonging to the hull, take a formula defining it over the previous level. The assertion that
some parameters define this particular subset is first order by the satisfaction relation.
Elementarity supplies parameters in the hull. Conversely, for any formula and parameters in the
intersection the unique defined subset is in the hull by elementarity. Hence the collapsed
successor is precisely the definability operation on the collapsed predecessor. At limits and at
the top use the level map to find earlier indices in the hull. The base is fixed pointwise.
Since $y$ is fixed, this proves the assertion.
\end{proof}

\Needspace{8\baselineskip}
\begin{lem}[Counting over the base]\label{basecount}
For every cardinal $\tau\ge\la$ of $M$ there is in $M$ a surjection
\[
           (\tau^+)^M\times D\longrightarrow\Pow(\tau)^M .
\]
\end{lem}
\begin{proof}
Put $\zeta=(\tau^+)^M$. By Lemma~\ref{basecond} every such subset
has a finite description whose ordinal indices are below $\zeta$.
The finite tree, formula numbers and indices are coded by one
ordinal below $\zeta$ using the pairing from Section~\ref{narrow}.
A single element of $D$ supplies the finite list of base fillings.
Evaluate this data by the level construction, returning the empty
set for a failed description or a value outside $\Pow(\tau)^M$.
This defines the required map in $M$ without well-ordering $D$.
\end{proof}
\Needspace{5.7\baselineskip}
\begin{thm}[Cardinals in the definable inner model]\label{hodcard}
$M$ and $H$ have the same well-ordered cardinals from $\la$ onwards, including all their
successors. If $\cf^M\alpha>\la$ then $\cf^H\alpha=\cf^M\alpha$. If $\cf^M\alpha<\la$ then
$\cf^H\alpha<\la$. Moreover
\[
        H\models 2^\tau=\tau^+\quad\text{for every cardinal }\tau\ge\la .
\]
In the ambient universe there is a $\Sigma_1(D,s,p)$ family consisting of exactly one well-order
code on $\la$ for each type in $[\la,\delta)$, and no other words.
\end{thm}
\begin{proof}
\hullstep{1. Cardinals}
The injections of Lemma~\ref{remove} are sets of ordinal pairs definable with the fixed
parameters, hence belong to $H$. This transfers every comparison with a cardinal $\tau\ge\la$ of
$M$. Since a cardinal of $M$ stays a cardinal in $H$, this proves the first assertion.

\hullstep{2. Cofinality above $\la$}
For a cofinal map from $\nu=\cf^M\alpha$ take the first successful description as before. If
$\nu>\la$, the values at any fixed argument over all successful fillings form an ordinal set of
size at most $\la$ in $M$ by Lemma~\ref{remove}. Their supremum is below $\alpha$ and the
sequence of these suprema is cofinal and belongs to $H$. The reverse bound follows by inclusion.
\hullstep{3. Cofinality below $\la$}
If $\nu=\cf^M\alpha<\la$ use the same first description but only
the fillings coded in one $V_{\ka_n}$, with $n$ large enough to include a
successful one and $\nu<\ka_n$. The union of their ranges has order type $<\ka_{n+1}$, is
cofinal, and belongs to $H$ by the same definability. The case of cofinality zero or one is
immediate.

\hullstep{4. Cardinal arithmetic in $H$}
By Lemma~\ref{basecount}, in $M$ there is a surjection from
$(\tau^+)^M\times D$ onto $\Pow(\tau)^M$. If $H$ had an injection of $\tau^{++}$
into these subsets, inversion on its range with a default would give a surjection in $M$ from
that same domain onto $\tau^{++}$, contrary to Lemma~\ref{remove} and cardinal agreement. Choice
and Cantor in $H$ give the claimed equality.

\hullstep{5. One code per order type}
Finally for $\la\le\alpha<\delta$ take the unique definable injection $\alpha\to\la$ from
Lemma~\ref{remove}. Together with the inclusion $\la\to\alpha$ it gives a canonical bijection by
the usual Cantor--Bernstein construction, whose $\omega$-step recursion has a bounded
verification with the sequence supplied. Transfer the ordinal order by that bijection.
Conversely a successful description producing a surjection is an actual one in $M$, so no larger
type passes. Guess $\alpha$ existentially and verify the construction. This gives exactly one
word per type. By Lemma~\ref{bounded}, every continuous image inside this family is small.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}\label{fillnote}
Allowing all fillings without distinguishing positions gives at most $\la$ codes per type.
Applying the position construction to all fillings of a surjection gives just one. In particular
the canonical code itself belongs to $H$ although its existential verification in the ambient
universe uses $D$. There need not be a code of $D$ in $H$.
\end{rem}

\Needspace{8\baselineskip}
\subsection{When the cover is automatic}
We need information about an ordinal which has ceased to be a cardinal.
Counting graphs in the outer model and constructing them in $H$ lets
us handle a singular predecessor as well.

\Needspace{5.7\baselineskip}
\begin{prop}[The last inner cardinal]\label{last}
If $\te=(\zeta^+)^M$ for the models of Definition~\ref{compdef}, with no covering hypothesis,
then $\cf^V\zeta=\omega$ even when $\zeta$ is singular in $M$. In particular $\cf^M\zeta$ cannot
be strictly between $\omega$ and $\la$. More generally, if $\la\le\zeta<\te$ with
$\cf^V\zeta>\omega$, every family of functions $\zeta\to\zeta$ pairwise different on tails has
external size $\le\la$.
\end{prop}
\begin{proof}
Cover $\zeta\times\zeta$ by countably many sets of size $<\la$ in the universe, using
$|\zeta|=\la$. Every graph meets one of these sets cofinally in the \emph{first coordinate}, by
uncountable cofinality. Assign to a function the first such index and its entire intersection
there. Two functions with the same assignment agree on an unbounded set. Strong limit bounds the
number of assignments by $\la$.

Now work in the ZFC model $H$ of Theorem~\ref{hodcard}. The ordinal $\zeta$ is a cardinal of $H$
with successor $\te$. Recursively make $\te$ functions $\zeta\to\zeta$, at each step indexing
earlier functions by a subset of $\zeta$ and at coordinate $\xi$ avoiding their values at
indices at most $\xi$. This works at singular $\zeta$ as well, since $|\xi+1|<\zeta$. External
tail disagreement is absolute. The bound just proved forces $\cf^V\zeta=\omega$. Cofinalities
strictly between $\omega$ and $\la$ in $M$ could not drop, by the common rank. This proves the
assertion.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}\label{graphnote}
For a regular inner predecessor, compare Shelah's strong almost
disjointness argument in \cite[Lemma~23.19 and Corollary~23.20,
p.~451]{Jech}. In that case one can instead disjointify any proper
initial family of the graphs in $H$. Enumerate it in length at most
$\zeta$ and remove the bounded overlaps with earlier graphs at each
step. If the external cofinality were uncountable, one small piece
would meet $\theta$ many graphs cofinally. Take $\la$ of them in one
proper initial family. Disjointification makes the piece have size
at least $\la$, a contradiction. At a singular predecessor, overlaps
with fewer than $\zeta$ earlier graphs need not be bounded together.
The argument in Proposition~\ref{last} avoids this use of regularity.
\end{rem}

\Needspace{5.7\baselineskip}
\begin{lem}[Sufficient conditions for the cover]\label{covers}
Condition \eqref{C} holds if $\theta\le(\la^{++})^M$. It also holds if
\[
 \theta\le(\la^{+\omega_1^V})^M
 \quad\text{and every $M$-successor cardinal in $[\delta,\theta)$
 has external cofinality $\omega$.}
\]
\end{lem}
\begin{proof}
In fact we obtain covers of the ordinals themselves. For every
$\alpha<\delta$ split an injection into $\la$ belonging to $M$ by
the cuts. If $\theta=\delta$ this suffices. If $\theta=(\delta^+)^M$,
Proposition~\ref{last} gives $\cf^V\delta=\omega$.

For the general test, induct through the successive $M$-cardinals
from $\la$ below $\theta$. At a successor cardinal use an external
countable cofinal sequence and combine covers of proper initial
segments. At a limit index below $\omega_1^V$ combine covers at
countably many earlier indices. After covering each cardinal, pull
its cover back to any ordinal below the next cardinal by a single
injection in $M$, restricting each piece to the range first. All
individual resulting sets and their smallness witnesses lie in $M$.
We choose sequences of covers in the outer universe. The two models
agree on $\omega_1$ by the common rank. Finally $\theta$ is an
$M$-cardinal, so the first assertion exhausts the two possible cases.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Proof of the successor criterion}
\Needspace{4\baselineskip}
\pdfbookmark[2]{Proof of Theorem C}{proofofC}
\begin{proof}[Proof of Theorem~\ref{choiceless}]
Apply Theorem~\ref{hodcard}. The two internal successors are equal and at most $\theta$, since $\theta$ remains a cardinal in each inner model.
When $\delta=\theta$, the family of unique codes given there has
size $\theta$ and lies in $M$ elementwise. It contradicts $\pp$ by
Lemma~\ref{bounded}. When $\delta<\theta$, Lemma~\ref{basecond} at
$\tau=\la$ puts all words of $M$ in $J_\delta$, which has external
size $\la$ by the description count.
Assume the gap and \eqref{C}. For a large presentation choose a
solution outside $M$. Lemmas~\ref{history} and \ref{prune} give
a pointed closed copy with continuous diagrams in one level.
Thus $\rr$ holds. In any case $\rr$ implies $\pp$ by the fixed-level
part of the same lemmas, and $\rr$ is equivalent to $|E_p|=\la$ by
Lemma~\ref{estages}. This proves all equivalences.

With the gap the word part of $M$ is itself a small existential
family. Indeed one can supply a level over the specified transitive
base and certify its construction by the tables of Lemma~\ref{cert}.
Thus $M\cap\ww\subseteq F_p\subseteq E_p$. The particular presentation
of $E_p$ from Lemma~\ref{estages} uses no extra ordinals. If a member
lay outside $M$, pruning would give a copy in this small family.
This proves equality and minimality, also for the enhanced conclusion
with diagrams. Lemma~\ref{covers} gives the last assertion.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{cor}[A restriction on counterexamples]\label{counter}
If $P_1$ fails but $(\la^+)^{L(D,s)}<\te$, then
\[
                   (\la^{++})^{L(D,s)}<\te.
\]
If also $\te\le(\la^{+\omega_1^V})^{L(D,s)}$, some successor cardinal of that model strictly
between $\la$ and $\te$ has uncountable external cofinality. The same holds relative to any
fixed additional word.
\end{cor}
\begin{proof}
Apply Theorem~\ref{choiceless} and note that $\te$ is a cardinal of every inner model.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{thm}[A relative Mansfield--Solovay criterion]\label{ms}
Let $p$ be a word with $D\in K=L[s,p,d_*]$ for bounded $d_*$, and assume \eqref{C} for pieces in
$K$. Take $\Gamma=\Gamma_0\cup\{p\}$ or $\Gamma=\Gamma(p)$. Then
\[
 \pp\quad\Longleftrightarrow\quad\rr\quad\Longleftrightarrow\quad
 (\la^+)^K<\te\quad\Longleftrightarrow\quad|\ww\cap K|=\la .
\]
In the positive case $F(\Gamma)=\ww\cap K$ and there are pointed closed copies with continuous
diagrams outside this set. With either list the unique outputs give the least transitive
existential substructure, whose word part is a \emph{proper} subset of $\ww\cap K$. Thus even a
positive pointed theorem and existence of a least model need not identify the two exception
notions under these hypotheses.
\end{thm}
\begin{proof}
First $K=M$ by mutual inclusion, since $d_*\in D$.
Use Lemma~\ref{history}(2) in its choice version. Any existential
assertion true in the universe with parameters from
$H_{(\la^+)^K}^K$ gives a tree in $K$ with an external branch.
It cannot have an ordinal ranking in $K$, so choice there yields
a branch in $K$, and thus an actual witness. Taking a small hull
there gives $H_{(\la^+)^K}^K\prec_{\Sigma_1}H_\theta$.
Here $D\in H_{(\la^+)^K}^K$ since the cuts are inaccessible in $K$.

For either list take the first witnesses in $K$ using the predicate
$s,p,d_*$ and including $D$ among the inputs precisely for the list
that permits it. The canonical search of Theorem~\ref{height}
applies, so Proposition~\ref{basis} gives the least model.
Its ordinals are bounded in $(\la^+)^K$ by the internal counting
argument of Corollary~\ref{strict}, also with $D$ named. A missing
ordinal below that successor has a pointed code in $K$. Such a
code cannot belong to the least model by unique collapse. Conversely
every unique output belongs to $K$ by reflection. This proves
strictness on words.

With a gap, Theorem~\ref{choiceless} gives the positive conclusions
even for the larger list. The set of $K$ words is existential
already for the smaller list, by a certificate over $s,p,d_*$.
This proves the claim about $F(\Gamma)$ for both lists. With a correct
successor, Proposition~\ref{test} applied to the tagged predicate
for $s,p,d_*$ contradicts even the smaller assertion, since $\la$
is recovered from $s$. Finally $\rr$ always implies $\pp$ by
Lemmas~\ref{history} and \ref{prune}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Compressing labels without an internal branch}
\Needspace{5.7\baselineskip}
\begin{lem}\label{compress}
Suppose $B=L(D,s,A)$ in an ambient ZFC universe, with $A$ any set of ordinals, and assume
\eqref{C} for $B$. Put $\delta_B=(\la^+)^B$. For any existential word presentation over $\Gamma_1$
with extra word parameters from $B$, every solution in $B$ has an actual witness of ranked level
$<\delta_B$. Every solution outside $B$ admits a pointed closed copy with continuous diagrams in
one level.
\end{lem}
\begin{proof}
The model $B$ may have no branch witnessing the given solution.
We find a small hull in $B$ containing all nodes along a branch
chosen in $V$, and compress just its labels.
Use the history tree of Lemma~\ref{history}(2). The extra word parameters enter as fixed
dictionaries of bits, without requiring any further well-order. The deletion proof of
Lemma~\ref{prune} gives the pointed assertion unchanged.

Fix now a word $x\in B$ satisfying the presentation externally. Restrict the tree to output $x$,
obtaining a tree $T\in B$. It has an external branch. In $B$ the proper-extension relation
cannot be well founded, for the ordinal ranking given by well-founded recursion in ZF would
persist externally. Consequently there is in $B$ a nonempty subset $R\sub T$ in which every node
has a proper extension in $R$. This is the negation of well-foundedness expressed by a subset
with no minimal element. It does not assert dependent choice in $B$.

Inside $B$ take a sufficiently large transitive rank with constants for $R,T$ and the relevant
data. Use the elementary hull construction by all fillings of a least description, including $D$
elementwise, $R,T$ as objects, and all ordinals below $\la$. The expansion may include functions
extracting every label from a finite history by its round number and diagram position, with
default zero. These functions are sets in $B$. The hull $Y$ is a surjective image of $D$ in $B$.
Here the predicate $A$ may have arbitrary size. In descriptions, treat $A$ and the named objects
as fixed symbols and code entries of the transitive closure of $A$ other than $A$ by ordinals in
the description itself, not by freely varying slots. For each instance minimize the entire
ordinal code including these ordinals, varying only the $D$-slots. To form the hull of the set
structure one can bound the description levels in advance by a stage containing the whole
structure and its transitive closure. The evaluation then uses set satisfaction, and every
finite construction is coded by an element of $D$, as in Theorem~\ref{hodcard}. No requirement
puts the transitive closure of $A$ pointwise into the hull.

Externally choose a branch with all its successive nodes in $Y\cap R$. This is possible by
elementarity for nonemptiness and for proper extension at each node. Include the intermediate
history entries by restriction, or simply use the union of the increasing histories. Every
ordinal label used belongs to $Y$ by the extraction functions and the available indices. The
order type of $Y\cap\Ord$ is below $\delta_B$. The ordinal image argument of Lemma~\ref{remove}
at $\la$ works in $B$ using the common rank and cuts only. Replace labels increasingly by their
indices in this order. The relabeling is applied to the completed diagram. It need not respect
the original list of pieces. The diagram still supplies an actual witness for $x$, now at a
bound below $\delta_B$. The chosen branch need not be an element of $B$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{A uniform bound as the parameter varies}
We can test the successor in a larger model even when the covering
condition for the original model is unknown. The price is that the
extra parameter must already occur in a small family with ordinal
arguments. The next comparison will also distinguish the two
sequences in Theorem~\ref{twosigns}.

\Needspace{10\baselineskip}
\begin{thm}[Successors for exceptional parameters]\label{ordinalcrit}
Put $M(p)=L(D,s,p)$ and $\delta(p)=(\la^+)^{M(p)}$.
Fix a word $b$. Without any covering hypothesis,
\[
 \begin{aligned}
 E_b&=\bigcup_{p\in E_b}\bigl(\ww\cap M(p)\bigr),\\
 \rho(E_b)&=\sup_{p\in E_b}(\la^+)^{L[p]}
             =\sup_{p\in E_b}\delta(p)
             =\sup_{p\in E_b}\delta(b\oplus p).
 \end{aligned}
\]
Thus $\pp_b$ bounds all these successors by one ordinal below
$\theta$. If some $p\in E_b$ has $M(p)$ satisfying \eqref{C}, then
\[
 \pp_b\quad\Longleftrightarrow\quad
 \rr_b\quad\Longleftrightarrow\quad
 \delta(b\oplus p)<\theta\quad\Longleftrightarrow\quad
 \rho(E_b)<\theta .
\]
When these equivalent conditions hold, $E_b=\ww\cap M(b\oplus p)$.
For $b=\varnothing$ this is the criterion for $P_1(s,\la)$, with
$E_b=E(s)$ and $M(b\oplus p)=M(p)$.
\end{thm}
\begin{proof}
\hullstep{Absorbing the extra parameter}
Fix $p\in E_b$ and put $q=b\oplus p$. Then $E_q=E_b$.
Indeed choose a small family $Y$ witnessing $p\in E_b$ and
use the uniform stages of Lemma~\ref{estages}. For each $\xi<\theta$
the set
\[
                 \bigcup_{z\in Y} A_\xi(b\oplus z)
\]
is small and existential over $\Gamma(b)$ with ordinal arguments.
It includes $A_\xi(q)$. Conversely $q$ yields $b$ by projection,
as in Lemma~\ref{absorb}. In particular $E_p\sub E_q=E_b$ and
$q\in E_b$.

\hullstep{The words and their order types}
By Lemma~\ref{basecond} each word of $M(p)$ has a finite description
over the base with level indices below $\delta(p)\le\theta$. Supply
the description, its particular base fillings and the indicated
ordinals. The fillings require only $D,s,p$, individual elements
of $D$ and ordinal indices below $\theta$. Evaluation is uniquely
existential by the level and satisfaction certificates.
Consequently the word belongs to $E_p\sub E_b$. Conversely
$p\in M(p)$, proving the first equality.

Every type in $[\la,\delta(p))$ has a well-order code on $\la$
in $M(p)$, by the definition of the successor and Cantor--Bernstein.
This gives $\delta(p)\le\rho(E_b)$. If $p\in E_b$ itself codes
a well-order of type $\alpha$, its order type is absolute to $L[p]$.
Thus $\alpha<(\la^+)^{L[p]}\le\delta(p)$. Taking suprema gives
the first two expressions for the height. Finally $M(p)\subseteq M(q)$
and $q\in E_b$, so passing to the joins leaves the supremum unchanged.
The strict bound under $\pp_b$ is Theorem~\ref{enum}.

\hullstep{Using just one covering model}
Suppose \eqref{C} holds for $M(p)$. It passes to $M(q)$ because
each piece and its witnessing injection belong to the larger model.
The sequence of pieces is still taken in the ambient universe.
If $\rho(E_b)<\theta$ then $\delta(q)<\theta$. By
Theorem~\ref{choiceless} this last inequality gives
$E_q=\ww\cap M(q)$ and $|E_q|=\la$. Since $E_b=E_q$,
Lemma~\ref{estages} gives $\rr_b$ and hence $\pp_b$.
Together with the strict bound this closes the cycle. Notice that
the successor used in this argument is the one in $M(q)$, which
retains $b$ even if $M(p)$ does not.
\end{proof}

\Needspace{10\baselineskip}
\begin{cor}[Two restrictions on a fixed list]\label{fixedgap}
Let $b\in\ww$. If $\pp_b$ holds but $\rr_b$ fails, then
\[
  2^\la=\theta,\qquad
  \sup_{p\in E_b}(\la^+)^{M(p)}=\rho(E_b)<\theta .
\]
For \emph{every} $p\in E_b$, condition \eqref{C} fails for $M(p)$
and $(\la^{++})^{M(p)}<\theta$. If in addition
$\theta\le(\la^{+\omega_1^V})^{M(p)}$, there is a successor cardinal
$\zeta$ of $M(p)$ with
\[
           \la<\zeta<\theta\qquad\text{and}\qquad \cf^V(\zeta)>\omega .
\]
The same conclusions apply to each $M(b\oplus p)$.
\end{cor}
\begin{proof}
Corollary~\ref{boundarycase} gives the first equality.
Theorem~\ref{ordinalcrit} gives the height bound and rules out
\eqref{C} in even one of the indicated models. Fix $p\in E_b$.
The first part of Lemma~\ref{covers} gives the strict bound on
$(\la^{++})^{M(p)}$. Under the additional bound, the second part
would give \eqref{C} if every $M(p)$-successor in
$[\delta(p),\theta)$ had external cofinality $\omega$.
At least one must therefore have uncountable cofinality in $V$.
The joins are included because $b\oplus p\in E_b$ whenever $p\in E_b$.
\end{proof}

\Needspace{8\baselineskip}
\section{From the old successor to a large level}\label{old}
The comparison just proved counts the words of a particular definable
model. In forcing applications there may be many more old words.
The next lemma controls the levels where they appear, even if the
total number of old words remains large. Table~\ref{tab:models}
records the conventions for this and the following sections.

\Needspace{13\baselineskip}
\begin{mathpanel}
\captionof{table}{Ranks and successors in Sections~\ref{old}--\ref{desc}}\label{tab:models}\par\nobreak\vspace{5pt}
\begin{tabular}{@{}lL{.29\linewidth}L{.43\linewidth}@{}}
\toprule
Construction & Universes & Successor and rank conventions\\\midrule
\S\ref{old} & $N\subseteq W$ & $\vt=(\la^+)^N$, $\theta=(\la^+)^W$, common $D$\\[2.2pt]
\S\ref{tree} & $V\subseteq N=V[r]\subseteq W=V[a]$ &
$\vt=(\la^+)^V=(\la^+)^N$ in Theorem~\ref{main}. The common rank is that of $N,W$.\\[2.2pt]
\S\ref{automatic} & $B=L(D,s,A)\subseteq V[a]$ &
$\vt=(\la^+)^V=(\la^+)^B$ in Lemma~\ref{symcomp}. Here $D=V_\la^{V[a]}$.\\[2.2pt]
\S\ref{twoWorlds} & $V\subseteq N_0\subseteq N\subseteq W$ &
$\vt$ remains the successor through $N$. The rank is fixed from $N_0$ onwards.\\[2.2pt]
\S\ref{desc} & $L[q]\subseteq K\subseteq V$ &
$D,s$ are common. Successors are computed in each model separately.\\[2.2pt]
\bottomrule
\end{tabular}
\end{mathpanel}
\Needspace{5.7\baselineskip}
\begin{lem}[One successor step]\label{transferlem}
Suppose $N\subseteq W$ are transitive ZFC universes with common ordinals, common $D$, and a
common cofinal $\omega$-sequence of inaccessible cuts. Suppose
\[
  \vt=(\la^+)^N,\qquad \cf^W\vt=\omega,\qquad
  \te=(\la^+)^W=(\vt^+)^N.
\]
Then $H_\vt^N\prec_{\Sigma_1} H_\te^W$. In $W$, any presentation with parameters from $H_\vt^N$
has a closed copy with continuous witness diagrams through every solution $x\notin N$, in every
prescribed neighborhood. The copy sits in a single ranked level. In addition $\rr$ holds in $W$
for these parameters, irrespective of $(2^\la)^N$.
\end{lem}
\begin{proof}
Work in $W$ and use the singularized old successor to obtain
the pieces for the history tree in $N$.
Call an old set of ordinals of old size $<\la$ a piece. Every $\alpha<\te$ is externally covered
by countably many pieces. Use an old injection $\alpha\to\vt$ and a new countable cofinal
sequence in $\vt$. For each of its entries split the old initial segment by an old injection
into $\la$ and the common cuts. Pull the pieces back to $\alpha$. These lists need not belong to
$N$.

Apply Lemmas~\ref{history} and \ref{prune} with $B=N$. Their second
parts give the pointed assertion. For an existential sentence true
in $W$ the tree has an external branch. An old well-founded ranking
would still rank it in $W$, so the tree is ill-founded in $N$. Choice
in $N$ gives a branch there. The labels are ordinals of $N$ even
when they are very large there. Its collapse gives the sentence in
$N$, hence in $H_\vt^N$ by the small hull argument in $N$. Conversely
bounded truth on a transitive set is absolute. Since old sets of
hereditary size $\le\la$ retain that bound, this proves elementarity.

If a large presentation has any new solution, the pointed assertion
already gives a large level. Otherwise each solution belongs to
$H_\vt^N$ and elementarity puts it in a level below $\vt$ with an
old diagram. There are only $\la$ such indices in $W$, because
$\vt<\theta$. One of these levels is large.
\end{proof}

\Needspace{8\baselineskip}
\section{A small projection of a tree forcing}\label{tree}
For the projection arguments it suffices that $\la$ be a singular strong limit of countable cofinality. Write $\vt=(\la^+)^V$. For
an ultrafilter $U$ on $X$, use the order $\PP(U)$ of trees of finite strings from $X$ with a
specified stem, all nodes comparable with the stem, and $U$-large immediate successor sets at
and above the stem. Extension is by subtree and longer or equal stem. For a principal
ultrafilter a stem is part of the condition even when the tree has a unique path. The cone at a
node is a condition. Equal stems give compatible conditions by intersection. This is a tree
version of Prikry forcing. Our strings allow repetitions, and we will not assume a Prikry
property. For the stem and tree convention compare \cite[Definition~4.4]{Ben}.

\Needspace{5.7\baselineskip}
\begin{defn}\label{gap}
For an infinite cardinal $\mu$ and $\mu^+<\rho$, an ultrafilter $U$ on $X$ is
$[\mu^+,\rho)$-indecomposable if for each $f:X\to Y$, $|Y|<\rho$, there is $A\in U$ with
$|f[A]|\le\mu$. The left endpoint is included. This is the interval convention of
\cite[Definition 3.2]{RYY}. To pass from indecomposability at the individual cardinals to this
range formulation, take the least size of a range on a large set. If it exceeds $\mu$, reindex
that range by its cardinality. The resulting map witnesses decomposability there. The reverse
implication is immediate. There is no completeness clause.
\end{defn}

\Needspace{5.7\baselineskip}
\begin{rem}\label{JORrem}
Jirattikansakul, Oren and Rinot \cite[Main Theorem~(1)]{JOR}
obtain from the consistency of a supercompact cardinal a model of
$\ZFC+\mathrm{GCH}$ in which, at every singular $\la$, a uniform
ultrafilter on $\la^+$ is indecomposable at every cardinal strictly
between $\cf(\la)$ and $\la$. At countable cofinality this gives the
case $\mu=\omega$ of the interval above. To apply
Theorem~\ref{main} we also need the sequence witnessing $S$ in the
same ground model.
\end{rem}

\Needspace{5.7\baselineskip}
\begin{lem}[Small factor, after Silver]\label{silver}
If $U$ is $[\mu^+,\rho)$-indecomposable and $2^{\mu^+}<\rho$, there is a single $h:X\to\mu$ such
that every $f:X\to Y$ with $|Y|<\rho$ is equal modulo $U$ to $g\circ h$ for some $g:\mu\to Y$.
\end{lem}
\begin{proof}
It suffices to treat $\mu$-valued maps, by first reducing the range on a large set. Otherwise
recursively choose $f_\alpha:X\to\mu$ for $\alpha<\mu^+$ that is not a function modulo $U$ of
the preceding tuple. This is possible since the preceding tuple takes at most $2^{\mu^+}$ values
and hence can itself be coded modulo $U$ by a $\mu$-valued function. The entire tuple has at
most $2^{\mu^+}$ values. On some $A\in U$ there are at most $\mu$ distinct tuples. The first
differences of all pairs of those tuples form a set of size at most $\mu$, bounded in $\mu^+$. A
sufficiently long proper prefix therefore determines the entire tuple on $A$, a contradiction.
Here $\delta=\mu^+$ in the partition convention of \cite[Definition~4.1]{Gold}, and
$2^\delta<\rho$. This is the function version of the argument underlying \cite[Theorem
4.3]{Gold}. It does not use a well-founded ultrapower.
\end{proof}

For any ground map $h:X\to\mu$ with $\mu$ infinite, put
$D_*=h_*U=\{Y\subseteq\mu:h^{-1}[Y]\in U\}$. For $a$ the generic
sequence (the union of the stems), $r=h\circ a$ is $\PP(D_*)$-generic. Indeed the pointwise
image tree has a large successor set at every relevant node, since even one preimage contributes
a large image. To lift a strengthening, choose a preimage of its stem extending the old stem and
restrict that cone to nodes with permitted images. This gives a strengthening whose image is
below the requested one. Equivalently, the inverse images of dense open sets are dense. A
generic filter here is recovered from its branch. For an old tree containing the branch the stem
is on it, and every competing condition with that branch is compatible by intersection above the
longer stem. Apply the dense set of conditions below or incompatible with the old tree. In
particular $V[r]$ is a forcing extension of size at most $2^\mu$ in the sense of the size of the
forcing.

\Needspace{5.7\baselineskip}
\begin{lem}[Simultaneous reading of node colors]\label{read}
Suppose $U$ is $[\mu^+,\la)$-indecomposable on $X$ and $h$ is as in Lemma~\ref{silver}. Color
the nodes of any condition at and above its stem by a map $c$ with fewer than $\la$ values.
There is a same-stem thinning and a ground function on finite projected strings which reads $c$
on every retained node. The same thinning works at every finite distance from the stem.
\end{lem}
\begin{proof}
We construct successively finer equivalences on nodes, comparing only nodes of the same length.
Write $t\equiv_0 u$ for equality of colors and length. At step $\xi$ let $q_\xi$ be the class
map. For each node $t$ choose a function $F_t^\xi$ on $\mu$ representing
\[
 a\longmapsto q_\xi(t\co\langle a\rangle)\pmod U
\]
via $h$. Use any fixed value from the next level off the successor set. The representing
function is unique modulo $D_*$. At the successor step require $t\equiv_0 u$ and
$F_t^\xi=F_u^\xi\bmod D_*$. At a limit intersect the preceding equivalences. The relations
refine one another by induction, since projection to an earlier quotient commutes modulo $D_*$
with taking representatives.

These definitions work through $\mu^++1$. For $\nu=\max(\mu^+,|{\ran}(c)|)$ the number of
classes at any step is at most $2^\nu<\la$. At successors use $(2^\nu)^\mu=2^\nu$, at limits use
$(2^\nu)^{\mu^+}=2^\nu$, and include the countable length tag. All applications of the factor
lemma are thus legitimate.

Put $\zeta=\mu^+$. The equivalence at $\zeta$ is stable. If $t\equiv_\zeta u$, project the
functions $F_t^\zeta,F_u^\zeta$ to each earlier quotient. The projected functions agree modulo
$D_*$ at every earlier step. For each of the at most $\mu$ arguments at which the two final
values differ choose one earlier quotient separating them. A single $\xi<\zeta$ bounds all the
chosen indices. Equality modulo $D_*$ at this $\xi$ gives equality at $\zeta$. This uses the
regularity of $\zeta$, without intersecting a sequence of large sets.

For every final class $Q$ choose one representative transition function $F_Q$ of its nodes.
Retain at $t$ just successors $a$ satisfying
\[
 q_\zeta(t\co\langle a\rangle)=F_{q_\zeta(t)}(h(a)).
\]
This is a $U$-large requirement at each node separately. Starting with the class of the stem,
the projected digits now recover all classes and hence all colors. Complete the reading function
by defaults on unused strings.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{thm}[Exact criterion for one ultrafilter]\label{exact}
Let $U$ be uniform on $\vt=\la^+$ and $\mu$ infinite below $\la$. The following are equivalent.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $U$ is $[\mu^+,\la)$-indecomposable.
\item There is $h:\vt\to\mu$ such that in every $\PP(U)$-extension, $V[h\circ a]$ contains every
subset of every $\gamma<\la$ in $V[a]$.
\item Below some condition a name for the generic filter of a ground $\mu^+$-cc forcing gives an
intermediate extension containing every bounded subset of $\la$ of the full extension.
\end{enumerate}
In (iii) it suffices to require this for the countable lists $\langle f(a(n)):n<\omega\rangle$
for ground $f:\vt\to\gamma$, $\gamma<\la$.
\end{thm}
\begin{proof}
Assume (i) and fix a condition forcing $\dot x\sub\gamma<\la$, with the bound decided. Color
each node $t$ above or at the stem by its vector in $3^\gamma$. For bit $\xi$, record the value
decided by a subtree of the given tree with stem exactly $t$, and record a third symbol if no
such subtree decides it. Two different decisions are impossible by compatibility at a common
stem. This coloring has fewer than $\la$ values. Apply Lemma~\ref{read}.

Along a generic branch through the thinning, the vector at successive nodes is eventually
correct at each fixed bit. Indeed some generic condition below the thinning decides that bit.
From its stem onwards the cones of that condition on the branch are same-stem witnesses to the
recorded value. Thus the sequence of projected digits and the ground reading function suffice to
recover $\dot x$ by eventual values. The thinnings are dense for this name, proving (ii). There
is no simultaneous eventual stage required for all bits.

The reading uses only projected cylinders and the ground name. The projected forcing is the
union of at most $\mu$ centered sets, by stems, giving (iii). For the converse fix $f$ as in the
statement. A sequence of its values is coded by a bounded subset via a ground injection of
$\omega\times\gamma$ into an ordinal below $\la$. Strengthen the condition in (iii) to fix a
ground name in the small chain condition forcing for this sequence. One may use names for
functions with defaults off the event that the name is such a function. For each entry at most
$\mu$ possible values occur, by maximal antichains. At the first position after the stem of the
strengthened tree every immediate successor can be forced as the next digit. On this $U$-large
set the range of $f$ has size at most $\mu$.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}\label{nodcount}
The proof has a shorter version for a sequence of countably complete ultrafilters with a common
small range bound and increasing factorization thresholds tending to $\la$. Start late enough
for the color set, factor each finite level backwards, and intersect the thinnings for all
finite lengths at each node. For a single ultrafilter as in Theorem~\ref{exact}, countable
completeness is actually impossible. Inject $\vt$ into $\prod_n 2^{\ka_n}$ using any cofinal
cardinal cuts. If countably complete, restrict each coordinate to at most $\mu$ possibilities
and intersect. The remaining set has size at most $\mu^\omega<\la$, contrary to uniformity. This
explains the limit step in Lemma~\ref{read}.
\end{rem}

\Needspace{8\baselineskip}
\subsection{Two sufficient hypotheses for a positive model}
In the first construction one small extension captures all bounded
sets. In the diagonal construction there are no new bounded sets.
The intermediate model is the one in which to compare the ranks.

\Needspace{5.7\baselineskip}
\begin{thm}[Full rank]\label{main}
Assume $S(s,\la)$ and let $U$ be uniform on $\la^+$ and $[\mu^+,\la)$-indecomposable for some
infinite $\mu<\la$. There are set-generic extensions
$V\subseteq N\subseteq W$ such that, writing $\vt=(\la^+)^V$,
\[
 \begin{gathered}
 N\text{ is obtained by forcing of size }\le 2^\mu,\qquad V_\la^N=V_\la^W,\\
 (\la^+)^N=\vt,\qquad \cf^W\vt=\omega,\qquad (\la^+)^W=(\vt^+)^V.
 \end{gathered}
\]
At the same $\la$, every tail of $s$ starting above $2^\mu$ witnesses $S$ in $W$. For each such
tail $s'$ the assertion $P_1(s',\la)$ holds in $W$, even with any finite tuple from $H_\vt^N$
added. Each large presentation has a large bounded rank level and a closed copy with continuous
witness diagrams. Outside the words of $N$ every solution is on such a local copy. In particular
for $\mu=\omega$ the entire original $s$ works.
\end{thm}

\Needspace{4\baselineskip}
\begin{proof}
Work over $V$ and force with $\PP(U)$. Apply Theorem~\ref{exact},
with $N=V[r]$ and $W=V[a]$. The small order preserves $\vt,\vt^+$
and the cardinals above $2^\mu$. For every indicated cut its size
is smaller than the cut, so Lemma~\ref{smalldegree} preserves every
required degree in $N$, including measurability.

We next verify that the two extensions have the same $D$. They first agree on bounded subsets of $\la$. For each
surviving cut $\ka$ in the tail, induction up to $\ka$ now gives equality of the ranks, since in
$N$ each preceding rank has size below $\ka$ and has an old enumeration there. Regularity of
these cuts persists by the same coding of short lists. In detail a collapse or cofinal sequence
of length less than the cut would be coded by a subset of a bounded ground ordinal via an old
pairing on that cut. Equality of the bounded subsets excludes it. Thus $\la$ remains a cardinal,
and witnesses to $S$ and every test on them below $\la$ are in the common rank. This uses the
actual sequence in $N$, with no reconstruction from the generic.

Uniformity makes the generic digits cofinal in $\vt$ by density. Each old proper initial segment
has size at most $\la$, so $\vt$ now has size $\la$. The full forcing has the $\vt^+$-chain
condition by stems, preserving $\vt^+$. Finally $D,s'$ belong to $H_\vt^N$, since $D$ has size
$\la$ there. Lemma~\ref{transferlem} applies. It gives the diagrams for large levels by
Lemma~\ref{prune}.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{cor}\label{diag}
Assume $S(s,\la)$ and suppose for each $n$ there is a uniform $\ka_n$-complete ultrafilter $U_n$
on $\vt=(\la^+)^V$. Then the conclusions of Theorem~\ref{main} hold with $N=V$ for all of $s$,
including the rank bound and the pointed assertion outside $V$.
\end{cor}
\begin{proof}
Use $U_n$ at nodes of length $n$. Given a name for a subset of $\gamma<\la$, lengthen the stem
until $3^{|\gamma|}<\ka_n$ and color nodes by the decision vectors of Theorem~\ref{exact}. At
each fixed finite distance, work backwards from the last level, selecting a single measure-one
color at each node, then retaining the successors with the selected value. For all distances at
once intersect the countably many thinnings, possible by completeness at every node. For each
distance this gives a thinning on the finite tree through that level making the last color
constant. Intersect the restrictions on successor sets node by node, treating a missing node as
imposing no further requirement. The vectors now depend only on length. For each bit there is a
further subtree deciding it, and all later cones of this subtree give that same bit. Thus in the
ground sequence of length-colors the bit has an eventual value. The generic subset belongs to
the ground. The proof of Theorem~\ref{main} applies without a small forcing. For this forcing we
use finite strings of the old successor as before, requiring $U_n$-large successors at length
$n$. The stem chain condition and cofinality argument are unchanged. Compare Adolf, Apter and
Koepke \cite[Theorem~5]{AAK}, who start with cuts strongly compact up to the old successor and
singularize it without adding bounded subsets of the limit. Here the uniform measures suffice,
and comparison supplies the ranked conclusion.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}\label{sumrem}
Under the hypothesis of Corollary~\ref{diag}, setting $A\in U$ iff $\{n:A\in U_n\}$ belongs to a
fixed nonprincipal ultrafilter on $\omega$ gives a uniform $[\omega_1,\la)$-indecomposable
ultrafilter on $\vt$. For a map to a set of size $<\la$, choose one large fiber at each
sufficiently late index and take their union. The single-tree construction can change the reals.
In fact by Remark~\ref{nodcount} the ultrafilter is countably incomplete. Choose a map to
$\omega$ unbounded modulo it. Along the branch the sequence of its values eventually exceeds
each bound, and for each ground sequence a dense set forces a disagreement at the next free
digit. This gives a new real. It is the equality of ranks \emph{after} the small forcing that
matters.
\end{rem}

\Needspace{8\baselineskip}
\section{When preservation of the cuts suffices}\label{automatic}
Theorem~\ref{main} captures all bounded sets in a single small extension. For
Theorem~\ref{automain} a different small extension for each bounded input will suffice. The
problem is then to show that a model built from all the inputs at once still misses the new
successor.

We characterize preservation of a single inaccessible by sizes of reduced powers, then use cone
isomorphisms to localize ordinal definitions. Lemma~\ref{compress} applies even if the
comparison model has no internal well-order of the rank.

\Needspace{8\baselineskip}
\subsection{An exact test for an inaccessible}
Write $a$ for the generic sequence of digits, as in Section~\ref{tree}. For an ultrafilter $U$
on $X$ and an ordinal $\gamma>0$ put
\[
  m_U(\gamma)=|{}^X\gamma/{=}_U|.
\]
For regular $\nu$ say that $U$ is $\nu$-indecomposable if every function $X\to\nu$ is bounded on
a member of $U$. These are ground notions.

\Needspace{5.7\baselineskip}
\begin{thm}[One-cut preservation]\label{cuttest}
For a ground strongly inaccessible $\chi$, the following are equivalent.
\begin{enumerate}
\item $\chi$ is inaccessible in some $\PP(U)$-extension.
\item $U$ is $\chi$-indecomposable, there is an uncountable regular $\zeta<\chi$ at which $U$ is
indecomposable, and $m_U(\gamma)<\chi$ for every $0<\gamma<\chi$.
\item $\chi$ remains inaccessible in every $\PP(U)$-extension, and for each $\gamma<\chi$ there
is a ground $h:X\to\mu$ for some infinite $\mu<\chi$ such that $V[h\circ a]$ contains all
subsets of $\gamma$ in $V[a]$, for every generic branch $a$.
\end{enumerate}
\end{thm}
\begin{proof}
First read a reduced power along the generic branch. For the
converse we thin colored trees in $V$ and obtain, for each fixed
bound, one projection that works in every extension.
Assume (1). For $f,g:X\to\gamma$ inequivalent modulo $U$, the two sequences $f\circ a,g\circ a$
are eventually different. Indeed below any condition require all digits beyond its stem to lie
in the large set of disagreement, by thinning separately at each node. A ground set of
representatives thus injects into $({}^\omega\gamma)$ in the extension. Inaccessibility there
bounds its size below $\chi$. As $\chi$ is still a cardinal, the ground size was $<\chi$. Every
regular uncountable ordinal of the extension was regular in the ground and is a degree of
indecomposability, since an unbounded-modulo-$U$ function would give a cofinal $\omega$-sequence
by density. Apply this to $\chi$ and to the new $\omega_1$.

Assume (2) and fix such a $\zeta$. For a coloring of nodes use the refinement from
Lemma~\ref{read} with a change. Compare lengths and colors at stage zero. At a successor compare
lengths and colors and require direct equality modulo $U$ of the maps
\[
               u\mapsto q_\xi(t\co\langle u\rangle)
\]
for the two nodes, where $q_\xi$ is the preceding class map. Off the relevant successor sets use
defaults. Intersect at limits. Refinement follows by projecting classes. For an initial color
set of size $<\chi$, the number of classes remains $<\chi$ through stage $\zeta$. At successors
this uses $m_U$, and at limits it uses regularity and strong limit of $\chi$. The successive
upper bounds can be chosen from the initial color bound and $U,\zeta$ alone, by applying $m_U$
to a cardinal bounding the preceding quotient, multiplying by the initial infinite bound and
taking products at limits. If the initial color bound is $\chi$, the number remains $\le\chi$.
Indeed $m_U(\chi)=\chi$ since every map is bounded modulo $U$ and the smaller reduced powers
have size $<\chi$. Also $\chi^{|\zeta|}=\chi$.

The equivalence at $\zeta$ is stable. If two equivalent nodes have final successor maps that
differ on a large set, assign to each disagreement the first earlier quotient distinguishing the
successor classes. On a large subset these indices are bounded by some $\xi<\zeta$ by
$\zeta$-indecomposability. This contradicts equivalence at $\xi+1$. Choose one successor map per
final class, retaining only successors following that map. This gives a same-stem thinning.

For the initial color bound $\chi$, each chosen map can further be restricted to $<\chi$ values
on a large set, by $\chi$-indecomposability. Beginning with the stem, fewer than $\chi$ classes
are then reachable altogether by finite recursion and regularity. Thus every such coloring can
be thinned to have boundedly many colors in $\chi$. To prove regularity is preserved, take a
name for $f:\nu\to\chi$ with $\nu<\chi$. At a node record for each argument the value decided by
a same-stem refinement, or a default symbol if there is none. There are at most
$\chi^{|\nu|}=\chi$ vectors for nonempty $\nu$. In a thinning as above, all ordinals in all
retained vectors form a bounded set. Each argument is eventually decided along a generic branch
as in Theorem~\ref{exact}. Thus the name is forced bounded below a dense set of conditions. In
particular $\chi$ stays a regular cardinal.

For $\dot x\sub\gamma<\chi$ start with the ternary vectors, now having a fixed color bound
$<\chi$. Let $\xi_*<\chi$ be an infinite ordinal bounding the number of final classes uniformly
in the name and condition, using the recursion above. Choose representatives of all maps
$X\to\xi_*$ modulo $U$. There are $m_U(\xi_*)<\chi$ representatives. Their joint evaluation
tuple can be coded by one $h:X\to\mu$ with $\mu<\chi$ by strong limit. Code the final classes by
ordinals below $\xi_*$. Each transition map can be replaced modulo $U$ by one of the chosen
representatives. After the corresponding same-stem thinning, the projected digits recover the
vectors from the class of the stem. Eventual decisions prove the capture in (3) for the same $h$
for all names. The projected order has size $\le 2^\mu<\chi$. Counting its names for subsets of
$\gamma$ gives $<\chi$ possibilities in cardinality. This proves strong limit in the full
extension and hence (3). The last implication is immediate.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}
\label{cutremark}
For one fixed $\gamma$ this argument bounds the entire reduced-power recursion, not only its
first step. In Theorem~\ref{exact} a stronger hypothesis gives a common digit map for all
$\gamma<\la$ with a prescribed chain condition. Theorem~\ref{cuttest} permits the sizes of the
projections to grow cofinally.
\end{rem}

\Needspace{8\baselineskip}
\subsection{Parameters localized by symmetry}
\Needspace{5.7\baselineskip}
\begin{lem}\label{cone}
Let $h:X\to Y$ be ground and $r=h\circ a$. Every set of ordinals in $V[a]$ definable from
ordinals, fixed ground parameters and finitely many elements of $V[r]$ belongs to $V[r]$.
\end{lem}
\begin{proof}
Fix an ordinal bound for the set and use a formula for membership, including uniqueness if
necessary. Choose ground projected names for the parameters. Two conditions with stems of the
same length and the same projected stem cannot make opposite decisions about a fixed bit of the
definition. Above the stems identify the suffix coordinates and intersect the two suffix trees.
This leaves large successor sets. The corresponding cones are isomorphic by replacement of the
stems. This replacement preserves the entire projected sequence, hence the projected generic
filter and the values of the specified projected names. It also preserves ground names.
Invariance of forcing under the isomorphism excludes opposite decisions.

In the ground record at each projected finite stem the bit decisions attainable by some tree
with that projected stem. For each fixed ordinal being tested, every sufficiently long prefix of
$r$ records the actual answer, by the cones of a generic deciding condition. Taking eventual
values in $V[r]$ recovers the set. Bounds and the formula are fixed in the ground. This proof
does not identify a quotient generic with a generic for a recomputed tree forcing.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{lem}\label{symcomp}
In the extension of Theorem~\ref{automain}, put $\vt=(\la^+)^V$ and $\te=(\vt^+)^V$. Then $\te$ is the new
successor and $\cf\vt=\omega$. There is an inner ZF model
\[
                     B=L(D,s,A)
\]
for a ground set of ordinals $A$, which contains any prescribed finite list of ground words, has
$(\la^+)^B=\vt$, and satisfies \eqref{C} for pieces in $B$.
\end{lem}
\begin{proof}
Cofinality, collapse to $\la$ and preservation of $\vt^+$ follow by uniformity, the surviving
cuts and the stem chain condition. In the ground code by an ordinal set $A$ the words and
choices of injections of every $\alpha<\te$ into $\vt$, and of every $\alpha<\vt$ into $\la$.
Give the domains and all tags explicitly using ordinal tuples. In $B$ all these injections
exist. The usual countable cofinal sequence at $\vt$ in the outer model and the cuts give actual
countable covers by $B$-pieces for every $\alpha<\te$, as in Lemma~\ref{transferlem}.

Every word in $B$ is definable in the extension from $A,s,D$, ordinals and a finite tuple from
$D$. Indeed the description construction of Section~\ref{hod} applies, with entries coming from
the transitive closure of $A$ handled by ordinal arguments and $A$ itself. The rank $D$ is
definable in the extension from $\la$. The remaining bounded tuple is coded on some $\gamma$
below a surviving inaccessible cut. By Theorem~\ref{cuttest} it belongs to a projected extension
of forcing size $<\la$, and by Lemma~\ref{cone} the word belongs there too. No such word can
code a well-order of $\la$ of type $\vt$, since the small forcing preserves $\vt$ and order
isomorphisms are absolute. An injection of $\vt$ into $\la$ in $B$ would give just such a code
by Cantor--Bernstein. The ground injections give all smaller types, proving the claimed Hartogs
value.
\end{proof}

\Needspace{4\baselineskip}
\pdfbookmark[2]{Proof of Theorem D}{proofofD}
\begin{proof}[Proof of Theorem~\ref{automain}]
Work in $W=V[a]$ with $D=V_\la^W$ and $\theta=(\la^+)^W$.
Take $B$ containing the fixed ground words as in Lemma~\ref{symcomp}.
Apply Lemmas~\ref{symcomp} and \ref{compress}. A family with a solution outside $B$ has a large
level by splitting. Otherwise all solutions are in the union of the levels below $\vt$, which
has external size $\la$ as an index set. If all those levels were small so would be the family.
A large level gives the splitting system and continuous diagrams by the fixed-label tree. All
named ground words were included in $A$. In particular the proof never replaces the witness
sequence, and the rank used throughout is the rank of the final extension.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{cor}[A bounded preservation test for the construction]\label{boundedpres}
Assume $S(s,\la)$ in $V$ and let $U$ be uniform on $X=(\la^+)^V$.
Then $\PP(U)$ preserves $S$ at the original $s,\la$ if and only
if the following two conditions hold.
\begin{enumerate}
\item The reduced-power and indecomposability tests of
Theorem~\ref{cuttest}(2) hold at each $\ka_m$.
\item For every $i$ and every ordinal $\ka_i\le\tau<\la$, there
exist $m>i$ with $\tau<\ka_m$, an infinite cardinal $\mu<\ka_m$
and a ground surjection $h:X\to\mu$ such that for every generic
branch $a$,
\begin{equation}\label{rankmatch}
             V_{\tau+\omega}^{V[a]}=V_{\tau+\omega}^{V[h\circ a]},
\end{equation}
and $\PP(h_*U)$ forces that $\ka_i$ carries a fine normal
$\ka_i$-complete ultrafilter on $[\tau]^{<\ka_i}$.
\end{enumerate}
Under (1), maps satisfying \eqref{rankmatch} exist for each
admissible $m$, and the truth of the projected forcing assertion
does not depend on the choice of such a map. Condition (1) alone
implies $P_1(s,\la)$ in the full extension.
\end{cor}
\begin{proof}
Assume (1). Fix $i,\tau,m$ as in (2) and put $\chi=\ka_m$.
We first construct a projection capturing the entire rank in
\eqref{rankmatch}. For each infinite ground cardinal $\gamma<\chi$
take the map from Theorem~\ref{cuttest}(3). Pair it with a surjection
from $X$ onto $\omega$ and reindex its actual range by an infinite
cardinal $\mu_\gamma<\chi$. The resulting surjection
$h_\gamma:X\to\mu_\gamma$ retains capture since the original digit
is a ground function of the refined digit.
Set
\[
 b(\gamma)=2^{\gamma+2^{\mu_\gamma}}<\chi.
\]
In the full extension the power set of $\gamma$ has size at most the ground ordinal $b(\gamma)$,
by the number of projected names. By recursion below $\chi$ form infinite ground bounds
$b_\xi<\chi$ for the sizes of $V_\xi$ in the extension. Start at $\aleph_0$, take $b(b_\xi)$ at
a successor, and at a nonzero limit $\eta$ take the maximum of $\aleph_0,|\eta|$ and the
supremum of the preceding bounds, all computed in the ground. The bound holds by choice in the
extension and the power-set estimate, also when a bound itself has ceased to be a cardinal.

Use $h_\gamma$ for $\gamma=b_{\tau+\omega}$. The rank
$V_{\tau+\omega}$ in the full extension has a pointed membership
code on $\gamma$, using a ground pairing and allowing a point
for the rank itself. The projection captures this code.
Well-founded collapse puts the full rank in $V[h_\gamma\circ a]$,
which proves \eqref{rankmatch}.

Now let $h$ be any of the indicated surjections satisfying
\eqref{rankmatch} and put $r=h\circ a$. The two models agree on
the domain of a proposed measure, its subsets, the measure and all
functions and sequences testing normality and completeness. Each
of these objects has rank below $\tau+\omega$. Hence the models
agree on the degree. The projection argument of Section~\ref{tree}
makes $r$ generic for $\PP(h_*U)$. Conversely every condition $T'$
in this last order is reached by such a projected generic. Lift its
stem to a string $\sigma$ using surjectivity. Take the tree of
strings comparable with $\sigma$ whose images belong to $T'$.
Above $\sigma$ its successor sets are preimages of $h_*U$-large
sets, so it is a condition in $\PP(U)$ forcing $T'$ into the
projected filter. If some projected condition forced failure, this
lift would force failure in the full extension. This proves the
equivalence of the two forcing tests for each $h$.

Preservation of $S$ gives (1) by Theorem~\ref{cuttest} and hence
(2) by what we just proved. Conversely (1) keeps the cuts inaccessible
and (2) gives every required degree in the full extension. Finally
Theorem~\ref{automain} uses just the preservation of inaccessibility.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}
\label{movremark}
The sharpness in Theorem~\ref{exact} is compatible with Theorem~\ref{automain}. A single small
factor is a stronger demand than the existence of individual factors. Even for a fixed tree this
distinction is realized. Suppose a uniform $[\omega_1,\la)$-indecomposable ultrafilter on $\vt$
and measurable cuts are given. Take a nonprincipal sum over $n<\omega$ of the products of the
first $n$ normal measures on the cuts, followed by this uniform ultrafilter on $\vt$. The digit
set has size $\vt$ and the sum is uniform there by its last projection. Its projection to each
cut is the corresponding normal measure (default off the tail of supports), so there is no fixed
initial bound on the decomposability degrees below $\la$. At each inaccessible cut strictly
between two successive measured coordinates the tree nevertheless preserves inaccessibility, as
we verify next.
\end{rem}

\Needspace{5.7\baselineskip}
\begin{prop}\label{moving}
Assume the uniform ultrafilter hypothesis of Remark~\ref{movremark}. Suppose $\sigma_i$ are
measurable, increasing to $\la$, and choose inaccessible $\chi_i$ strictly between $\sigma_i$
and $\sigma_{i+1}$. The sum tree just described, using these $\sigma_i$, preserves every
$\chi_i$ and gives ranked positivity for the list $\Gamma_1$
formed in the extension from the sequence $(\chi_i)$,
although no single small forcing captures all bounded subsets of $\la$ over the ground.
\end{prop}
\begin{proof}
We check the product estimate. Given a function with range in $\gamma\le\chi_i$, first fix the
length and the tuple at coordinates through $i$. For every tuple of the remaining measured
coordinates the last ultrafilter confines the range to a countable subset of $\gamma$. The
number of these subsets is at most $\chi_i^\omega=\chi_i<\sigma_{i+1}$. The finite product of
the remaining measures is $\sigma_{i+1}$-complete, so one such subset works on a large set of
the remaining tuples. Varying the initial tuple and length gives at most $\sigma_i$ countable
subsets. Their union has size at most $\sigma_i$, which gives the $[\sigma_i^+,\chi_i)$ gap.
Thus Silver's factor lemma bounds $m_U(\gamma)$ by $\max(2,|\gamma|)^{\sigma_i}<\chi_i$ for
nonempty $\gamma<\chi_i$. The endpoint case gives $\chi_i$-indecomposability. Use
$\zeta=\sigma_i^+$ for the smaller regular test. Apply Theorems~\ref{cuttest} and
\ref{automain}. The projections to the measured coordinates exclude every common small factor by
Theorem~\ref{exact}, because any order of size $<\la$ has the required chain condition at some
bound below $\la$. This example makes no claim of preserving $S$. The cofinality of each
$\sigma_i$ becomes $\omega$, which is a serious issue for degrees crossing those cardinals.
\end{proof}

\Needspace{8\baselineskip}
\section{The same rank in two universes}\label{twoWorlds}
We first vary the universe and keep the sequence fixed. The
preparation used for the countermodel writes a predicate into the
rank. We want the predicate to keep its meaning after its model has
lost the correct successor. The difficulty is to obtain measures
at that successor after the entire preparation. A separate lift at
each cut suffices if we take the auxiliary forcings together.

\Needspace{5.7\baselineskip}
\begin{lem}[Preparation at the endpoint]\label{endpoint}
Suppose every $\ka_i$ is $\la$-supercompact. There is a forcing
extension $N$ satisfying $S(s,\la)$ and $\mrk(\ka_i)$ for all $i$,
with $\vt=(\la^+)^V=(\la^+)^N$, in which there is a uniform
$\ka_i$-complete ultrafilter on $\vt$ for every $i$.
\end{lem}
\begin{proof}
Starting in $V$ with $\vt=(\la^+)^V$, we first bound the size of the countable iteration, then lift
at each cut through its entire tail. The lifts will initially be
available in different auxiliary extensions.

\Needspace{4.7\baselineskip}
\minorhead{The initial measures}
Fix $\chi=\ka_i$. A normal fine ultrapower $j$ at $\la$ is closed
under $\la$-sequences and contains $j[\la]$ of internal size
$<j(\chi)$. All $\omega$-sequences from $j[\la]$ are present.
Since $j$ fixes $\omega$, they form exactly the pointwise image
$j[{}^\omega\la]$. Their set has internal size $<j(\chi)$ by
inaccessibility.

Fix an injection $t:\vt\to{}^\omega\la$, possible
since coding by restrictions to the cuts gives
$2^\la=\la^\omega$. The inverse image of that set under $j(t)$
is $j[\vt]$. Indeed if $j(y)$ is in the range of $j(t)$ then $y$
is in the range of $t$ by elementarity. Testing this seed derives
a normal fine measure at $\vt$, as in Lemma~\ref{smalldegree}.

We also need $\vt^{<\vt}=\vt$. Cover each $\beta<\vt$ by increasing
sets $B(n,\beta)$ of sizes at most $\ka_n$. In a normal fine
ultrapower at $\vt$ put $d=\sup j[\vt]<j(\vt)$, using regularity
of $j(\vt)$ in the target. For some $n$ the set
$A=\{\alpha<\vt:j(\alpha)\in j(B)(n,d)\}$ is unbounded by regularity
of $\vt$.

For any countable $x\subseteq A$, $j(x)=j[x]$ is contained
in $j(B)(n,d)$. Reflecting gives a $\beta<\vt$ with
$x\subseteq B(n,\beta)$. Thus $|[A]^\omega|\le\vt$ by strong limit.
Counting graphs of countable sequences using a bijection of
$\omega\times\la$ with a subset of $A$ gives $2^\la=\la^\omega=\vt$.
It follows that $\vt^{<\vt}=\vt$.

\Needspace{4.7\baselineskip}
\minorhead{The countable iteration}
Run precisely the full support preparation in the proof of
Theorem~\ref{negative}, at ceiling $\la$. Call its result $N_0$.
It satisfies $S(s,\la)$ and all the marks. Before stage $i$ the
forcing has size below $\chi$. It preserves $\la,\vt$ and
$2^\la=\vt$ by the chain condition and counting nice names. It
preserves $\vt$-supercompactness of $\chi$ by Lemma~\ref{smalldegree}.

Work in this intermediate universe $V_i$. Write $\PP$ for the
preparation at $\chi$, $G$ for its generic and $Q$ for the remaining
full support iteration in $V_i[G]$. Its generic is $g$, so that
$V_i[G][g]=N_0$. The delay at every subsequent cut is at least
$\chi$. Thus $Q$ is ${<}\chi$-directed closed by the coordinatewise
recursion. It has a presentation on an ordinal $\le\vt$, using a
dense suborder if needed. Indeed at each finite stage choose
representatives for names of conditions over the preceding finite
iteration by mixing ordinal values on maximal antichains. Before a
cut the preceding size is smaller than that cut. Thus the number of
representatives for each coordinate is below $\la$ by inaccessibility
of the next cut. A full support condition is represented by a
countable list of such names, replacing each by an equivalent one
below the preceding restriction and using defaults elsewhere.
There are at most $\la^\omega=\vt$ such lists in $V_i[G]$ by
smallness of $\PP$ relative to $\la$ and the same arithmetic.
A dense suborder of a directed closed order retains directed closure
by strengthening a lower bound. We identify $Q$ with this ordinal
presentation.

\Needspace{4.7\baselineskip}
\minorhead{A lift which tests the old successor}
In $V_i$ take a normal fine ultrapower $j:V_i\to M$ at $\vt$ minimizing
$j(\chi)$. For the function $f$ of the local preparation,
\[
                     \la\le j(f)(\chi)\le\vt .
\]
For the lower bound $M$ contains the measures at all degrees below
$\la$ since it contains $V_\la$. At $\vt$, the domain
$[\vt]^{<\chi}$ has size $\vt$ by the arithmetic above, and is
computed correctly by closure. Closure under $\vt$-sequences gives
all subsets of this domain and all functions needed to test a measure
there, including sequences for completeness. If $M$ had such a normal
fine measure it would be genuine. The ordered quotient of functions
to $\chi$ would have its true order type in $M$ and size below the
inaccessible $j(\chi)$ there, violating minimality. This gives the
upper bound.

The bound on lottery domains in Subsection~\ref{localprep} includes
$j(f)(\chi)^+$ computed in $M$, hence includes $\vt$ even when
$j(f)(\chi)=\la$. Closure after the common forcing $\PP$ puts the
ordinal presentation of $Q$ in $M[G]$ and ensures agreement about
its directed closure. The initial stages of $j(\PP)$ agree through
the direct limit at $\chi$. Choose $Q$ at its lottery. The next
possible active stage is an inaccessible of $M$ above $\la$, and
hence strictly above $\vt$. In $M[G][g]$ the remaining tail is closed
through $\vt$, since the common forcing has a presentation of size
$\le\vt$ and all higher inaccessible support bounds remain regular.

By both parts of Lemma~\ref{common}, as in Lemma~\ref{liftorder}, this gives an
auxiliary forcing $R_i$ in $N_0$ closed under descending sequences
of length $\le\vt$. Its first step takes a generic for this tail
and lifts $j$ through $G$. Its second step takes a generic in the
image of $Q$ below a master condition for the image of $g$. Here the
restriction of $j$ to the ordinal domain belongs to $M$ by closure,
and the directed image has internal size $<j(\chi)$. A name for the
master condition suffices to form the two-step order. External closure
of the second step uses that the first adds no $\vt$-sequences of
ordinals. In these statements $\vt$ can still be treated as an
ordinal bound. The common forcing argument uses at most $\vt$ ground
antichain entries per coordinate of a list of length $\vt$, hence
$\vt$ entries in total in $V_i$. It need not assume in advance
that $\vt$ remains a cardinal of $N_0$.

The lift $j^*$ on $N_0$ in this auxiliary extension satisfies
$\sup j^*[\vt]=\sup j[\vt]<j(\vt)$. Consequently $N_0$ has no
cofinal map into $\vt$ from any ordinal below $\chi$, since its
image would be cofinal in $j(\vt)$ with the same domain. This holds
for every $i$. The cofinality in $N_0$ is therefore at least $\la$,
and cannot equal the singular cardinal $\la$. Every smaller ordinal
than $\vt$ still injects into $\la$. Hence $\vt=(\la^+)^{N_0}$.

\Needspace{4.7\baselineskip}
\minorhead{Obtaining all the measures together}
In the extension by $R_i$ use the seed $\sup j[\vt]$ to measure
the $N_0$-subsets of $\vt$. This is a set construction. Apply the
ground ultrapower to a set of names for these subsets in $V_i$ and
evaluate their images with the lifted generics. The seed belongs to
the image of every final segment. The critical point gives closure
under intersections of length $<\chi$ from $N_0$, and regularity
of $\vt$ there gives uniformity.

As $R_i$ adds no $\vt$-sequences
of ordinals, all subsets of $\vt$, and all lists of at most $\vt$
such subsets, are unchanged. The latter lists can be coded on
$\vt\times\vt$. The derived set is therefore a genuine uniform
$\chi$-complete ultrafilter in the auxiliary extension.

For each $i$, we have proved in $N_0$ the existence of a set forcing
closed through $\vt$ forcing the indicated ultrafilter. One may
choose the orders in $N_0$ by first bounding their least possible
ranks and then applying choice. Force with their full support product.
It is closed through $\vt$ by coordinatewise bounds. Each coordinate
is generic over $N_0$ and its ultrafilter remains an ultrafilter
with the same completeness, since the product too adds no new tests.
The rank $D$, the successor, the sequence and all the marks are
unchanged. This is the desired $N$.
\end{proof}

\Needspace{5.7\baselineskip}
\begin{rem}\label{endnote}
One can instead decide the measure tests successively when
$2^\vt=\vt^+$ holds in $N_0$. Enumerate the subsets of $\vt$ with
that length and take descending conditions in $R_i$ deciding the
tests, using cofinal subsequences of length at most $\vt$ at limit
stages. Every instance of the ultrafilter and completeness laws is
decided by a bounded stage. This alternative needs an enumeration
of the stated length. The product argument above requires only
preservation of the tests.
\end{rem}

\Needspace{11\baselineskip}
\begin{prop}[The same rank in two universes]\label{pairmodel}
Assume every $\ka_i$ is $\la$-supercompact. There is an extension $W$ with an inner model
$\Krank=L(D,s)^W$ of $\ZFC$ such that both models have the same $D,s,\Cs$ and satisfy $S(s,\la)$. In
$\Krank$ the assertion $P_1(s,\la)$ fails. In $W$ ranked positivity holds even with any one additional word
from $\Krank$. In $W$ one has
\[
  \Cs\subsetneq\Pow(\la)^\Krank\subseteq E^W(s)\subsetneq\Pow(\la)^W ,
\]
where $E^W(s)$ uses the full list and extra ordinal arguments in $W$. The same existential family witnessing
failure in $\Krank$ has cardinality $\la$ in $W$.
\end{prop}
\begin{proof}
We compare the successors in Table~\ref{tab:rank}.
Use Lemma~\ref{endpoint} to obtain $N$ and the uniform ultrafilters
on $\vt=(\la^+)^N$. Apply Corollary~\ref{diag} in $N$ to obtain $W$.
Thus $V_\la^N=V_\la^W$, $\vt$ has size $\la$ in $W$ and $\rr$ holds
there even with any one old word.

For the rank pattern $\rkp$ of Subsection~\ref{negativeconstruction},
put $p=\rkp\oplus s$. The bounded decoding there puts $D$ in $L[p]$,
and $\rkp$ is definable from $D$.
Hence $\Krank=L[p]^N=L(D,s)^W$, and $(\la^+)^\Krank\le\vt<(\la^+)^W$. The degree tests use the common $D$,
and all the $L[s,d]$ for bounded $d$ agree. Proposition~\ref{test} applies in $\Krank$. Its positive
test selects exactly the same words in both universes, since the hierarchy for $p$ agrees and
well-foundedness of the orders in $\Krank$ is absolute by ordinal ranking. There is one code per type
in $[\la,(\la^+)^\Krank)$, giving the asserted change in size.

In $\Krank$ there is a pointed word coding $D$. It cannot belong to $\Cs$, since
Proposition~\ref{small} and unique collapse would put $D$ in $\Ms$, contrary to
Proposition~\ref{collection}. Each word of $\Krank$ has a constructible certificate over $p$ with
indices below $(\la^+)^\Krank$, by collapsing a hull of size $\la$ containing the certificate and the
input closures pointwise as in the proof of Theorem~\ref{height}. The index in that level's
ordering is also below the same successor by counting finite definitions in $\Krank$. This gives a
singleton with ordinal arguments in $W$, hence membership in $E^W(s)$. The final strictness follows
from Lemma~\ref{estages}.
\end{proof}

\begin{mathpanel}
\captionof{table}{One rank and three computations of $\la^+$}\label{tab:rank}\par\nobreak\vspace{5pt}
\begin{tabular}{@{}lL{.29\linewidth}L{.46\linewidth}@{}}
\toprule
Universe&Successor of $\la$&Effect on the family of codes\\\midrule
$\Krank=L[\rkp\oplus s]$&$\le\vt$&Selects one code per internal type.\\[2.2pt]
$N$&$\vt$&The family has size at most $\vt$ before singularization.\\[2.2pt]
$W$&$(\vt^+)^N$&The old selection has size $\la$. All three universes share $D,s$.\\[2.2pt]
\bottomrule
\end{tabular}
\end{mathpanel}

\Needspace{8\baselineskip}
\section{Preserving the exceptional words under descent}\label{desc}
We now ask how much of a ranked positive result can be retained in an inner model. All
definitions here use the same fixed list $\Gamma$ consisting of $\Gamma_1$ and an optional fixed finite tuple from
$H_\theta$ and the same meaning of $E$. In particular the descending code itself is omitted from $\Gamma$.

\Needspace{5.7\baselineskip}
\begin{thm}\label{down}
Assume $\rr(\Gamma)$ and $S(s,\la)$. There is a word $q$ such that $L[q]$, and
indeed every intermediate inner ZFC model $K$ containing $q$, satisfies $S(s,\la)\land\rr\land\pp$ at the
same ordinals. The following objects computed in $K$ agree exactly with their outer versions.
\begin{enumerate}
\item the rank $D$, the named objects and the set of unique existential outputs for $\Gamma$,
\item the union $F$ of small families and the union $E$ allowing extra ordinal arguments,
\item the small families themselves, presentation by presentation, including their smallness
classification.
\end{enumerate}
Furthermore, writing $J$ for the intersection of all transitive $\Sigma_1$-elementary
substructures of $H_\te$ containing the list, the construction ensures $J^K\sub J$. In
particular, if $J$ contains no enumeration of $D$ by $\la$, neither does $J^K$. When the unique
outputs form a transitive elementary substructure in the universe, they still form the least
such substructure in $K$.
\end{thm}
\begin{proof}
Work first in $V$, with $\theta=(\la^+)^V$. We code a small
elementary structure and enough competitors to preserve omissions.
We then compare solutions in $K$ with their original ranks and
certificates in $V$.
Take $T\prec H_\te$ of size $\la$ containing the parameters and every ordinal through $\la$. It
is transitive. For a nonempty $y\in T$ an enumeration of $y$ with domain $\la$ lies in $T$ by
elementarity, and all its evaluations belong to $T$. In the ambient universe, for each $x\in
T\setminus J$ choose a transitive existentially elementary competitor omitting $x$. It can be
taken of size $\la$. Start with the parameters and all ordinals through $\la$ in the chosen
structure. Alternate elementary hulls there with adjoining all members of all current elements
externally. This stays in the structure by transitivity and has size $\la$ at each step. The
union over $\omega$ steps is transitive and elementary in the competitor by the elementary chain
test. It is therefore $\Sigma_1$-elementary in $H_\theta$. Use one pointed word $q$ coding the
transitive closure of all these objects, including $T$, the chosen substructures and a list of
them, together with enumerations witnessing their sizes. Include pointers and the finite
parameter data. This closure has size $\la$. Membership coding on $\la$ and absolute collapse
put all the data into $K$, with the size bounds there. In particular $D$ is the same rank, $\la$
remains a cardinal and $S$ is absolute by the bounded tests.

Each selected structure, including $T$, is existentially elementary in $H_{(\la^+)^K}^K$. For
any true existential instance there with parameters in the structure, lift to the universe by
bounded absoluteness and reflect to the structure, whose witnesses still work in $K$. Its
members have the required hereditary sizes by the stored enumerations. This proves $J^K\sub J$,
since all elements outside $T$ are already omitted by $T$. It also shows agreement on unique
outputs. This comparison is for solutions in the respective $H$ structures. It also handles
uniqueness in the universes, since the existence of two distinct solutions reflects to the
corresponding $H$ structure. An outer unique value is realized in $T$, and two distinct outer
solutions would have two witnesses in $T$ by elementarity. An inner unique solution therefore
cannot gain a second value outside.

For a small outer presentation its complete enumeration belongs to $H_\te$ and the statement
that some list of length at most $\la$ exhausts the presentation can be expressed \emph{in that
structure}. Here we use full elementarity of $T$, not an assertion that exhaustion is
existential. Thus there is such an actual list in $T$. All its entries belong to $T$ and their
witnesses reflect there. No new solution of $K$ escapes the list by upward absoluteness. For a
large presentation take the splitting system of a large bounded level. Choose the fixed-level
tree, its injections, dictionary and a system of nodes on the finite address tree, with labels
bounded at one ordinal below $\theta$. These data have hereditary size at most $\la$. Their
existence with the specified finite diagram tests and ordinal labels holds in $H_\te$, so such a
system lies in $T$. Choose it by elementarity with the presentation as parameter and the bound
existentially quantified. The verification of this particular scheme, including all finite
addresses and all the local history tests, is absolute by transitivity and the common $D$. No
quantification over all future branches is needed. In $K$ it still prescribes increasing lengths
and distinct sibling cylinders, and along each internal branch it gives a true well-founded
diagram by the same ordinal labels. The labels used form a set of size $\le\la$ internally, so
can be relabeled below the internal successor. This proves $\rr$ and preserves the
classification. The parameter lists are identical, so $F$ agrees.

Finally apply the small-presentation argument to the \emph{one} ordinal-free existential test
for $E$ in Lemma~\ref{estages}. Its outer family is small by $\rr$, and in $K$ this very test
characterizes $E^K$ even if its ordinal arguments range over a shorter interval. Hence $E^K=E$.
If the unique outputs formed an elementary substructure originally, their old witnesses still
work by the same reflection argument and they are least by uniqueness.
\end{proof}

\Needspace{8\baselineskip}
\section{Changing the sequence at the same limit}\label{sequence}
The descent in Theorem~\ref{down} preserves ranked positivity
for the original parameter list. Naming $q$ in $L[q]$ immediately gives the obstruction of
Proposition~\ref{test}. Can a second witnessing sequence make $q$
available at no further parameter cost? We encode the positions of
the required continuum blocks by the numbers of intervening
supercompact cardinals, counted in their ordinal order.

Write $\SC$ for the set of ${<}\la$-supercompact cardinals below $\la$, and $e$ for its increasing
enumeration. Both are uniquely existential from $D,s$ using only $\la$ from $s$. Indeed the
degree tests and all objects involved at targets below $\la$ belong to $D$. Supply the
enumeration and its order isomorphism as part of the certificate.

\Needspace{5.7\baselineskip}
\begin{lem}[Interleaving]\label{insert}
Suppose $|\SC|=\la$ and $\mrk(\chi)$ holds at cofinally many inaccessible $\chi<\la$. One can
choose $s$ witnessing $S$ so that every word $q$ is uniquely existentially recoverable from
$D,t$ for some witnessing sequence $t$ satisfying $t(2n)=s(n)$. The assertion means that for
each word there is a suitable $t$, with one fixed decoding formula. This works for new words as
well in any outer model with the same $D$ and cardinal $\la$.
\end{lem}
\begin{proof}
Choose indices $r_n$ cofinal in $\la$ recursively. Having chosen $s(n)=e(r_n)$, take $\chi>s(n)$
with $\mrk(\chi)$ and choose $r_{n+1}>r_n+1+\chi$, also exceeding the next prescribed cofinal
bound. For $q\cap s(n)$ choose a coding position $\beta_n<\chi$. Set
\[
 t(2n)=s(n),\qquad t(2n+1)=e(r_n+1+\beta_n).
\]
The ordinal interval from $r_n+1$ up to but excluding $r_n+1+\beta_n$ is order isomorphic to
$\beta_n$ by left addition. Thus the open interval of indices between the two displayed terms
has order type $\beta_n$. Read the first $s(n)$ inaccessible positions above $\beta_n$ in $D$
and take the union of the decoded prefixes. All these computations are bounded over $D$ or
checked by supplied order isomorphisms. Lemma~\ref{recursion}(1) collects the computations for all $n$. The gap inequalities, the enumeration and the marks are absolute under the stated
agreement. In particular the decoder uses no sequence of auxiliary choices as a parameter.
\end{proof}

\Needspace{4\baselineskip}
\begin{mathpanel}
\captionof{table}{Choice of the two sequences in Theorem~\ref{twosigns}}\label{tab:two}\par\nobreak\vspace{5pt}
\begin{tabular}{@{}llL{.49\linewidth}@{}}
\toprule
Step&Model&Choice made there\\\midrule
1&$N$&Prepare $\SC$ and the marks. Choose $s$ with room for all prefixes.\\[2.2pt]
2&$W=N[a]$&Use diagonal forcing. Keep $D,s$ and obtain $\rr(\Gamma_1)$ for $s$.\\[2.2pt]
3&$L[q]\subseteq W$&Retain $\rr(\Gamma_1)$ for $s$. Choose the odd entries of $t$ to recover $q$.\\[2.2pt]
\bottomrule
\end{tabular}
\end{mathpanel}
\Needspace{6\baselineskip}
\pdfbookmark[2]{Proof of Theorem E}{proofofE}
\begin{proof}[Proof of Theorem~\ref{twosigns}]
Table~\ref{tab:two} gives the order of the choices.
We prepare the coding positions before choosing $s$ and choose $t$
only after descending the positive assertion.

Take an inaccessible $\xi$ strictly between $\la$ and $\Lambda$. Iterate Lemma~\ref{lottery}
with full support for $\la$ stages, using delay $\max\{\omega,i,\sup_{j<i}\chi_j\}$ at $\chi_i$.
This is below $\chi_i$ by the strict gap, since $i$ injects into the supremum of its
predecessors' cut values plus one. The initial segment before $i$ has a presentation in
$V_{\chi_i}$ of size below $\chi_i$. Indeed present the earlier orders on ordinals at most
$\chi_j$, using nice names for order relations and mixtures on antichains for conditions. Each
successor count stays below $\chi_i$ by strong limit, and at inverse limits there are fewer than
$\chi_i$ factors with bounded sizes by regularity. The same argument with $\xi$ bounds the whole
order by a size below $\xi$. Lemma~\ref{smalldegree}
therefore preserves the degrees needed before each stage, including the higher measurable needed
for preparation. Above $\xi$ the inaccessible targets remain unbounded in $\Lambda$.

After stage $i$ the tail has size below $\xi$ by the same count in the intermediate model. It is
directed closed for families of size at most $\chi_i$. At each later coordinate the delay is at
least $\chi_i$, so one can choose names for successive lower bounds, taking the full sequence at
limits. Lemma~\ref{lottery} preserves the degrees below $\Lambda$, and closure preserves the
mark at $\chi_i$. Thus in the prepared model $N$ each $\chi_i$ remains a cardinal, $\la$ remains
a cardinal of cofinality $\omega$, and the hypotheses of Lemma~\ref{insert} hold. Smallness
preserves inaccessibility of $\xi$.

Choose $s$ by Lemma~\ref{insert} in $N$. At $\vt=(\la^+)^N<\xi$ the prepared $\chi_i$ have fine
measures. Projecting each by supremum gives a uniform $\chi_i$-complete ultrafilter on $\vt$,
since the final segments contain measure-one preimages by fineness. Choose $\chi_i$ above the
requested cut for each entry of $s$. Corollary~\ref{diag} gives ranked positivity with unchanged
$D$ and $s$.

Apply Theorem~\ref{down} to obtain a word $q$ with ranked positivity for $s$ in $L[q]$. Work
there. The gap inequalities for $s$ persist because $\SC,e$ and the marks are computed from the
common rank. Although $N$ need not be contained in $L[q]$, the least successful coding position
in each gap can be chosen there. Apply the decoding in Lemma~\ref{insert} to $q$. The resulting
$t$ recovers $q$ from $D,t$. Substitute this definition into Proposition~\ref{test} in $L[q]$.
In particular $|\SC|=\la$ there and for each $n$ the prefix $q\cap s(n)$ has a mark in the
required interval. Even the intermediate bound $\chi$ may be found there by testing the gap and
$\mrk(\chi)$ from the common data. Substitution gives a $\Delta_1(D,t)$ negative instance, using
both tests of Proposition~\ref{test}. The model already satisfies $S(s,\la)$, and each inserted
term belongs to its own $\SC$, proving $S(t,\la)$.
\end{proof}

\Needspace{12\baselineskip}
\begin{cor}[Incomparable least exceptions]\label{join}
In the final model of Theorem~\ref{twosigns} put $r=\ran(t)$ and take
the rank pattern $\rkp$ of Subsection~\ref{negativeconstruction}. Write
$F(u)$ for the union of the small families for the full list at $u$.
Then
\[
 \begin{gathered}
   |E(s)|=\lambda,\qquad E(t)=\ww,\\
   (\la^+)^{L[\rkp]}<\theta,\qquad
   (\la^+)^{L[r]}<\theta,\qquad
   (\la^+)^{L[\rkp\oplus r]}=\theta .
 \end{gathered}
\]
For every sequence $u$ witnessing $S(u,\lambda)$ with $P_1(u,\la)$,
\[
            \rkp\in F(u)\setminus\mathcal C_t,\qquad
            r\in\mathcal C_t\setminus E(u).
\]
Thus the least pointed exceptions for the full list at $u$ and the
smaller list at $t$ are incomparable under inclusion. In particular
for $u=s$ their intersection contains $\Cs$, and $r\notin\Cs$.
\end{cor}
\begin{proof}
For $s$ we retained ranked positivity, so Lemma~\ref{estages}
gives the size of $E(s)$. The increasing enumeration of $r$ is $t$,
so $r\in\mathcal C_t$, $L[r]=L[t]$ and Theorem~\ref{identify} for
$t$ bounds its successor. The marked positions put the full $D$
into $L[\rkp]$. Thus $L[\rkp,r]$ can perform the decoding of
Lemma~\ref{insert} and contains $q$, giving equality with the
universe $L[q]$. If $\rkp$ belonged to $L[t,d]$ for bounded $d$, the
latter model would then be the universe, again contrary to
Theorem~\ref{identify} for $t$. This proves $\rkp\notin\mathcal C_t$.
Also $L(D,t)=L[q]$ since $\rkp$ is definable from $D$ there. The first
equality in Theorem~\ref{ordinalcrit} with sequence $t$ and $b=\varnothing$
now gives $E(t)=\ww$ by taking $p=\varnothing$.

Fix any such $u$. The rank pattern $\rkp$ is uniquely existential
from $D$, so $\rkp\in F(u)\subseteq E(u)$. Theorem~\ref{ordinalcrit}
at $u$ with $b=\varnothing$ gives $(\la^+)^{L[\rkp]}<\theta$ and $\rho(E(u))<\theta$.
If $r\in E(u)$, Lemma~\ref{absorb} would give $E(t)\subseteq E(u)$,
impossible since $\rho(\ww)=\theta$. By Corollary~\ref{leastF}
and Theorem~\ref{positive}, the two least exceptional sets are
$F(u)$ and $\mathcal C_t$. Finally $\Cs\subseteq F(s)$ by the
singleton definitions, and $\Cs\subseteq\mathcal C_t$ since the
even restriction recovers $s$ in $L[t,d]$ for every bounded $d$.
\end{proof}

\Needspace{9.5\baselineskip}
\begin{prop}[Distribution of the two answers]\label{density}
Suppose $S(s,\la)$, $S(t,\la)$, $P_1(s,\la)$ and $\neg P_1(t,\la)$
hold in one universe. Give the strictly increasing cofinal
$\omega$-sequences in $\SC$ the relative product topology, with
$\SC$ discrete. Call $u$ positive if $P_1(u,\la)$ holds and negative
otherwise. The positive sequences are dense and meagre. Negative sequences contain a
dense $G_\delta$ and in each nonempty relative cylinder contain a copy of $\B$ closed in the
ambient product. In the model of Theorem~\ref{twosigns} the dense
$G_\delta$ can be chosen to consist of sequences $u$ with
$E(u)=\ww$.
\end{prop}
\begin{proof}
If $|\SC|<\la$, the countable list of indices of any witnessing sequence in $e$ belongs to $D$.
Indeed $\otp(\SC)<\la$. All the full parameter lists would then define the same families. Hence
$|\SC|=\la$. Fix positive $s$ and negative $t$. Extend any finite prefix by a tail of $s$. The
resulting sequence is definable by an existential certificate from $s$ and bounded data and is
therefore positive.

Let $\pi$ be the first coordinate in the ordinal pairing on $\la$. Use the ordinal coding
restricted to pairs, reindexing all pairs in that order. Every fiber is unbounded. For each $n$
require of a sequence $u$ that $\pi(e^{-1}(u(m)))=t(n)$ for some $m$. Each requirement is open
dense. Their intersection is dense by meeting them successively above the corresponding cuts of
$s$. Here $\pi$ uses a bijective pairing of pairs ordered by maximum, then lexicographically, so
each fiber has size $\la$. A function choosing the indices $m$ belongs to $D$, so the full
parameter list for $u$ suffices to recover $t$. Indeed supply the enumeration $e$ and the ordinal pair
computations by the certificates above. By substitution the negative presentation for $t$ is
available with $u$ in its place. In the model of Theorem~\ref{twosigns} use the specific
$t$ there. Since $\ran(t)\in E(u)$ for each $u$ in this intersection,
Lemma~\ref{absorb} and Corollary~\ref{join} give $E(u)=\ww$. Finally require the $n$th new digit after a specified prefix to
satisfy the $n$th requirement and exceed both $s(n)$ and all previous digits. Each node offers
$\la$ choices, and the finite constraints define a closed set all of whose branches are cofinal.
Enumerating the choices gives the required homeomorphism.
\end{proof}

\Needspace{8\baselineskip}
\section{What remains open}\label{end}
Under $\Sf(s,\la)$, a word is an unavoidable exception for the
smaller list exactly when it is uniquely definable in $V$ by a
$\Sigma_1$ formula with parameters from $\Gamma_0$. For the full list the comparison switches to
the word part of $L(D,s,p)$. Correctness of its successor always
obstructs copies, and the order-type condition makes the converse
possible. Theorem~\ref{twosigns} shows that the rank alone does not
determine the answer even among sequences witnessing $S$ in a single
universe.

The first question concerns the original supercompactness hypothesis.
In Questions~\ref{qgap} and~\ref{qfixed} we use the hypotheses of
Definition~\ref{compdef} on $s$ and $\la$. By Theorem~\ref{allparams}
the two forms of positivity agree when quantified over all word
parameters. For a fixed list the inverse on a copy may require a
new parameter.

\Needspace{5.7\baselineskip}
\begin{ques}\label{qstrength}
Does the following relative consistency implication hold?
\[
 \Con(\ZFC+\exists s,\la\ S(s,\la))
 \ \Longrightarrow\
 \Con\bigl(\ZFC+\exists s,\la\,[S(s,\la)\land P_1(s,\la)]\bigr).
\]
\end{ques}
Theorem~\ref{negative} gives the negative model at exactly the
assumption on the left. In the other direction
Proposition~\ref{pairmodel} uses supercompactness through $\la$.
Theorem~\ref{automain} reduces one route to the preservation of the
individual cuts and their degrees. Corollary~\ref{boundedpres} isolates
the degree tests on smaller forcings. A general construction of a
uniform ultrafilter passing those tests from $S$ alone is missing.

\Needspace{5.7\baselineskip}
\begin{ques}\label{qgap}
Can $(\la^+)^{L(D,s,p)}<\theta$ coexist with a failure of $\pp_p$? Can this happen already with $p=\varnothing$?
\end{ques}
Corollary~\ref{counter} requires at least two internal successors
strictly below $\theta$, and in the indicated range a successor of
uncountable external cofinality. The missing step is to represent
a witness whose label order does not fit into a countable union of
internally small pieces. The pruning argument needs only the order
type of that union. Failure of an actual cover of some ordinal would
therefore be insufficient.

\Needspace{9\baselineskip}
\begin{ques}\label{qfixed}
Can $\pp_b$ hold while $\rr_b$ fails for some word $b$?
Can this happen already for $b=\varnothing$?
\end{ques}
Here ordinary positivity is required, whereas Question~\ref{qgap}
asks for its failure. Corollaries~\ref{boundarycase} and~\ref{fixedgap}
require $2^\la=\theta$ and a common bound below $\theta$ for the
successors of $\la$ in the models $M(p)$ with $p\in E_b$.
Condition \eqref{C} must fail in every such model.

Could a change of parameter turn such an example into one for
Question~\ref{qgap}? Take a large presentation over $\Gamma(b)$
with only small levels. Each level is a small family definable with
an ordinal argument, so the solution set is contained in $E_b$.
It contains a copy by $\pp_b$. Let $d$ code a homeomorphism of that
copy onto $\ww$ by the prefix table of Theorem~\ref{allparams}.
Its proof gives $E_{b\oplus d}=\ww$, hence a $\Delta_1$ Bernstein
set over $\Gamma(b\oplus d)$. Thus $\pp_{b\oplus d}$ fails.

For Question~\ref{qgap} we would still need $\delta(b\oplus d)<\theta$.
Corollary~\ref{boundarycase} gives $d\notin E_b$. Since the second
projection recovers $d$, Lemma~\ref{estages} also gives
$b\oplus d\notin E_b$. The common bound of Corollary~\ref{fixedgap}
therefore does not apply to this join.

\Needspace{31\baselineskip}

\end{document}